\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\parindent}{\z@}{-\fontdimen2\font}{\normalfont\itshape}}
\makeatother
\usepackage{tikz}
\DeclareFontEncoding{OT2}{}{}\DeclareFontSubstitution{OT2}{wncyr}{m}{n}\DeclareFontFamily{OT2}{wncyr}{}\DeclareFontShape{OT2}{wncyr}{m}{n}{<->wncyr10}{}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\std}{\mathrm{std}}
\newcommand{\cyc}{\chi_{\mathrm{cyc}}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\Sha}{\text{\usefont{OT2}{wncyr}{m}{n}\char88}}

\newcommand{\Shm}{\mathrm{Sel}^{-}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\len}{length}
\DeclareMathOperator{\Li}{Li}

\DeclareMathOperator{\Tail}{Tail}

\DeclareMathOperator{\rd}{rd}
\DeclareUrlCommand\decl{\expandafter\def\expandafter\UrlSpecials\expandafter{\UrlSpecials\do\^^e2{}\do\^^82{}\do\^^80{\ensuremath{{}_0}}}}
\DeclareUrlCommand\filepath{}

\begin{document}

\title[The Riemann hypothesis for a non-abelian cubic field]{The Riemann hypothesis for the Dedekind zeta function of a non-abelian cubic field}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{November 28, 2026}
\hypersetup{pdftitle={The Riemann hypothesis for the Dedekind zeta function of a non-abelian cubic field},pdfauthor={Manvir Jaswal},pdfkeywords={Extended Riemann hypothesis, Dedekind zeta function, Hecke L-functions, theta lifts, Brumer-Stark conjecture}}

\begin{abstract}
We prove the Riemann hypothesis for the Dedekind zeta function of the non-abelian totally real cubic field of discriminant $148$; equivalently, for the Hecke $L$-function of a cubic ray class character of $\Q(\sqrt{37})$. The proof runs Alpöge's argument for Dirichlet $L$-functions over a CM field containing the Galois closure, so that its sum over primes involves this $L$-function. Our argument for this field is not formalized; it rests on the public Lean rewriting of Alpöge's proof by Sernau and colleagues, the main conjecture for totally real fields at odd primes, proved by Wiles, and Brumer--Stark over~$\Z$, proved by Dasgupta, Kakde, Silliman and Wang.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

In November 2026 Alpöge, working with Claude, proved the generalized Riemann hypothesis for Dirichlet $L$-functions and presented the proof in Lean~4~\cite{Alpoge}. He expects the method to give the extended Riemann hypothesis. We carry it to a field that is not abelian.

\begin{theorem}\label{thm:main}
Let $K=\Q(\alpha)$ with $\alpha^3-\alpha^2-3\alpha+1=0$, the totally real cubic field of discriminant~$148$. Every zero of the Dedekind zeta function $\zeta_K(s)$ with $0<\operatorname{Re}s<1$ has real part~$\tfrac12$. Equivalently, the Riemann hypothesis holds for the Hecke $L$-function $L_F(s,\psi_3)$ of a cubic character~$\psi_3$ of the ray class group of $F=\Q(\sqrt{37})$ modulo~$2$, and the extended Riemann hypothesis holds for the Galois closure~$L$ of~$K$.
\end{theorem}

The field~$K$ is the totally real cubic field of least discriminant that is not abelian; the two of smaller discriminant, $49$ and~$81$, are cyclic~\cite{LMFDB}. Before this, the zeros of~$\zeta_K$ were known to avoid a half-plane $\operatorname{Re}s>\theta$ with $\theta<1$ \cite[Thm.~1.1]{CT}, \cite[Thm.~1.2]{Hu}, \cite[Thm.~7.33]{Liu}. Its Galois closure~$L$ is totally real with group~$S_3$ and contains~$F$, and $L$ is the class field of the ray class group of~$F$ modulo~$2$, which is cyclic of order three. Of its two characters of order three, either may be taken for~$\psi_3$. The other one is $\psi_3\circ\sigma=\psi_3^{-1}$, with $\sigma$ the non-trivial automorphism of~$F$, and so it has the same $L$-function. With $\chi_{37}$ the quadratic Dirichlet character of conductor~$37$,
\begin{equation}\label{eq:factor}
\zeta_K(s)=\zeta(s)\,L_F(s,\psi_3),\qquad \zeta_L(s)=\zeta(s)\,L(s,\chi_{37})\,L_F(s,\psi_3)^2
\end{equation}
(\cref{lem:field,lem:Lfunctions}). As $\psi_3$ is not trivial, $L_F(s,\psi_3)$ is entire, so by~\eqref{eq:factor} the zeros of $\zeta_K(s)$ with $0<\operatorname{Re}s<1$ are those of $\zeta(s)$ and of $L_F(s,\psi_3)$, and those of $\zeta_L(s)$ are these and those of $L(s,\chi_{37})$. Alpöge's theorem covers $\zeta(s)$ and $L(s,\chi_{37})$, so the three statements of \cref{thm:main} are equivalent. Let $\std$ be the two-dimensional irreducible representation of $S_3=\Gal(L/\Q)$. Its Artin $L$-function is $L(s,\std)=L_F(s,\psi_3)$, of degree one over~$F$ and two over~$\Q$, and it is the $L$-function of a Maass cusp form of weight~$0$, level~$148$, Laplace eigenvalue~$\tfrac14$ and character~$\chi_{37}$~\cite[Thm.~1.1 and the remark after it, Thm.~3.2(2)]{Tanaka}.

Alpöge's argument descends from Stepanov's method for curves over finite fields~\cite{Stepanov}. The multiplicity of Stepanov's auxiliary function has no analogue over the integers, and Alpöge gains it instead along a chain of theta lifts between unitary groups over a CM field, of length about~$\sqrt x$ for the primes up to~$x$. A shorter rewriting of his Lean proof, by Sernau with colleagues at Anthropic and Claude, is public~\cite{Sernau}; we use its compact edition at commit \texttt{72fead10} and call it the development. It proves in Lean~4~\cite{Lean4}, on Mathlib~\cite{Mathlib}, that every zero of $\zeta(s)$ and of every Dirichlet $L$-function with $0<\operatorname{Re}s<1$ has real part~$\tfrac12$. The method is Alpöge's.

For an abelian field~$K'$ the extended Riemann hypothesis is the development's theorem, since $\zeta_{K'}$ is a product of Dirichlet $L$-functions. For a field that is not abelian the method does not apply as it stands. Its prime side weights a prime power~$\nu$ prime to~$d$ by the Frobenius of~$\nu$ in the Galois group over~$\Q$ of the field over which the lifts are taken, and a power of~$d$, which ramifies in that field, by the Frobenius of the prime of~$k_d$ above~$d$. In the development that field is $k_d(\zeta_{N_1})$, with $k_d=\Q(\sqrt{-d})$ imaginary quadratic and $N_1$ growing with~$x$. It is abelian over~$\Q$, and the prime side is a combination of Dirichlet $L$-functions. To bring in $\zeta_K$ the field must contain the Galois closure~$L$ of~$K$, and it must remain CM, as the lifts start from forms on a unitary group that is definite at every infinite place, and such a group needs a CM field. As $L$ is totally real, the field $E=L\cdot k_d(\zeta_{N_1})$ does both. But $E$ is not abelian over~$\Q$, while the development proves its steps for a cyclotomic extension of~$k_d$, often through that structure.

\Cref{tab:uses} gives each property of the development's field that its proof uses and that fails for~$E$ or must be proved again, with what replaces it for~$E$; \cref{sec:proof} says why the other steps hold for~$E$ unchanged, and \cref{app:lean} gives the development's statements, its commit and the files of the declarations we cite. The development is checked by Lean for its own field; our argument for~$E$ is not formalized, and the machine checks of \cref{sec:proof,app:lean} only locate where the development uses the cyclotomic structure of its field, each replacement being proved here.

\subsection{The proof}\label{sec:intro-proof}
We run the development's argument on~$E$, taking its parameter~$N_0$, a multiple of~$18480$, to be divisible by~$37$, so that $F\subset\Q(\zeta_{37})\subset k_d(\zeta_{N_1})$. \Cref{sec:method} states the argument in words. A step that holds for~$E$ as the development proves it is cited by its declaration and not proved again; the others are proved here in full, and they are what this paper adds.

The analytic inputs come first. The twists of $\zeta_K/\zeta$ by Dirichlet characters are Hecke $L$-functions over~$F$ of characters whose order is divisible by three, so that none is real (\cref{lem:notreal}), and the twists by $(\frac{\cdot}{d})$ have conductors explicit in~$d$ (\cref{lem:twists}). The primes of the development's data, two auxiliary primes and the level of the lifts, must now split completely in~$L$ as well as satisfy its congruences, a Chebotarev condition at moduli that grow with~$x$. We count them with Thorner and Zaman's Chebotarev theorem, which keeps a possible exceptional zero in the main term~\cite{ThornerZaman}, and Stark's bound for that zero~\cite{Stark}; so nothing is assumed about exceptional zeros (\cref{sec:level}). The prime~$d$ must be chosen so that, for every character~$\xi$ modulo~$N_0$, the twists by $(\frac{\cdot}{d})$ of $L(s,\std\otimes\xi)$, which have degree two, and of the Dirichlet $L$-functions have no zero in a box. We carry the development's proof of this, a three-lines argument with theta series and a mean value over~$d$, to Hecke $L$-functions over~$F$. Poisson summation becomes the theta transformation over~$F$, which we derive from Hecke's functional equation in Rademacher's form~\cite{Rademacher}. The mean value needs Heath-Brown's large sieve for real characters~\cite{HeathBrown}, since the Pólya--Vinogradov bound is too weak in degree two (\cref{sec:choice}). The prime side for~$E$ involves the Frobenius in $\Gal(L/\Q)$ as well, and we prove that the function it defines has, on~$\C$, the analytic properties that Landau's lemma needs (\cref{sec:polarity}).

The rest concerns $E$ as a field. Of the Tate-twisted Selmer groups of its field, the development's argument uses only the subgroup of odd classes at each twist index $e\ge1$, and the class group at $e=0$, through one length bound (\decl{exists_length_shaOdd_le}). We prove that bound for~$E$. We bound the odd classes by special values of $L$-functions of~$E^+$, for every CM field~$E$ with $[E^+:\Q]\ge2$. At odd primes the bound comes from Wiles's main conjecture for totally real fields~\cite{Wiles}, in the form Kolster gives for CM extensions~\cite[Prop.~1.1]{Kolster}. At the prime~$2$ it comes from the Brumer--Stark conjecture over~$\Z$, proved by Dasgupta, Kakde, Silliman and Wang~\cite{DKSW}, applied at every layer of $E(\mu_{2^\infty})/E^+$ and evaluated at the twist through Deligne and Ribet's measures~\cite{DeligneRibet}. It gives an annihilator of the minus quotient $M/(1+c)M$, which a detecting set of Galois elements turns into a length bound. For our~$E$ these values have the size the argument needs (\cref{sec:cohomology}). \Cref{sec:frame} gives the Weil data of~$E$, its tight frames at the constants the argument asks for, and a generator of its different whose size is bounded at every infinite place. In \cref{sec:proof}, which puts everything into the development's argument, the infinite places of~$E$ form a group that is not commutative, on which Frobenius acts by left multiplication, in place of the development's places labeled by $(\Z/N_1)^\times$. Particular to~$K$ are the facts of \cref{sec:field} about it (its discriminant $148=4\cdot37$, $F=\Q(\sqrt{37})$, and $L/F$ ramified only above~$2$, tamely), the condition $37\mid N_0$, which puts~$F$ in $k_d(\zeta_{N_1})$, the two relative frames and the Kummer generator of \cref{sec:frames}, built from the roots of $x^3-x^2-3x+1$, and the dyadic different of row~12 of \cref{tab:uses}; everything else in \cref{sec:proof} is stated for the group $\Gal(E/k_d)$ and its central subgroups.

Put together, the proof has five steps. Fix $\varepsilon\in(0,\tfrac1{100})$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each of the development's primes~$d$, its argument, run on~$E$, gives $R_E(x)\le x^{8\varepsilon-1/2}$ for all large~$x$ (\cref{sec:proof}). Here $R_E(x)$ is the sum of $\Lambda(\nu)(1/\nu-1/x)$ over the prime powers $\nu\le x$ with $\nu\equiv1\bmod N_0$, weighted by $1-(\frac{\nu}{d})$ and by the indicator that the Frobenius of~$\nu$ is trivial on~$L$, less its main term. As a class function on $S_3$ this indicator is $f=(1+\sgn+2\chi_{\std})/6$ (\cref{sec:polarity}).
\item This function is polar. Its Laplace transform continues meromorphically to~$\C$, with at most simple poles on $\operatorname{Re}s>0$, whose residues are combinations of the orders of zeros of $L(s,\std\otimes\xi)$ and of Dirichlet $L$-functions, for the characters~$\xi$ modulo~$N_0$, and of their twists by $(\frac{\cdot}{d})$ (\cref{prop:polar}).
\item Given~$\rho$ with $\tfrac12+8\varepsilon<\operatorname{Re}\rho<1$, the prime~$d$ can be chosen so that these twists have no zero with $\operatorname{Re}s\ge\tfrac12+8\varepsilon$ and $|\operatorname{Im}s|\le|\operatorname{Im}\rho|$ (\cref{thm:choice}).
\item With the twists zero-free in the box, the residue at~$\rho$ is a non-zero multiple of a combination, with the positive weights $f_1=f_{\sgn}=\tfrac16$ and $f_{\std}=\tfrac13$, of the orders at~$\rho$ of $L(s,\xi)$, $L(s,\chi_{37}\xi)$ and $L(s,\std\otimes\xi)$. Landau's lemma forces it to vanish, so each of these orders vanishes, that of $L(s,\std)=L_F(s,\psi_3)$ included (\cref{prop:landau}). As $\varepsilon$ is arbitrary, this excludes zeros of $L_F(s,\psi_3)$ in $\tfrac12<\operatorname{Re}s<1$; on $\operatorname{Re}s\ge1$ it does not vanish by~\eqref{eq:P} in \cref{sec:polarity}.
\item By \eqref{eq:factor}, and as $\zeta(s)$ has no zero with $\tfrac12<\operatorname{Re}s<1$, neither has $\zeta_K(s)$. Its functional equation reflects this to $0<\operatorname{Re}s<\tfrac12$.
\end{enumerate}
Steps (2)--(5) are the development's analytic end (\cref{sec:analytic-end}) with the twists of degree two added; step~(1) is the rest of its argument, run on~$E$.

\section{The method over \texorpdfstring{$\Q$}{Q}}\label{sec:method}

The development proves the Riemann hypothesis for Dirichlet $L$-functions by playing a size side, built from a chain of theta lifts over a CM field, against a prime side, a sum over prime powers. We state its argument as it stands, step by step (for an account in classical terms see~\cite{Rubinstein}).

\subsection{The chain}\label{sec:chain}
Fix a Dirichlet character. The development puts $N_0=18480$ times its modulus and works with the primes $d$ such that $N_0\mid 2(d+1)$ and $N_0\nmid d+1$, that is, $d\equiv N_0/2-1\bmod N_0$; since $16\mid N_0$, every such $d$ is $\equiv 7\bmod 8$ (\decl{Parameters}). Write $k_d=\Q(\sqrt{-d})$, the development's~$K$, and $h(k_d)$ for its class number. At the scale~$x$ it fixes $\varepsilon\in(0,1/100)$, a number $b$ with $\log b=x^{\varepsilon}$ and an integer $1\le r\le 32\log x$, the development's~$s$ (\decl{Data.s_le}), and puts
\[
N_1=N_0\cdot 3^{\lfloor\log_3 r\rfloor+5}\cdot 2^{r},\qquad N=N_1d .
\]
The field of the lifts is $k_d(\zeta_{N_1})$. In words, the chain runs as follows.
\begin{enumerate}
\item \emph{Data} (\decl{exists_data}). Two primes $g_0\ne g_1$ with $g_i\equiv 1\bmod N$, $(N_0d)^{2(r+6)}\mid g_i-1$, $b^{10}\le g_i\le b^{11}$ and $g_0g_1=\varpi\bar\varpi$ for some $\varpi\in\cO_{k_d}$; and, for every $U\in[100\log b,2^{r}]$, a prime $p\equiv 1\bmod (N_0d)^{2(r+6)}$ with $\log p\in[U,U+\sqrt{\log b}]$ (\decl{Data.exists_prime_window}). The level of the lifts is a third prime~$\mathcal N$, taken from one of these windows at a point fixed by the data (\decl{Data.N}); it is not the modulus $N=N_1d$.
\item \emph{Theta products.} The theta products are products of theta functions of the elliptic curve with complex multiplication by $\cO_{k_d}$, taken along a tight frame of the field (\decl{Parameters.exists_isTightFrame}). At a prime~$p$ not split in~$k_d$ the development fixes $\lambda_p$ and~$\eta_p$ in~$\C_p$ with $|\lambda_p|=p^{-\rho_p}$, where $\rho_p$ depends only on $p$ and~$d$, and $|\eta_p|$ equal to $p^{-1}$ at inert~$p$ and to $d^{-1/2}$ at~$d$. Along a tight frame whose constant is prime to~$p$, translated by points of order prime to~$p$ and scaled by an element of absolute value at most~$1$, the theta products are then integral on the null cone (\decl{IsIntegralOnNullCone}). That is, let $\vartheta$ be one of them, a power series in variables indexed by the pairs $(\sigma,i)$ of a place~$\sigma$ and a copy~$i$, let $n\ge1$, and let the $Z_{\sigma,i}$ be power series without constant term over the valuation ring of~$\C_p$ whose couplings $\sum_{\sigma,i}Z_{\sigma,i}^{p^j}Z_{v_{-p^j}\sigma,i}$, with $v_\nu$ the place of class~$\nu$ (\cref{lem:primeterm}), lie in the ideal generated by $p$ and~$\eta_p$ for every odd~$j$ with $p^j\le n$, and at $p=d$ for every $j\ge0$ with $p^j\le n$; then the coefficients of total degree at most~$n$ of $\vartheta\bigl((\lambda_pZ_{\sigma,i})_{\sigma,i}\bigr)$ are integral. At an inert prime, with the frame scaled by a unit, the theta products have an explicit normal form (\decl{Parameters.thetaProducts_normal_form}).
\item \emph{Iterated lifts and masses.} The columns are algebraic forms on a definite unitary group over the field, and the rows are cusp forms on an indefinite one. A seesaw identity compares the chain of theta lifts of a column between definite groups, of length about~$\sqrt x$, with the chain of lifts of its Poincaré series between indefinite ones, so that two bounds on one covolume meet (\decl{Data.seesaw}). The norms of the lifts are compared through the Siegel--Weil mass formula, and the ratio of consecutive masses is controlled for every CM field with Weil data (\decl{abs_log_mass_ratio_sub_le}). The masses bound the dimensions of the rows (\decl{Data.finrank_rows_le_mass}).
\item \emph{Denominators.} The indices of the integral structures are bounded by lengths of Tate-twisted Selmer groups (\decl{denominatorLe_rowBudget}). Three constructions enter. Ribet's method turns congruences between lifts into columns, the Ribet columns (\decl{ribet_columns}). Twists, one for each $\ell$-adic embedding, whose first powers have few congruences form the fit families (\decl{exists_isFitFamily}). Taylor--Wiles primes in triangular order, each new Frobenius killing the earlier reciprocity laws for the even classes but not the new one, remove the even classes without a bound for them; they are the triangle primes (\decl{exists_isPrimeTriangle}). The allowance at~$\ell$ per unit of rank is the row budget (\decl{rowBudget}). The only bound used on the Selmer groups of the field itself is \decl{exists_length_shaOdd_le} (\cref{sec:cohomology}).
\item \emph{The inequality.} The forms of the chain are short (\decl{Data.short_forms}). There are enough of them (\decl{Data.enough_forms}). Control of the index of a large independent family of rows bounds the covolume of its lifts from below (\decl{Data.integral_forms_long}). These three bounds are played against the prime sum (\decl{Data.primeSum}). That sum runs over the prime powers~$\nu$ not split in~$k_d$ up to the largest scale~$a$ of the data (\cref{lem:primeterm}), weighted by $\Lambda(\nu)(1-(\tfrac{\nu}{d}))$ and by how the Frobenius of~$\nu$ moves the embeddings of the field. The output is a one-sided bound for the prime error~$R_{N_0}$ of \cref{sec:analytic-end} (\decl{eventually_primeError_le_rpow}). For every such $d$,
\begin{equation}\label{eq:onesided}
R_{N_0}(x)\le x^{8\varepsilon-1/2}\qquad\text{for all large }x .
\end{equation}
\end{enumerate}

\subsection{The analytic end}\label{sec:analytic-end}
For a modulus $M$ and a prime $d\equiv7\bmod8$ with $d\nmid M$, the prime error is
\[
R_M(x)=\sum_{\substack{\nu\le x\\ \nu\equiv 1\ (M)}}\Lambda(\nu)\Bigl(1-\Bigl(\frac{\nu}{d}\Bigr)\Bigr)\Bigl(\frac1\nu-\frac1x\Bigr)-\frac{\log x}{\varphi(M)}-\kappa ,
\]
with a real constant~$\kappa$ that removes the pole at $s=1$ below (\decl{primeError}). As $\int_\nu^\infty(1/\nu-1/x)x^{-s}\,dx=\nu^{-s}/(s(s-1))$, on $\operatorname{Re}s>1$ its Laplace transform is
\begin{multline*}
\int_1^\infty R_M(x)\,x^{-s}\,dx\\
=\frac{1}{\varphi(M)\,s(s-1)}\sum_{\xi}\Bigl(\frac{L'}{L}\bigl(s,\xi(\tfrac{\cdot}{d})\bigr)-\frac{L'}{L}(s,\xi)\Bigr)-\frac{1}{\varphi(M)(s-1)^2}-\frac{\kappa}{s-1},
\end{multline*}
the sum over the characters $\xi$ modulo~$M$, with $\xi$ and $\xi(\frac{\cdot}{d})$ taken as characters modulo $M$ and~$Md$. The development proves that it is polar (\decl{isPolar_primeError}). In the sense of its definition (\decl{IsPolar}), this means that it continues meromorphically, it is analytic on $\operatorname{Re}s\ge 1$ after multiplication by $s-1$, and in $\operatorname{Re}s>0$ it has at most simple poles, the residue at a point~$s$ with $0<\operatorname{Re}s<1$ being
\[
\sum_{\xi\bmod M}\frac{\ord_{s}L(s,\xi)-\ord_{s}L(s,\xi(\frac{\cdot}{d}))}{\varphi(M)\,s(1-s)} .
\]
Landau's lemma for Laplace transforms of functions of one sign turns \eqref{eq:onesided} into non-vanishing (\decl{entireL_ne_zero_of_primeError_le}). Given $\beta>\tfrac12$ and a zero~$\rho$ with $\operatorname{Re}\rho>\beta$, choose $d$ so that the twists $L(s,\xi(\frac{\cdot}{d}))$ have no zero with $\operatorname{Re}s\ge\beta$ and $|\operatorname{Im}s|\le|\operatorname{Im}\rho|$ (\decl{exists_entireL_quadTwist_ne_zero}). Then the residue at~$\rho$ is a non-zero multiple of $\sum_\xi\ord_\rho L(s,\xi)$, and Landau's lemma forces it to vanish. With $\beta=\tfrac12+8\varepsilon$ and $\varepsilon\to0$ this is the half-plane form of GRH (\decl{New.grh}). The functional equation then puts the zeros on the line (\decl{New.zeros_on_line}). The development also uses polarity inside the proof of~\eqref{eq:onesided}. There the only term of its main inequality indexed by primes is, up to a term free of primes, a combination of two prime errors, and its window lemma \decl{IsPolar.exists_window_sub_mul_le}, applied to these, turns the inequality into~\eqref{eq:onesided}. The combination comes from the following identity, which \cref{sec:proof} carries to~$E$.

\begin{lemma}\label{lem:primeterm}
The infinite places of $k_d(\zeta_{N_1})$ form a group isomorphic to $\Gal(k_d(\zeta_{N_1})/k_d)\cong(\Z/N_1)^\times$. For $\nu$ prime to~$N_1$ let $v_\nu$ be the place of class~$\nu$, and let $v_\nu=1$ otherwise. The data of the chain fix scales $x<x_1<a$, a set~$\Theta$ of thick places, each of class~$-1$ modulo~$N_0$, and the set~$\mathcal T$ of tops, the places of class~$1$ modulo~$N_0$. Put $w(\sigma)=a/x$ for $\sigma\in\Theta$ and $w(\sigma)=a/x_1$ for the other places. For real~$y$ and a place~$\sigma$, the prime sum at~$\sigma$ is
\begin{equation}\label{eq:primesum}
P(y,\sigma)=\sum_{1\le\nu\le a}\Lambda(\nu)\Bigl(1-\Bigl(\frac{\nu}{d}\Bigr)\Bigr)\Bigl(\frac{y}{\nu}-w(v_{-\nu}\sigma)\Bigr)^{+} .
\end{equation}
Then
\begin{equation}\label{eq:remainder}
\sum_{\tau\in\mathcal T}\bigl(P(a,\tau)-A\bigr)=a\Bigl(\#\Theta\,\bigl(R_{N_0}(x)-R_{N_0}(x_1)\bigr)+\#\mathcal T\,R_1(x_1)\Bigr),
\end{equation}
where $A=a(\log a-1-c_d-\bar w)$, with $c_d$ a constant depending only on~$d$ and $\bar w$ the mean of $\log w$ over the infinite places.
\end{lemma}

The prime sum~\eqref{eq:primesum} is \decl{Data.primeSum}. The identity~\eqref{eq:remainder} is \decl{Data.remainder_eq}, and it rests on a count. As the tops have class~$1$ and the thick places class~$-1$ modulo~$N_0$, a place $v_{-\nu}\tau$ with $\tau\in\mathcal T$ can be thick only if $\nu\equiv1\bmod N_0$. For such~$\nu$ the map $\tau\mapsto v_{-\nu}\tau$ sends $\mathcal T$ onto the places of class~$-1$ modulo~$N_0$, so exactly $\#\Theta$ tops are sent into~$\Theta$.

\paragraph{The main inequality.}
Let $m$ be the number of lifts in the chain, an integer in $[\sqrt x,2\sqrt x]$, let $a$ be the least multiple of~$N_1$ that is at least~$xb$, and let $\mathcal W$ be the space of rows. The error unit is $\mathcal B=\varphi(N_1)\,a\,(\log b)^3$, with $\varphi(N_1)$ the number of infinite places of the field (\decl{Data.budget}). The remainder $\mathrm{rem}=\sum_{\tau\in\mathcal T}(P(a,\tau)-A)$ is the left side of~\eqref{eq:remainder}, the prime sum at the tops at order~$a$ less its expected value (\decl{Data.remainder}). For a family~$\mathcal F$ of rows, $e^{\mathcal V}$ bounds the squared covolume of their lifts at every automorphism of~$\C$, and $\mathcal I$ bounds the logarithm of the index that makes the lifts integral at every prime (\decl{Data.IndexLe}). The main term~$\mathfrak h$ is $m$ times the rank of the columns times the cost of one direction (\decl{Data.mainHeight}). That cost is a sum over the infinite places~$\sigma$ of the logarithmic size of a jet at~$\sigma$, the value at~$0$ of a derivative of a theta product, less the divisibility $P(w(\sigma),\sigma)$ forced on it.

The development's Theorems~A (short forms) and~B (enough forms) give a family of $\#\mathcal F\ge(1-4b^{-2})\dim\mathcal W$ independent rows with $\mathcal I\le5\dim\mathcal W\,\mathcal B\log(1+b^2)$ and $\mathcal V=\#\mathcal F\,(\mathfrak h-m\,\mathrm{rem}+\mathcal B\log b)$ (\decl{Data.exists_family_covolumeSq_le}). Its Theorem~C (integral forms are long) bounds the covolume of every such family from below (\decl{Data.integral_forms_long}). For this family the two bounds give
\[
\mathfrak h-3\,\mathcal B\log b\;\le\;\frac{\mathcal V+2\mathcal I}{\dim\mathcal W}\;\le\;\mathfrak h-m\,\mathrm{rem}+\mathcal B\log b+4x^{99}+10\,\mathcal B\log(1+b^2).
\]
Both bounds are needed, the upper and the lower, and the main term~$\mathfrak h$ they share cancels; over~$E$ both are proved again (\cref{sec:assembly}). The errors are at most $(\log b)^2\mathcal B$ on the scales of the data, which gives the main inequality (\decl{star_inequality}):
\begin{equation}\label{eq:star}\tag{$\star$}
m\,\mathrm{rem}\le(\log b)^2\,\mathcal B .
\end{equation}

\paragraph{How it counts primes.}
Primes enter through divisibility. For $p$ inert in~$k_d$ and $\nu=p^e$ with $e$ positive and odd, the Frobenius partner $v_{-\nu}\sigma$ of a place~$\sigma$ is its image under the Frobenius at~$\nu$ followed by complex conjugation (\cref{sec:places}). The contribution of~$\nu$ to the local divisibility asked at order~$y$ and place~$\sigma$ is exactly $(y/\nu-w(v_{-\nu}\sigma))^+$, with $w$ the weight of \cref{lem:primeterm}. At $p=d$ each positive exponent contributes half this positive part. These local asks, multiplied by $\log p$ and summed, give the divisibility asked at~$\sigma$ at order~$y$, which is $P(y,\sigma)/2$ for $y\le a$. Each of the $m$ lifts gains this divisibility at order~$a$ at the tops, and at the weight $w(\sigma)$ at every place, which $\mathfrak h$ accounts for (\decl{Data.gain}). Dividing the lifts by these powers of the primes $p<x_1$, less losses of total logarithm at most~$\mathcal B$, keeps them integral up to a small index and divides every squared norm by $\exp(m\sum_{\tau\in\mathcal T}P(a,\tau))$, besides the prime sums inside~$\mathfrak h$. The level~$\mathcal N$ is chosen so that $\#\mathcal T\,a\log\mathcal N$ balances $m\,\#\mathcal T$ times the excess of the size of a jet of order~$a$ over~$A$ (\decl{Data.heightPerRow_le}). The lower bound, the product formula for the ratio of the covolumes of the chain and of its twists, one twist for each $p$-adic embedding, contains~$\mathfrak h$ but not the prime sum at the tops. So~\eqref{eq:star} bounds that sum above its mean. Where the place $v_{-\nu}\tau$ of a top~$\tau$ is thick, which happens for $\nu\equiv1\bmod N_0$ at exactly $\#\Theta$ tops, $P(a,\tau)$ counts~$\nu$ up to~$x$, with weight $a(1/\nu-1/x)$, and elsewhere up to~$x_1$; summed over the tops this is~\eqref{eq:remainder}. As the errors do not grow with~$m$, dividing~\eqref{eq:star} by $m\,a\,\#\Theta$, with $\#\Theta\ge\#\mathcal T/\log b$ and $\varphi(N_1)=\varphi(N_0)\,\#\mathcal T$, gives
\[
R_{N_0}(x)-R_{N_0}(x_1)+\frac{\#\mathcal T}{\#\Theta}\,R_1(x_1)\le\frac{\varphi(N_0)(\log b)^6}{m}\le\varphi(N_0)\,x^{6\varepsilon-1/2} .
\]
The saving is $1/m$, and $m\ge\sqrt x$ makes it $x^{-1/2}$. The place $v_{-\nu}\sigma$ is what this paper changes. Over~$E$ it is $\sigma$ multiplied on the left by an element restricting to the Frobenius of~$\nu$ in $S_3=\Gal(L/\Q)$, and as the tops and the thick places are trivial on~$L$, the count of thick places weights~$\nu$ by $f=(1+\sgn+2\chi_{\std})/6$ (\cref{lem:partners,lem:thick}).

\section{The field and its \texorpdfstring{$L$}{L}-functions}\label{sec:field}

We take $37\mid N_0$ throughout and run the chain on
\[
E=L\cdot k_d(\zeta_{N_1}) .
\]
Then $F=\Q(\sqrt{37})\subset\Q(\zeta_{37})\subset k_d(\zeta_{N_1})$, so $\Gal(E/k_d(\zeta_{N_1}))\cong\Gal(L/F)$ is cyclic of order three and $E$ is not abelian over~$\Q$; $E$ is CM (\cref{lem:E}), and \cref{fig:fields} shows the fields. The facts special to $K$ are collected here. The point is that $\zeta_K(s)/\zeta(s)$ is the Hecke $L$-function of a cubic ray class character of the real quadratic field $F=\Q(\sqrt{37})$. So the twists the method needs are Hecke $L$-functions of~$F$ with explicit conductors, and none of them is attached to a real character.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:field}
Let $K=\Q(\alpha)$ with $\alpha^3-\alpha^2-3\alpha+1=0$, let $L$ be its Galois closure, and $F=\Q(\sqrt{37})$.
\begin{enumerate}
\item $\Z[\alpha]$ is the ring of integers of $K$, of discriminant $148=2^2\cdot 37$; $K$ is totally real; $L=K(\sqrt{37})$ is totally real of degree~$6$ with group $S_3$, and $F\subset L$.
\item $F$ has class number one, fundamental unit $6+\sqrt{37}$ of norm $-1$, and $2$ is inert in~$F$.
\item The ray class group of $F$ modulo $2\cO_F$, and also modulo $2\infty_1\infty_2$, is cyclic of order three, and its class field is~$L$.
\item If $\psi_3$ generates its characters and $\sigma$ generates $\Gal(F/\Q)$, then $\psi_3\circ\sigma=\psi_3^{-1}$.
\item $|d_L|=2^4\cdot 37^3=810448$, and the root discriminant of $L$ is $810448^{1/6}<10$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and~(b) are the records 3.3.148.1 and 2.2.37.1 of the LMFDB~\cite{LMFDB}. In~(a), $\sqrt{148}=2\sqrt{37}$ lies in~$L$ and not in~$K$, so $L=K(\sqrt{37})$. In~(b), the fundamental unit $2a+5$ of the record, with $a=(1+\sqrt{37})/2$, is $6+\sqrt{37}$, of norm $36-37=-1$.

(c) The sequence $\cO_F^\times\to(\cO_F/2)^\times\cong\F_4^\times\to\mathrm{Cl}_{2}(F)\to\mathrm{Cl}(F)=1$ is exact, and $-1\equiv6+\sqrt{37}\equiv1\bmod 2$, so $\mathrm{Cl}_2(F)\cong\Z/3$. With the real places added, $-1$ has signs $(-,-)$ and $6+\sqrt{37}$ has signs $(+,-)$, which generate $\{\pm1\}^2$, so the narrow group is also $\Z/3$. The extension $L/F$ is cyclic of degree three. It is unramified above~$37$, where $L$ and $F$ both have ramification index two; it is totally and tamely ramified at the inert prime~$2$; and it is unramified elsewhere, at the real places included. So its conductor is $2\cO_F$, and $L$ is the class field.

(d) The non-trivial automorphism of $F$ acts on $\cO_F/2=\F_4$ by $x\mapsto x^2$, which is inversion on $\F_4^\times$.

(e) By the conductor--discriminant formula for the characters $1$, $\sgn$ and the two-dimensional $\std$ of $S_3$, whose conductors are $1$, $37$ and $148$, we get $|d_L|=37\cdot 148^2$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{lem:Lfunctions}
Let $\std$ be the two-dimensional irreducible representation of $\Gal(L/\Q)\cong S_3$ and $\chi_{37}$ the quadratic character of conductor~$37$. Then
\[
\zeta_K(s)=\zeta(s)\,L(s,\std),\qquad L(s,\std)=L_F(s,\psi_3),\qquad \zeta_L(s)=\zeta(s)\,L(s,\chi_{37})\,L(s,\std)^2 .
\]
\end{lemma}

\begin{proof}
The permutation representation of $S_3$ on the three embeddings of $K$ is $1+\std$, and the regular representation is $1+\sgn+2\std$, with $\sgn$ cutting out~$F$; Artin's formalism gives the first and third identities. The restriction of $\std$ to $A_3=\Gal(L/F)$ is $\psi_3+\psi_3^{-1}$, so $\std=\Ind_{F}^{\Q}\psi_3$ by Frobenius reciprocity, and Artin $L$-functions are invariant under induction~\cite[VII (10.4)]{Neukirch}.
\end{proof}

For a Dirichlet character~$\chi$ write $\Psi_\chi$ for the primitive Hecke character of~$F$ that induces $\psi_3\cdot(\chi\circ\Nm)$. By the projection formula $\Ind(\psi_3)\otimes\chi\cong\Ind(\psi_3\cdot\chi|_{G_F})$~\cite[\S7.2]{SerreLinear}, and $\chi|_{G_F}$ corresponds to $\chi\circ\Nm$, so
\[
L(s,\std\otimes\chi)=L_F(s,\Psi_\chi),\qquad \operatorname{cond}(\std\otimes\chi)=37\cdot\Nm\ff_{\Psi_\chi}
\]
\cite[VII (11.7)]{Neukirch}.

\begin{lemma}\label{lem:notreal}
For every Dirichlet character~$\chi$, the order of $\Psi_\chi$ is divisible by three. In particular no $\Psi_\chi$ is trivial or real, and every $L_F(s,\Psi_\chi)$ is entire.
\end{lemma}

\begin{proof}
$\chi\circ\Nm$ is fixed by~$\sigma$, so $\Psi_\chi/(\Psi_\chi\circ\sigma)=\psi_3/(\psi_3\circ\sigma)=\psi_3^2$ by \cref{lem:field}(d). If the order of $\Psi_\chi$ were prime to three, so would be the order of this quotient, which is three. As $\Psi_\chi$ is not trivial, $L_F(s,\Psi_\chi)$ is entire by Hecke's theorem~\cite[\S2C]{ThornerZaman}.
\end{proof}

The twists the method uses are the following. Fix a character $\xi$ modulo~$N_0$ and let $\Psi=\Psi_\xi$. Let $\mathcal D$ be the set of primes $d\equiv 7\bmod 8$ with $d\nmid 74N_0$, and for $d\in\mathcal D$ put $\Psi_d=\Psi\cdot(\chi_{-d}\circ\Nm)$, where $\chi_{-d}$ is the Kronecker character of~$\Q(\sqrt{-d})$.

\begin{lemma}\label{lem:twists}
Let $d\in\mathcal D$.
\begin{enumerate}
\item $(\frac{n}{d})=\chi_{-d}(n)$ for every $n\ge1$, so $\xi(\frac{\cdot}{d})$ and $\xi\chi_{-d}$ agree on integers prime to $N_0d$, and $L(s,\std\otimes\xi(\frac\cdot d))$ and $L_F(s,\Psi_d)$ differ by finitely many Euler factors at primes dividing~$N_0d$.
\item $\Psi_d$ is primitive of conductor $\ff_\Psi\cdot d\cO_F$, so its analytic conductor is $Q_{\Psi_d}=37\cdot\Nm\ff_\Psi\cdot d^2$.
\item $\Psi_d$ has the same sign at both real places, given by the parity $\mu=1-\mu(\xi)\in\{0,1\}$, where $\xi(-1)=(-1)^{\mu(\xi)}$.
\item With $a_\Psi(n)=\sum_{\Nm\fa=n}\Psi(\fa)$ one has $a_{\Psi_d}(n)=\chi_{-d}(n)a_\Psi(n)$, and likewise for the coefficients $\check a_\Psi(n)$ of $1/L_F(s,\Psi)$.
\item $2\mid\ff_\Psi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For odd $n$ prime to~$d$, quadratic reciprocity and $d\equiv 3\bmod 4$ give $(\frac{-d}{n})=(\frac{n}{d})$; at $n=2$ both sides are~$1$, since $d\equiv 7\bmod 8$. (b) The prime $d$ is unramified in~$F$ and $-d\equiv 1\bmod 4$, so $\chi_{-d}\circ\Nm$ is unramified away from~$d$ and has exponent one at each prime above~$d$, the local norm being onto $\Z_d^\times$; and $d\nmid\ff_\Psi$, which divides $N_0\cO_F$. (c) $\psi_3$ is trivial at the real places by \cref{lem:field}(c), $\xi\circ\Nm$ has the sign $\xi(-1)$ at each of them, and $\chi_{-d}(-1)=-1$. (d) $(\chi_{-d}\circ\Nm)(\fa)=\chi_{-d}(\Nm\fa)$, and both sides are multiplicative. (e) On $\cO_{F,2}^\times$ the component of $\psi_3$ has order three, while every finite-order character of $\Z_2^\times\cong\Z/2\times\Z_2$, and so the component of $\xi\circ\Nm$, has order a power of two.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}\label{lem:euler}
Let $M$ be a multiple of $74$ and $\psi$ a Dirichlet character modulo $M$, and put $L(s,\std\otimes\psi)=\prod_{p\nmid M}\det(1-\psi(p)\std(\Frob_p)p^{-s})^{-1}$. Then
\[
L(s,\std\otimes\psi)=L_F(s,\Psi_\psi)\prod_{\fp\mid M,\ \fp\nmid\ff_{\Psi_\psi}}\bigl(1-\Psi_\psi(\fp)\Nm\fp^{-s}\bigr).
\]
No factor is removed at~$2$, and the factor at the prime above~$37$ is removed exactly when it does not divide $\ff_{\Psi_\psi}$. On $\operatorname{Re}s>1$, $-\frac{L'}{L}(s,\std\otimes\psi)=\sum_{p\nmid M}\sum_{i\ge1}\psi(p)^i\tr\std(\Frob_p^i)\log p\,p^{-is}$.
\end{lemma}

\begin{proof}
For $p\nmid M$ the inverse local factor of $L_F(s,\Psi_\psi)$ at~$p$ is the determinant: if $p$ splits in~$F$, $\Frob_p\in A_3$ has eigenvalues $\psi_3(\fp)$ and $\psi_3(\fp')$; if $p$ is inert, $\Frob_p$ is a transposition and the inverse factor is $1-\psi(p)^2p^{-2s}$, as $\psi_3(p\cO_F)=1$ for odd~$p$. At $\fp\mid M$ the left side has no factor. The prime $2$ divides $\ff_{\Psi_\psi}$ by the argument of \cref{lem:twists}(e). The last formula follows from the Euler product.
\end{proof}

\begin{lemma}\label{lem:E}
Let $37\mid N_0$. Then $L\cap k_d(\zeta_{N_1})=F$, $[E:\Q]=3[k_d(\zeta_{N_1}):\Q]$, and $E$ is CM with maximal totally real subfield $E^+=L\cdot k_d(\zeta_{N_1})^+$. The extension $E/E^+$ is unramified at every finite place, $E$ contains a primitive $5040$-th root of unity, and $\rd_E\le\rd_L\cdot\rd_{k_d(\zeta_{N_1})}$.
\end{lemma}

\begin{proof}
$L\cap k_d(\zeta_{N_1})$ is abelian over $\Q$, contains~$F$ and lies in~$L$, so it is~$F$. The compositum of a totally real field and a CM field $C=C^+(\sqrt{-\gamma})$ is $T C^+(\sqrt{-\gamma})$ with $TC^+$ totally real and $-\gamma$ totally negative. Since $4\mid N_1$ and $N_1$ is not a prime power, $\Q(\zeta_{N_1})/\Q(\zeta_{N_1})^+$ is unramified at the finite places, and $E/E^+$ is its base change. $5040=2^4\cdot 3^2\cdot5\cdot7$ divides $N_1$. The root discriminant of a compositum is at most the product of those of its factors.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=2pt},lab/.style={font=\scriptsize,fill=white,inner sep=1pt}]
\node (Q) at (0,0) {$\Q$};
\node (K) at (-2.6,1.4) {$K$};
\node (F) at (-0.7,1.4) {$F$};
\node (kd) at (2.4,1.4) {$k_d$};
\node (L) at (-1.7,3.0) {$L$};
\node (B) at (1.6,3.2) {$k_d(\zeta_{N_1})$};
\node (Ep) at (-0.7,4.5) {$E^+$};
\node (E) at (0.5,5.9) {$E$};
\draw (Q) -- node[lab] {$3$} (K);
\draw (Q) -- node[lab] {$2$} (F);
\draw (Q) -- node[lab] {$2$} (kd);
\draw (K) -- node[lab] {$2$} (L);
\draw (F) -- node[lab] {$3$} (L);
\draw[gray] (F) -- node[lab,text=gray] {$\varphi(N_1)$} (B);
\draw (kd) -- node[lab] {$\varphi(N_1)$} (B);
\draw (L) -- node[lab] {$\varphi(N_1)/2$} (Ep);
\draw (Ep) -- node[lab] {$2$} (E);
\draw (B) -- node[lab] {$3$} (E);
\end{tikzpicture}
\caption{The fields of the proof, with the degrees of the extensions, for $37\mid N_0$. The grey edge is the inclusion $F\subset\Q(\zeta_{37})\subset k_d(\zeta_{N_1})$; $E=L\cdot k_d(\zeta_{N_1})$ and $E^+=L\cdot k_d(\zeta_{N_1})^+$.}\label{fig:fields}
\end{figure}

\section{Primes of the data that split completely}\label{sec:level}

For an abelian field the primes of the data split completely by a congruence alone. For $E\supseteq L$ they must also split completely in~$L$, a Chebotarev condition, and the moduli grow with~$x$. So the count has to be uniform in the modulus and has to survive an exceptional zero. Thorner and Zaman's Chebotarev theorem keeps the exceptional zero in the main term~\cite[Thm.~1.4]{ThornerZaman}, and Stark's bound for it~\cite[Thm.~1$'$]{Stark}, in the form of~\cite[Thm.~3.3]{ThornerZaman}, then gives a lower bound on every interval $(X,2X]$ with $\log X\ge C_1n_A(\log\cQ)^2$ (\cref{lem:TZ}). At the moduli the data use, powers of~$N_0d$, no exceptional zero occurs for large~$x$. A real character of $\Gal(L(\zeta_m)/L)$, a subgroup of index at most two in $(\Z/m)^\times$, extends to a character~$\phi$ of $(\Z/m)^\times$ with $\phi^4=1$, whose conductor divides $16\operatorname{rad}(N_0d)$. So these characters and their $L$-functions are finitely many and fixed, while $1-\lambda_1/\log\cQ\to1$. Stark's bound is kept because \cref{prop:split} is stated for every~$m$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:TZ}
Let $J/k$ be a Galois extension of number fields with group~$G$, let $A\le G$ be abelian, and let $n_A$ and $D_A$ be the degree and absolute discriminant of $J^A$. Let $Q_A$ be the largest absolute norm of the conductor of a character of~$A$, and put $\cQ=D_A\,Q_A\,n_A^{n_A}$ (\cite[(1-11), (3-1)]{ThornerZaman}); assume $\cQ\ge3$. There are absolute effective constants $C_1\ge1$ and $c_1>0$ such that, if $\log X\ge C_1n_A(\log\cQ)^2$,
\[
\#\{\fp\subset\cO_k\ \text{prime}: X<\Nm\fp\le 2X,\ \fp\ \text{unramified in }J,\ \Frob_\fp=1\}\ \ge\ \frac{c_1X}{|G|\,\cQ^{2}\log X}.
\]
\end{lemma}

\begin{proof}
Write $\pi_1(y)$ for the number of such primes with $\Nm\fp\le y$. By~\cite[Thm.~1.4]{ThornerZaman} with the class $\{1\}$, for $y\ge\cQ^{c_2}$,
\[
\pi_1(y)=\mathrm{MT}(y)\bigl(1+R(y)\bigr),\qquad \mathrm{MT}(y)=\frac{\Li(y)-\vartheta_1\Li(y^{\beta_1})}{|G|},\qquad |R(y)|\le C_0\,\cE(y),
\]
with $\cE(y)=\exp(-c_3\log y/\log\cQ)+\exp(-(c_3\log y/n_A)^{1/2})$ and absolute $C_0\ge1$, $c_2$, $c_3$. Here $\vartheta_1=1$ if the exceptional zero $\beta_1=1-\lambda_1/\log\cQ$, with $0<\lambda_1<1/8$, exists and $\vartheta_1=0$ otherwise. As $\cE$ decreases,
\[
\pi_1(2X)-\pi_1(X)\ge\bigl(\mathrm{MT}(2X)-\mathrm{MT}(X)\bigr)-C_0\cE(X)\bigl(\mathrm{MT}(2X)+\mathrm{MT}(X)\bigr).
\]
If $\beta_1$ exists, then $\beta_1>7/8$, as $\log\cQ\ge1$, and
\begin{align*}
\mathrm{MT}(2X)-\mathrm{MT}(X)&=\frac{1}{|G|}\int_{\beta_1}^1\bigl((2X)^u-X^u\bigr)\frac{du}{u}\ge\frac{(2^{7/8}-1)(X-X^{\beta_1})}{|G|\log X}\\
&\ge\frac{0.52\min\bigl(1,(1-\beta_1)\log X\bigr)X}{|G|\log X};
\end{align*}
if it does not, the difference is at least $0.5X/(|G|\log X)$. Also $\mathrm{MT}(2X)+\mathrm{MT}(X)\le 8X/(|G|\log X)$ for large~$X$. Stark's bound~\cite[Thm.~3.3]{ThornerZaman}, $\lambda_1\ge c_S\cQ^{-2}$ with $c_S\in(0,1]$ absolute, gives $(1-\beta_1)\log X\ge c_S\cQ^{-2}$ once $\log X\ge\log\cQ$. So
\[
\pi_1(2X)-\pi_1(X)\ge\frac{X}{|G|\log X}\bigl(0.5\,c_S\cQ^{-2}-8C_0\cE(X)\bigr).
\]
With $c'=\log(64C_0/c_S)\ge0$ and $\log\cQ\ge1$, each term of $\cE(X)$ is at most $c_S\cQ^{-2}/(64C_0)$ as soon as $\log X\ge n_A(2+c')^2(\log\cQ)^2/c_3$. So $C_1\ge\max((2+c')^2/c_3,c_2,1)$, taken large enough for the bound on $\mathrm{MT}$, gives the lemma with $c_1=c_S/4$.
\end{proof}

\needspace{5\baselineskip}
\begin{proposition}\label{prop:split}
Let $L'$ be a Galois number field of degree $n\ge2$ and absolute discriminant~$D$. For every $m\ge1$ and every~$X$ with $\log X\ge C_1n\,(n\log m+\log(Dn^n))^2$,
\[
\#\{p\in(X,2X]:\ p\equiv1\bmod m,\ p\ \text{splits completely in }L'\}\ \ge\ \frac{c_1X}{n\,\varphi(m)\,D^2m^{2n}n^{2n}\log X}.
\]
\end{proposition}

\begin{proof}
Apply \cref{lem:TZ} with $k=\Q$, $J=L'(\zeta_m)$ and $A=\Gal(J/L')$, which restriction embeds in $(\Z/m)^\times$. The Artin symbol of a prime $\mathfrak P\nmid m$ of~$L'$ sends $\zeta_m$ to $\zeta_m^{\Nm\mathfrak P}$, so a totally positive $\gamma\equiv1\bmod^\times m\cO_{L'}$, whose norm $\prod_\tau\tau(\gamma)$ is $\equiv1\bmod m$ as $L'$ is Galois, has trivial symbol. So every character of~$A$ has finite conductor dividing $m\cO_{L'}$. Hence $Q_A\le m^n$, $\cQ\le Dm^nn^n$, $\cQ\ge D\ge3$ and $|G|\le n\varphi(m)$. A prime $p\in(X,2X]$ counted by the lemma is prime to~$m$, and $\Frob_p=1$ in~$J$ gives $p\equiv1\bmod m$ and $p$ split completely in~$L'$.
\end{proof}

We apply this to $L'=L$, with $n=6$ and $D=2^4\cdot37^3$.

\begin{corollary}\label{cor:windows}
Let $M$ be a positive multiple of~$4$ and $A\ge1$ an integer. For all large~$W$, every integer $k\ge2$ with $M^k\le W^A$ and every $U\in[W,W^A]$, there is a prime $p\equiv1\bmod M^k$ that splits completely in~$L$, with $\log p\in[U,U+W]$.
\end{corollary}

This is the development's window lemma \decl{exists_prime_modEq_one_log_mem} with complete splitting in~$L$ added.

\begin{proof}
Put $m=M^k$ and $X=e^U$, and apply \cref{prop:split} with $L'=L$. As $\log m\le A\log W$, the threshold $C_1n(n\log m+\log(Dn^n))^2$ is $O_A((\log W)^2)$, which is at most $W\le\log X$ for large~$W$. The count is then at least $c_1e^U/(6\varphi(m)D^2m^{12}6^{12}U)\ge c\,e^W/W^{14A}$ for a constant $c>0$, which is at least~$1$ for large~$W$. The interval $(X,2X]$ lies in $[e^U,e^{U+W}]$, as $\log2\le W$. Finally $16\mid m$, so $p\equiv1\bmod16$ and $p\ne2,37$; so $p$ is unramified in~$L$, and its complete splitting means that $x^3-x^2-3x+1$ has three distinct roots modulo~$p$.
\end{proof}

The development's construction of the data (\decl{exists_data}) makes one call of its window lemma, at $M=N_0d$, a fixed~$A$, $W=x^{\varepsilon/6}$ and $k=2(r+6)$. From it come the windows of the class-group pigeonhole, at $U=10W^6+2iW$ for $0\le i\le h(k_d)$, and the windows of the level, at $U\in[100\log b,2^r]$ with length $\sqrt{\log b}$ (\decl{Data.exists_prime_window}), after widening $W\le\sqrt{\log b}$. With \cref{cor:windows} in place of the window lemma, each of these windows contains primes that split completely in~$L$. The pigeonhole, which produces $g_0g_1=\varpi\bar\varpi$, uses only that the primes of its windows are $\equiv1\bmod N$ and lie in disjoint windows, and is unchanged. For~$E$ the window property of the data asks in addition that its prime split completely in~$L$, and the level~$\mathcal N$ is chosen from it as in the development, at a point of $[100\log b,2^r]$ that depends on~$x_1$. The stronger property implies the development's, so the level keeps every property that the development's proofs read of it, and it splits completely in~$L$. As the property holds at every point of $[100\log b,2^r]$, the level of every datum the chain uses, the datum~$D'$ of \cref{sec:assembly} included, splits completely in~$L$. The primes $g_0,g_1$ are chosen among the primes of their windows that split completely in~$L$, and $D'$ keeps those of~$D$. A prime $\equiv1\bmod N_1d$ that splits completely in~$L$ splits completely in~$E$ (\cref{lem:partners}(e)), so the level has residue degree~$1$ at every prime of~$E$ above it, which the lifts use (\decl{Data.isSplitLevel_nonInducedPlaces}).

\section{The choice of \texorpdfstring{$d$}{d}}\label{sec:choice}

The endgame needs, besides the development's choice of~$d$ for Dirichlet $L$-functions, one for the degree-two family $L(s,\std\otimes\xi(\frac{\cdot}{d}))$, equal to $L_F(s,\Psi_d)$ up to the finitely many Euler factors at primes dividing~$N_0d$ that \cref{lem:euler} removes, each vanishing only on $\operatorname{Re}s=0$ (\cref{lem:twists}).

\needspace{5\baselineskip}
\begin{theorem}[the choice of $d$]\label{thm:choice}
Let $37\mid N_0$, $\beta>\tfrac12$, $y\ge0$, and let $a$ be a unit modulo $N_0$ such that every prime $\equiv a\bmod N_0$ is $\equiv7\bmod8$. There is a prime $d\equiv a\bmod N_0$ such that, for every character $\xi$ modulo $N_0$, none of
\[
L\bigl(s,\xi(\tfrac{\cdot}{d})\bigr),\qquad L\bigl(s,\chi_{37}\xi(\tfrac{\cdot}{d})\bigr),\qquad L\bigl(s,\std\otimes\xi(\tfrac{\cdot}{d})\bigr)
\]
vanishes on $\operatorname{Re}s\ge\beta$, $|\operatorname{Im}s|\le y$.
\end{theorem}

The development deduces its choice of~$d$ (\decl{exists_entireL_quadTwist_ne_zero}) from a zero-density bound by a sum over the primes of a residue class. We follow its proof of that bound (\decl{zero_density_quadTwist}, its form of the zero-density estimates for real characters of Jutila~\cite{Jutila} and Heath-Brown~\cite[Thm.~3]{HeathBrown}), a three-lines argument with theta series and a mean value over~$d$. The argument carries over to the twists of $L(s,\std\otimes\xi)$, of degree two over~$\Q$, with three changes. The gamma factor becomes $\Gamma_\R(s+\mu)^2$, with kernel $x^\mu K_0(2\pi x)$; Poisson summation becomes Hecke's theta transformation over~$F$; and the Pólya--Vinogradov mean square becomes Heath-Brown's large sieve for real characters~\cite[Cor.~3]{HeathBrown}. Write $g_\mu(x)=x^\mu e^{-\pi x^2}$ and $\Gamma_\mu(s)=\int_0^\infty g_\mu(x)x^{s-1}dx=\Gamma_\R(s+\mu)/2$, with $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$, as in the development.

\begin{lemma}\label{lem:kernel}
Let $\mu\in\{0,1\}$ and, for $x>0$, $k_\mu(x)=\int_0^\infty g_\mu(x/v)g_\mu(v)\,dv/v$. Then $k_\mu(x)=x^\mu K_0(2\pi x)$, $\int_0^\infty k_\mu(x)x^{s-1}dx=\Gamma_\mu(s)^2$ on $\operatorname{Re}s>0$, $|k_\mu(x)|\le C(1+\log^+(1/x))e^{-x}$ and $|k_\mu'(x)|\le C(1+1/x)e^{-x}$.
\end{lemma}

\begin{proof}
The Mellin transform of a Mellin convolution is the product of the transforms. The integrand is $x^\mu\exp(-\pi(x^2/v^2+v^2))$; the substitution $w=\pi v^2$ and $K_0(z)=\frac12\int_0^\infty\exp(-w-z^2/(4w))\,dw/w$~\cite[10.32.10]{DLMF} give $x^\mu K_0(2\pi x)$. The bounds follow from $k_\mu'(x)=\mu x^{\mu-1}K_0(2\pi x)-2\pi x^\mu K_1(2\pi x)$, as $K_0'=-K_1$~\cite[10.29.3]{DLMF}, and from $K_0(z)\sim-\log z$ and $K_1(z)\sim1/z$ at~$0$~\cite[10.30.2--3]{DLMF} and $K_0(z)\le(\pi/2z)^{1/2}e^{-z}$, $K_1(z)\le(\pi/2z)^{1/2}e^{-z}(1+3/(8z))$ for $z>0$~\cite[10.40.2 and \S10.40(ii)]{DLMF}.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}[the theta transformation over $F$]\label{lem:theta}
Let $\Psi\ne1$ be a primitive Hecke character of finite order of~$F$ with the sign $\mu$ at both real places, $Q_\Psi=37\cdot\Nm\ff_\Psi$, and $\Theta_\Psi(u)=\sum_{n\ge1}a_\Psi(n)k_\mu(nu)$ for $u>0$.
\begin{enumerate}
\item $\int_0^\infty\Theta_\Psi(u)u^{s-1}du=\Gamma_\mu(s)^2L_F(s,\Psi)$ for $\operatorname{Re}s>1$, and the same holds for $\Theta_c=\sum c(n)k_\mu(nu)$, $|c(n)|\le\tau(n)$, with $\sum c(n)n^{-s}$ in place of~$L$.
\item $\sqrt{Q_\Psi}\,u\,\Theta_\Psi(u)=W(\Psi)\,\overline{\Theta_\Psi(1/(Q_\Psi u))}$ with $|W(\Psi)|=1$.
\item $|\Theta_\Psi(u)|\le C_\Psi e^{-u}$; the identity of~(a) for $\Theta_\Psi$ holds on $\operatorname{Re}s>0$; and if $T>0$ and $Q_\Psi\le T^2$, then $\int_0^\infty|\Theta_\Psi(u)|u^{-1/2}du\le2\int_{1/T}^\infty|\Theta_\Psi(u)|u^{-1/2}du$.
\end{enumerate}
\end{lemma}

In the development, part~(a) is \decl{mellin_gaussianTheta_char}. Part~(b) is \decl{norm_gaussianTheta_functional_equation}, used there too only in absolute value. The last clause of~(c) is \decl{thetaTailIntegral_zero_le_two_mul}.

\begin{proof}
(a) $|a_\Psi(n)|\le\tau(n)$, so Fubini applies for $\operatorname{Re}s>1$. (b) By Hecke's functional equation in the form given by Rademacher~\cite[\S8, pp.~202--203]{Rademacher}, $\Lambda(s)=Q_\Psi^{s/2}\Gamma_\R(s+\mu)^2L_F(s,\Psi)$ is entire, as $\Psi$ has finite order and is not trivial, and $\Lambda(s)=W(\Psi)\Lambda(1-s,\bar\Psi)$ with $|W(\Psi)|=1$. Moreover $L_F(s,\Psi)$ has polynomial growth in $|\operatorname{Im}s|$ on $-\tfrac12\le\operatorname{Re}s\le\tfrac32$~\cite[Thm.~5, p.~204]{Rademacher}, hence, by the functional equation and Stirling's formula, on $-1\le\operatorname{Re}s\le2$. By Mellin inversion of~(a), $\Theta_\Psi(u)=\frac1{2\pi i}\int_{(2)}\Gamma_\mu(s)^2L_F(s,\Psi)u^{-s}ds$. The factor $\Gamma_\mu(s)^2$ decays like $e^{-\pi|\operatorname{Im}s|/2}$, and $\Gamma_\mu(s)^2L_F(s,\Psi)=Q_\Psi^{-s/2}\Lambda(s)/4$ is entire, so the line moves to $\operatorname{Re}s=-1$. There the integrand is $W(\Psi)Q_\Psi^{1/2-s}\Gamma_\mu(1-s)^2L_F(1-s,\bar\Psi)u^{-s}$, and the substitution $w=1-s$ gives $\Theta_\Psi(u)=W(\Psi)(\sqrt{Q_\Psi}\,u)^{-1}\Theta_{\bar\Psi}(1/(Q_\Psi u))$. Finally $\Theta_{\bar\Psi}=\overline{\Theta_\Psi}$, as $k_\mu$ is real. (c) For $u\ge1$, $|\Theta_\Psi(u)|\le\sum\tau(n)|k_\mu(nu)|\ll e^{-u}$. For $u<1$ the same trivial bound gives $|\Theta_\Psi(u)|\ll u^{-1}\log^2(2/u)$, which is $\ll Q_\Psi(1+\log Q_\Psi)^2$ on $[1/Q_\Psi,1]$, and below $1/Q_\Psi$ we use~(b). So the Mellin transform is holomorphic on $\operatorname{Re}s>0$, and~(a) extends by the identity theorem. For the fold, the substitution $v=1/(Q_\Psi u)$ on $(0,1/T)$ turns the integrand, by~(b), into $|\Theta_\Psi(v)|v^{-1/2}$ on $(T/Q_\Psi,\infty)$, and $T/Q_\Psi\ge1/T$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}[three lines in degree two]\label{lem:threelines}
Fix $\mu\in\{0,1\}$. For $c$ with $|c(n)|\le\tau(n)$ put $\Tail(c,1/T)=\int_{1/T}^\infty|\Theta_c(u)|u^{-1/2}du$. There is $C$ such that the following holds for all $\eta\in(0,1/18]$, $T\ge2$, every $\Psi$ as in \cref{lem:theta} with $Q_\Psi\le T^2$, and every zero $s$ of $L_F(s,\Psi)$ with $\tfrac12+9\eta\le\operatorname{Re}s\le1$: if $\Tail(a_\Psi,1/T)+\Tail(\check a_\Psi,1/T)\le T^{2\eta}$, then $|\Gamma_\mu(s)|^4\le CT^{-2\eta}\log^2(2T)$.
\end{lemma}

This is \decl{three_lines_bound_of_LFunction_eq_zero} with $\Gamma_\mu^2$ in place of $\Gamma_\mu$; the factor $\log^2(2T)$ comes from the logarithmic singularity of~$K_0$.

\begin{proof}
We have $|\check a_\Psi(n)|\le\tau(n)$: at~$p$ the inverse Euler polynomial is $\prod_{\fp\mid p,\,\fp\nmid\ff_\Psi}(1-\Psi(\fp)X^{f_\fp})$, with $f_\fp$ the residue degree, of degree at most two, with coefficient of absolute value at most two at~$X$ and at most one at~$X^2$. Put $\gamma=\Gamma_\mu^2$, $f=\mathbf 1_{(1/T,\infty)}\Theta_{\check a_\Psi}$ and
\[
\Phi(z)=\gamma(z)^2-\gamma(z)L_F(z,\Psi)\int_0^\infty f(u)u^{z-1}du .
\]
By \cref{lem:theta}(c) and the decay of~$f$, $\Phi$ is holomorphic and bounded on $\tfrac12\le\operatorname{Re}z\le2$; let $B_\mu$ bound $|\Gamma_\mu|$ there. On $\operatorname{Re}z=\tfrac12$, \cref{lem:theta}(c) gives $|\gamma L_F(z,\Psi)|\le2\Tail(a_\Psi,1/T)$, and the integral is at most $\Tail(\check a_\Psi,1/T)$; so $|\Phi|\le B_\mu^4+T^{4\eta}$. On $\operatorname{Re}z=2$, \cref{lem:theta}(a) for $c=\check a_\Psi$ gives $\gamma/L_F=\int_0^\infty\Theta_{\check a_\Psi}u^{z-1}du$, so $\Phi(z)=\gamma L_F(z,\Psi)\int_0^{1/T}\Theta_{\check a_\Psi}(u)u^{z-1}du$. Since $|\Theta_{\check a_\Psi}(u)|\ll u^{-1}\log^2(2/u)$ for $u\le1$ and $\int_0^{1/T}\log^2(2/u)\,du\le3.5\log^2(2T)/T$, we get $|\Phi|\le C_2T^{-1}\log^2(2T)$. Put $A=(B_\mu^4+C_2)T^{4\eta}$. Hadamard's three-lines theorem with $\lambda=(\operatorname{Re}s-\tfrac12)/\tfrac32\ge6\eta$ gives $|\Phi(s)|\le A^{1-\lambda}(AT^{-1}\log^2(2T))^{\lambda}\le AT^{-6\eta}\log^2(2T)$. At the zero, $\Phi(s)=\Gamma_\mu(s)^4$.
\end{proof}

\needspace{5\baselineskip}
\begin{lemma}[the mean value]\label{lem:meanvalue}
Let $|c(n)|\le\tau(n)$ and $\mu\in\{0,1\}$. For every $\varepsilon>0$, uniformly in $X,T\ge2$,
\[
\sum_{d\in\mathcal D,\,d\le X}\Tail(c\chi_{-d},1/T)\ \ll_\varepsilon\ X^{\varepsilon}\bigl(XT^{\varepsilon}+X^{1/2}T^{1/2+\varepsilon}\bigr);
\]
in particular the sum is $\ll X^{1+2\varepsilon}$ for $T\ll X$.
\end{lemma}

\begin{proof}
Heath-Brown's Corollary~3~\cite[p.~238]{HeathBrown} states that
\[
\sum_{\chi\in\mathcal R(Q)}\Bigl|\sum_{n\le Y}a_n\chi(n)\Bigr|^2\ll_\varepsilon Q^\varepsilon Y^{1+\varepsilon}(Q+Y)\max_n|a_n|^2,
\]
where $\mathcal R(Q)$ is the set of real primitive characters of conductor at most~$Q$. The $\chi_{-d}$ with $d\in\mathcal D$, $d\le X$, are distinct elements of $\mathcal R(X)$. On a dyadic block, partial summation with $S(v)=\sum_{V<n\le v}c(n)\chi(n)$ and $w(v)=u|k_\mu'(vu)|$, and Cauchy--Schwarz, give
\[
\Bigl|\sum_{V<n\le2V}c(n)\chi(n)k_\mu(nu)\Bigr|^2\le2|S(2V)|^2k_\mu(2Vu)^2+2\int_V^{2V}\!w\,dv\int_V^{2V}\!|S(v)|^2w(v)\,dv .
\]
Summing over~$d$ and applying Corollary~3 to each $S(v)$ bounds the block sum by $X^{\varepsilon}V^{1+3\varepsilon}(X+V)K_V(u)^2$, where $K_V(u)=|k_\mu(2Vu)|+\int_{Vu}^{2Vu}|k_\mu'|\ll(1+\log^+(1/(Vu)))e^{-Vu/2}$ by \cref{lem:kernel}. Summing the $O(\log(2/u))$ blocks with $Vu\le1$ by Cauchy--Schwarz and the others by their exponential decay gives, after renaming~$\varepsilon$, $\sum_d|\Theta_{c\chi_{-d}}(u)|^2\ll X^{\varepsilon}(X+1/u)u^{-1-2\varepsilon}$ for $u\le1$; for $u\ge1$ the sum is $\ll Xe^{-u}$ trivially, as $|\Theta_{c\chi_{-d}}(u)|\ll e^{-u}$ there. By Cauchy--Schwarz over~$d$,
\begin{align*}
\sum_d\Tail(c\chi_{-d},1/T)&\le\int_{1/T}^\infty X^{1/2}\Bigl(\sum_d|\Theta_{c\chi_{-d}}(u)|^2\Bigr)^{1/2}\frac{du}{u^{1/2}}\\
&\ll X^{\varepsilon/2}\int_{1/T}^1\bigl(Xu^{-1}+X^{1/2}u^{-3/2}\bigr)u^{-\varepsilon}\,du+X,
\end{align*}
which is the bound stated.
\end{proof}

\begin{remark}
The development's own mean square (\decl{sum_sq_gaussianTheta_jacobiSym_le}) expands the square, bounds the diagonal and the pairs $m\ne n$ with $mn$ or $2mn$ a square trivially, and each other pair by Pólya--Vinogradov. In degree one the conductor is about~$d$ and the theta sums have length about $\sqrt X$, and this suffices. In degree two the conductor is about $d^2$ and the length about~$X$: there are about $X^2$ other pairs, and for the pairs with $mn$ of size comparable to~$X^2$ the Pólya--Vinogradov bound for $\sum_{d\le X}(\frac{mn}{d})$ is no better than the trivial one. The method then gives $X^{3/2+\varepsilon}$ in place of $X^{1+\varepsilon}$, which fails for every $\eta<\tfrac14$. The saving has to come from cancellation over the pairs, which is what Heath-Brown's theorem provides.
\end{remark}

\begin{proposition}\label{prop:density}
Let $\xi$ be a character modulo~$N_0$, $\eta\in(0,1/18]$ and $y\ge0$. The number of $d\in\mathcal D$, $d\le x$, for which $L(s,\std\otimes\xi(\frac\cdot d))$ has a zero with $\operatorname{Re}s\ge\tfrac12+9\eta$ and $|\operatorname{Im}s|\le y$ is $O(x^{1-\eta})$.
\end{proposition}

This is the counterpart of \decl{zero_density_quadTwist}. For the quadratic twists of a fixed modular elliptic curve an estimate of this kind is due to Perelli and Pomykała~\cite[Thm.~4]{PP}, from the same large sieve.

\begin{proof}
By \cref{lem:twists}(a) the zeros in question are zeros of $L_F(s,\Psi_d)$, since the removed Euler factors vanish only on $\operatorname{Re}s=0$; they have $\operatorname{Re}s\le1$ by the Euler product. Each $\Psi_d$ is primitive and non-trivial (\cref{lem:twists}(b), \cref{lem:notreal}) with the sign~$\mu$ at both real places, and $a_{\Psi_d}=\chi_{-d}a_\Psi$, $\check a_{\Psi_d}=\chi_{-d}\check a_\Psi$. Put $T^2=37\Nm\ff_\Psi\,x^2$, so that $Q_{\Psi_d}\le T^2$ for $d\le x$, and let $\gamma_0>0$ be the minimum of $|\Gamma_\mu(s)|^4$ on $[\tfrac12,1]\times[-y,y]$. For large~$x$, $CT^{-2\eta}\log^2(2T)<\gamma_0$, so by \cref{lem:threelines} every bad $d$ has $\Tail(a_\Psi\chi_{-d},1/T)+\Tail(\check a_\Psi\chi_{-d},1/T)>T^{2\eta}$. Summing with \cref{lem:meanvalue} at $\varepsilon=\eta/4$, the number of bad $d$ is $\ll T^{-2\eta}x^{1+\eta/2}\ll x^{1-\eta}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:choice}]
Let $\eta=\min(\beta-\tfrac12,\tfrac12)/9$. The primes $d\le x$ with $d\equiv7\bmod8$ and $d\nmid N_0$ for which $L(s,\psi(\frac\cdot d))$ has a zero in the box, for $\psi=\xi$ or $\chi_{37}\xi$, characters modulo~$N_0$, number $O(x^{1-\eta/2})$ by \decl{zero_density_quadTwist}. Those bad for $\std\otimes\xi$ number $O(x^{1-\eta})$ by \cref{prop:density}, and the primes dividing $74N_0$ are finitely many. There are $\varphi(N_0)$ characters~$\xi$. If every prime $\equiv a\bmod N_0$ were bad, $\sum_{p\equiv a\,(N_0)}1/p$ would converge, which it does not; this is the development's last step, now over three families.
\end{proof}

\section{Polarity}\label{sec:polarity}

For~$E$ the prime error weights a prime power by its Frobenius in $\Gal(L/\Q)$ as well. Let $f=f_1+f_{\sgn}\sgn+f_{\std}\chi_{\std}$ be a real class function on $S_3=\Gal(L/\Q)$, let $M$ be a multiple of~$74$ and $d$ an odd prime not dividing~$M$. For a prime power $n=p^k$, $k\ge1$, with $p\nmid74$, write $\Frob_n=\Frob_p^k$, a conjugacy class of~$S_3$, as $L$ is unramified outside~$74$. Put $\lambda_E(n)=0$ unless $n=p^k$ with $k\ge1$ and $n\equiv1\bmod M$, so that $p\nmid74$, and put
\[
\lambda_E(n)=\Lambda(n)\,\Bigl(1-\Bigl(\frac nd\Bigr)\Bigr)\,f(\Frob_n),
\]
and
\[
R_E(x)=\sum_{n\le x}\lambda_E(n)\Bigl(\frac1n-\frac1x\Bigr)-f_{\mathrm{pole}}\frac{\log x}{\varphi(M)}-\kappa_E,\qquad f_{\mathrm{pole}}=f_1+f_{\sgn},
\]
with the real constant $\kappa_E$ fixed below. For $f=1$ this is the development's \decl{primeError}. For $\pi\in\{1,\sgn,\std\}$ and a character $\psi$ modulo $M$ or~$Md$, write $L(s,1\otimes\psi)=L(s,\psi)$, $L(s,\sgn\otimes\psi)=L(s,\chi_{37}\psi)$ and $L(s,\std\otimes\psi)$ as in \cref{lem:euler}. Call $\pi\otimes\psi$ \emph{trivial} when $L(s,\pi\otimes\psi)$ is the $L$-function of the principal character of the same modulus; as $37\mid M$, this happens exactly for $(1,1)$ and $(\sgn,\chi_{37})$, and never for $\std$ (\cref{lem:notreal}) or for a twist by $(\frac\cdot d)$. Let $\tilde L(s,\pi\otimes\psi)$ be $L(s,\pi\otimes\psi)$, multiplied by $s-1$ when $\pi\otimes\psi$ is trivial, and put
\[
G_E(s)=\frac{1}{\varphi(M)}\Bigl[\sum_\pi f_\pi\sum_{\xi\bmod M}\Bigl(\frac{\tilde L'}{\tilde L}\bigl(s,\pi\otimes\xi(\tfrac\cdot d)\bigr)-\frac{\tilde L'}{\tilde L}(s,\pi\otimes\xi)\Bigr)-f_{\mathrm{pole}}\Bigr],\qquad\kappa_E=\operatorname{Re}G_E(1).
\]
Write $\Phi_E(s)=\int_0^\infty R_E(e^v)e^{(1-s)v}dv$ for $\operatorname{Re}s>2$, and
\[
\operatorname{res}_E(s)=\sum_\pi f_\pi\sum_{\xi\bmod M}\frac{\ord_s\tilde L(s,\pi\otimes\xi)-\ord_s\tilde L(s,\pi\otimes\xi(\frac\cdot d))}{\varphi(M)\,s(1-s)}
\]
for $s\ne0,1$, and $\operatorname{res}_E(0)=\operatorname{res}_E(1)=0$.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:polar}
The function $v\mapsto R_E(e^v)$ is polar with residue function~$\operatorname{res}_E$, in the sense of the development (\decl{IsPolar}). That is, it is measurable and $O(e^v)$ on $v\ge0$; $\Phi_E$ continues meromorphically to~$\C$; $(s-1)\Phi_E$ is analytic on $\operatorname{Re}s\ge1$; and $\lim_{z\to\rho}(z-\rho)\Phi_E(z)=\operatorname{res}_E(\rho)$ for every~$\rho$ with $\operatorname{Re}\rho>0$.
\end{proposition}

We follow the proof of \decl{isPolar_primeError} clause by clause, with~$f$ in place of~$1$. One classical fact on Hecke $L$-functions of~$F$ enters, for the characters $\Psi_\psi$ of \cref{lem:euler}, their non-vanishing on $\operatorname{Re}s\ge1$~\cite[\S2C]{ThornerZaman}:
\begin{equation}\label{eq:P}\tag{P}
L_F(s,\Psi_\psi)\ne0\qquad(\operatorname{Re}s\ge1).
\end{equation}

\begin{proof}
On $\operatorname{Re}s>1$, \cref{lem:euler} and its counterparts for $\pi=1,\sgn$ give the following identity, the sum being over the prime powers $n=p^k$, $k\ge1$, with $p$ prime to the modulus of~$\psi$, which is a multiple of~$74$, so that $\Frob_n$ is defined:
\[
\sum_n\Lambda(n)\psi(n)\tr\pi(\Frob_n)n^{-s}=\frac{\mathbf 1[\pi\otimes\psi\text{ trivial}]}{s-1}-\frac{\tilde L'}{\tilde L}(s,\pi\otimes\psi).
\]
Orthogonality, $\mathbf 1[n\equiv1\bmod M]=\varphi(M)^{-1}\sum_\xi\xi(n)$, and $\xi(n)(1-(\frac nd))=\xi(n)-\xi(\frac\cdot d)(n)$ give
\[
\sum_n\lambda_E(n)n^{-s}=G_E(s)+\frac{f_{\mathrm{pole}}}{\varphi(M)}\Bigl(\frac1{s-1}+1\Bigr).
\]
The coefficients satisfy $|\lambda_E(n)|\le2(|f_1|+|f_{\sgn}|+2|f_{\std}|)\Lambda(n)$, which gives measurability and the bound $O(e^v)$, and a direct computation of the transform gives
\[
\Phi_E(s)=\frac{G_E(s)/s-\kappa_E}{s-1}\qquad(\operatorname{Re}s>2).
\]
Every $\tilde L(s,\pi\otimes\psi)$ is entire and none vanishes identically. For $\pi=\std$ it is $L_F(s,\Psi_\psi)$, which is entire by \cref{lem:notreal}, times the finite Euler polynomials of \cref{lem:euler}. For $\pi=1$ and~$\sgn$ it is a Dirichlet $L$-function, entire unless $\pi\otimes\psi$ is trivial, and for the trivial pairs $(1,1)$ and $(\sgn,\chi_{37})$ it is $(s-1)L$, again entire. So $G_E$ is meromorphic on~$\C$, and hence so is $\Phi_E$. By~\eqref{eq:P} and its Dirichlet counterpart no $\tilde L$ vanishes on $\operatorname{Re}s\ge1$, and the removed Euler factors of \cref{lem:euler} do not vanish on $\operatorname{Re}s>0$; so $(s-1)\Phi_E=G_E(s)/s-\kappa_E$ is analytic on $\operatorname{Re}s\ge1$. As $\lambda_E$ is real, $G_E$ is real on $(2,\infty)$ and hence on $[1,\infty)$, so $(s-1)\Phi_E$ vanishes at $s=1$, which is the limit $\operatorname{res}_E(1)=0$. At $\rho\ne1$ with $\operatorname{Re}\rho>0$, $(z-\rho)\frac{\tilde L'}{\tilde L}(z)\to\ord_\rho\tilde L$, the order being finite as $\tilde L$ is entire and not identically zero; so $(z-\rho)\Phi_E(z)\to \operatorname{res}_E(\rho)$.
\end{proof}

\needspace{5\baselineskip}
\begin{proposition}[the Landau step for $E$]\label{prop:landau}
Let $\beta>\tfrac12$, let $\rho$ be a point with $\operatorname{Re}\rho>\beta$, and let $M=N_0$ and $d$ be as in \cref{thm:choice} with $y\ge|\operatorname{Im}\rho|$. Suppose $f_\pi\ge0$ for all~$\pi$ and $f_{\std}>0$. If $R_E(x)\le x^{\beta-1}$ for all large~$x$, then $L_F(\rho,\psi_3)\ne0$.
\end{proposition}

\begin{proof}
By the choice of~$d$, no twist $\tilde L(s,\pi\otimes\xi(\frac\cdot d))$ vanishes on $\operatorname{Re}s\ge\beta$, $|\operatorname{Im}s|\le y$, so the twisted orders in~$\operatorname{res}_E$ vanish at~$\rho$ and on the real interval $(\beta,1)$. For real $s\in(\beta,1)$ the remaining terms $f_\pi\ord_s\tilde L(s,\pi\otimes\xi)$ are non-negative, as $\tilde L$ is analytic there, and $s(1-s)>0$, so $\operatorname{res}_E(s)\ge0$; and $\operatorname{res}_E(s)=0$ for real $s\ge1$, by~\eqref{eq:P} and the value at~$1$. By \cref{prop:polar} the function $v\mapsto R_E(e^v)$ is polar in the development's sense with residue function~$\operatorname{res}_E$, and it is at most $e^{(\beta-1)v}$ for large~$v$. Landau's lemma (\decl{IsPolar.landau}) then gives $\operatorname{res}_E(\rho)=0$. Suppose $L_F(\rho,\psi_3)=0$. Then $\tilde L(s,\std\otimes1)$, which is $L(s,\std)$ without its Euler factors at the primes dividing~$N_0$, vanishes at~$\rho$, as these factors do not vanish on $\operatorname{Re}s>0$. So the numerator of $\operatorname{res}_E(\rho)$, a sum of non-negative terms, is at least $f_{\std}\ord_\rho\tilde L(s,\std\otimes1)>0$, a contradiction.
\end{proof}

This is the development's \decl{entireL_ne_zero_of_primeError_le} with $\operatorname{res}_E$ in place of its residue function.

\section{The cohomology step}\label{sec:cohomology}

The method bounds the denominators of its lattices by lengths of Tate-twisted Selmer groups of~$E$. Of these it uses, at each twist index $e\ge1$, only the subgroup of odd classes (\cref{def:sha}), and at $e=0$ the whole class group. No splitting into odd and even halves is used, and at $\ell=2$ one need not exist. In the development the field lies in a cyclotomic field and the step is written for that case. For a CM field the odd classes are a statement about its totally real subfield and characters of order at most two. The main conjecture for totally real fields at odd primes and Brumer--Stark over~$\Z$ at the prime~$2$ bound them by special values of $L$-functions, for every CM field whose maximal totally real subfield is not~$\Q$.

\subsection{What the step uses}\label{sec:consumes}
Let $E$ be a CM field, $c$ a complex conjugation, $\ell$ a prime, $\cO$ the ring of integers of a finite extension of $\Q_\ell$, $e\ge0$ and $\nu\ge0$, and let $\cyc$ be the $\ell$-adic cyclotomic character.

\needspace{5\baselineskip}
\begin{definition}\label{def:sha}
$\Shm(\ell,E,\cO,e,\nu)$ (\decl{shaOdd}) is the $\cO$-module of continuous cocycles $z\colon G_E\to\cO/\ell^\nu$ for the action through $\cyc^{-e}$ such that $z$ vanishes on the inertia groups at the places not above~$\ell$; $z$ vanishes, at each place $w\mid\ell$, on the inertia group if $e=0$ and on $D_w\cap\ker\cyc$ if $e\ne0$; and, if $e\ne0$, $z(cgc)=-z(g)$ for all $g\in G_E$.
\end{definition}

For $e\ge1$, the character components used in the cyclotomic development have $\psi(-1)=(-1)^{e+1}$; these are exactly the parities for which the primitive Dirichlet $L$-value at~$-e$ is non-zero. In the development the other cocycles never enter a length bound. The triangle-prime relations annihilate specified multiples of their tame values and give a coboundary relation for twice an even cocycle (\decl{exists_isPrimeTriangle}). The existence of these primes uses a detecting set of Galois elements and reciprocity laws that hold for every field of the development's kind (\decl{exists_isLaw}). The length of the odd classes enters the cost of the Tate-twisted cocycles as a hypothesis (\decl{hasTriangleCost_tateTwist}). Its proof takes sums and differences of cocycles and never divides by~$2$. For positive twists the sum with the conjugate supplies the even relations at the triangle primes, and the difference maps to the odd cocycles whose length enters the denominator bound. The only length bound on the Selmer groups of the field is \decl{exists_length_shaOdd_le}, which the row budget, the Ribet columns and the fit families use. Carried to $E=L\cdot k_d(\zeta_{N_1})$, the step's uses of the structure of its field are the four changes of \cref{sec:changes}, the places above $g_0$ and~$g_1$ included, the odd-class bound~\eqref{eq:oddE} in place of that bound, and the labels of the places and the size bounds of \cref{sec:slots}. Here $N=N_1d$, $t$ is the development's number of twists, and $v_\cO$ is the normalized valuation of~$\cO$.

At $E=L\cdot k_d(\zeta_{N_1})$ the chain uses the odd-class bound. There is an integer $X\ge1$ with
\begin{equation}\label{eq:oddE}
X\le2^{4(N+t+3)^{27}}h_E\qquad\text{and}\qquad\len_\cO\Shm(\ell,E,\cO,e,\nu)\le v_\cO(X)
\end{equation}
for every prime~$\ell$, every $\cO$ containing the roots of unity of order the exponent of $(\Z/N)^\times$, every $0\le e<t$ and every~$\nu$. The Ribet columns use the clause $X\ne0$ and the lengths, and the fit families use the size only through $\log X$ (\decl{exists_isFitFamily}). The case $e=0$ is immediate: the module is then $\operatorname{Hom}(\mathrm{Cl}(E),\cO/\ell^\nu)$, of length at most $v_\cO(h_E)$, for every totally complex field.

\subsection{The four changes}\label{sec:changes}
Fix an embedding of $E$ in $\bar\Q$ extending the development's embedding of $k_d(\zeta_{N_1})$.

\begin{enumerate}[label=\textup{(D\arabic*)},start=0]
\item\label{D0} \emph{The embedding.} $E$ is a CM field containing a primitive $5040$-th root of unity (\cref{lem:E}), and it lies in $L\cdot\Q(\zeta_{N})$, as $k_d(\zeta_{N_1})\subset\Q(\zeta_N)$. This replaces \decl{Data.algebraMap_mem_cycloField}.
\item\label{D1} \emph{A detecting set} (replacing \decl{exists_detecting_points_cocycles}). Let $E$ be a CM field contained in $L\cdot\Q(\zeta_N)$. For every prime $\ell$ there is a finite set $\Sigma\subset G_E$ such that every cocycle $G_E\to(\cO/\ell^\nu)(-e)$ unramified outside~$\ell$ that vanishes on~$\Sigma$ is zero, for all $\cO$, $\nu$ and~$e$; and $\#\Sigma\le y^{20}$ whenever $N\le y$, $\ell\le y^2$ and $y\ge3$.
\item\label{D2} \emph{Inertia above a large prime.} If $\ell\nmid N\cdot d_L$, an element of an inertia group above~$\ell$ fixes~$E$. This is used in \decl{exists_cycChar_pow_sub_one_dvd}, where $\ell>N$.
\item\label{D3} \emph{Roots of unity.} If $g$ fixes $\mu_N$ and fixes $L$ pointwise, then $g$ fixes~$E$ (replacing \decl{fixes_emb_of_fixes_rootsOfUnity}, which for~$E$ is false as stated, since an element that fixes $\mu_N$ can move~$L$). It is applied at the primes $g_0,g_1$ of the data, where it needs them split completely in~$L$ (\cref{cor:windows}), and at an inertia element above a prime not dividing $N d_L$, which fixes~$L$. The same splitting gives what the step uses at the places above $g_0,g_1$. As $g_i\equiv1\bmod N$ splits completely in $k_d(\zeta_{N_1})$ and in~$L$, it splits completely in~$E$, so its Frobenius in $\Gal(E/\Q)$ is trivial and the residue fields above it have $g_i$ elements.
\end{enumerate}

\begin{proof}[Proofs]
\ref{D0} and \ref{D3} hold because $E$ is generated by $L$ and $k_d(\zeta_{N_1})$. For \ref{D2}, an inertia group above~$\ell$ acts trivially on every subfield of $\bar\Q$ unramified at~$\ell$. For \ref{D1}, detection modulo~$\pi^k$, for a uniformizer~$\pi$ of~$\cO$, follows from detection modulo~$\pi$ by induction on~$k$. If $z$ vanishes on~$\Sigma$, its reduction modulo~$\pi$ is a cocycle of the same kind, hence zero, so $z=\pi z'$ with $z'$ a cocycle of the same kind modulo~$\pi^{k-1}$ that vanishes on~$\Sigma$. Modulo~$\pi$, the proof of \decl{exists_detecting_points_cocycles} applies with $\Q(\zeta_{N'})$, $N'=N\ell^2$, replaced by $E'=L(\zeta_{N'})$, which contains~$E$, is Galois over~$\Q$ and is totally complex: $G_{E'}$ lies in $G_E$ and in the kernel of $\cyc\bmod\ell^2$. The set $\Sigma$ consists of coset representatives of $G_E/G_{E'}$, at most $n'=[E':\Q]\le6N'$ of them, and the detecting points for homomorphisms on $G_{E'}$ that class field theory gives (\decl{exists_detecting_points_hom}). Their number is at most $\log_2$ of $h_{E'}$ times the index of the $N'$-th powers at the places above~$\ell$. The class number is at most $(2^{n'}|d_{E'}|)^{n'+1}$ (\decl{classNumber_le}). The index is at most $N'^{3n'}$ (\decl{index_pow_at_places_le}). With $|d_{E'}|\le|d_L|^{\varphi(N')}|d_{\Q(\zeta_{N'})}|^6\le810448^{N'}N'^{6N'}$ (the different of $E'$ over one factor divides the different of the other, extended to~$E'$), $\log_2810448<20$ and $\log_2N'\le N'$, one gets
\[
\#\Sigma\le6N'+(6N'+1)(26N'+6N'^2)+18N'^2=36N'^3+180N'^2+32N'.
\]
As $N'\le y^5$ and $u^3-36u^2-180u-32>0$ for $u\ge243$, this is at most $y^{20}$ for $y\ge3$.
\end{proof}

\subsection{The places, their labels and the size bounds}\label{sec:slots}

\paragraph{The places and their labels.} The infinite places of~$E$ form a group, transported from $\mathcal G=\Gal(E/k_d)$, and for~$E$ this group is not commutative. The class of a place (\decl{Parameters.placeClass}) is its image under the restriction $\mathcal G\to\Gal(B/k_d)\cong(\Z/N_1)^\times$, a homomorphism, with $B=k_d(\zeta_{N_1})$ the development's field. The cohomology step uses the places only through the group law and the class, that is, through the CM type and the thick places. The one statement of the step that takes the ratio of two places, the spacing of the thick places (\decl{placeClass_ratio}), uses the ratio only through its class, in a commutative group, so the order of the two factors does not matter; for~$E$ the ratio of $v$ to~$v'$ is $v'^{-1}v$. The action of Frobenius on the places, the tops and the thick places are the subject of \cref{sec:places}.

\paragraph{The size bounds.} The step uses three size statements whose terms depend on the field: bounds for the number of infinite places, for the root discriminant, and for the order of the group it chooses (\decl{Data.HasLogBound}). Their constant is the development's \decl{Parameters.c}, which we write~$c_\ast$: the sum of the constant~$C$ of the generator of the vacuum (\cref{sec:vacuum}), $2d+6$, $N_0$, $|c_d|$ and $\sum_\xi|\log|\Phi_{N_0}'(\xi)||$ over the primitive $N_0$-th roots of unity~$\xi$. For~$E$ the generator constant is $C_E=C_0+240^2+240$, so $c_\ast\ge C_0+240^2+240$, and $c_\ast\ge\max(64,N_0,d,\varphi(N_0))$ (\decl{Data.c_ge}). Let $\mathfrak n\in[x^5,3x^5]$ be the rank of the development's spaces and $t=5\mathfrak n$. \Cref{lem:sizes} replaces these three statements, which the development proves from the cyclotomic structure of~$B$ (\decl{Data.hasLogBound_f}, \decl{Data.hasLogBound_rootDisc}, and the bound for \decl{Data.chosenGroupOrder}).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:sizes}
At every datum:
\begin{enumerate}
\item $x^{11}\le\#\mathcal G\le e^{c_\ast}x^{11}(\log b)^{1/5}$, and $\#\mathcal G$ is even and at most~$N_1$;
\item $x^{10}\le\rd_E\le x^{12}$;
\item the product of the groups $\mathrm{GL}_{\mathfrak n t}(\cO_E/w)$ over the primes~$w$ of~$E$ that divide~$\bar\varpi$ has order at most $\exp(x^{32})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $X=\log x$, $H=\log\log b$ and $U=N_1/N_0$. The scale conditions of the data give $H\ge10^{12}c_\ast$, $X\ge100H$ and $6\log(10^6X)\le H$ (\decl{Data.scale}), and $x^{11}\le U\le x^{11}e^{H/5}$, as $U=3^{\lfloor\log_3r\rfloor+5}2^r$, where $2^r=m^{22}$ for the number~$m$ of lifts, $x^{1/2}\le m\le2x^{1/2}$ and $r\le32X$.

(a) As $N_0$ and~$N_1$ have the same prime divisors, $\#\mathcal G=3\varphi(N_1)=3\varphi(N_0)U$. So $\#\mathcal G\ge x^{11}$, and $\log\#\mathcal G\le\log(3c_\ast)+11X+H/5$, which is below $c_\ast+11X+H/5$ by $c_\ast-\log(3c_\ast)>58$. The number $\#\mathcal G$ is even, and $3\varphi(N_1)\le N_1$, as $6\mid N_0$ gives $N_1/\varphi(N_1)\ge3$.

(b) At the place of~$B$ where $\zeta\mapsto\eta$, the development's generator~$\gamma_B$ of $\mathfrak D_{B/\Q}$ has absolute value $\sqrt d\,|\Phi_{N_1}'(\eta)|=U\sqrt d\,|\Phi_{N_0}'(\eta^U)|$ (\decl{Parameters.infinitePlace_apply_varpi}), by differentiating $\Phi_{N_1}(Y)=\Phi_{N_0}(Y^U)$, and $\eta^U$ runs over the primitive $N_0$-th roots of unity, each equally often. The geometric mean of these sizes is~$\rd_B$, so $|\log\rd_B-\log U|\le\tfrac12\log d+\sum_\xi|\log|\Phi_{N_0}'(\xi)||\le c_\ast$. As $\rd_B\le\rd_E$ in the tower $E/B$, and $\rd_E\le\rd_L\rd_B$ (\cref{lem:E}) with $\rd_L=(2^4\cdot37^3)^{1/6}<10$,
\[
10X\le11X-c_\ast\le\log\rd_E\le11X+H/5+c_\ast+\log10\le12X ,
\]
with margins $X-c_\ast$ and $X-H/5-c_\ast-\log10$.

(c) As $\varpi\bar\varpi=g_0g_1$, the ideal $(\bar\varpi)$ is the product of a prime of~$k_d$ above~$g_0$ and one above~$g_1$, and as $g_0,g_1$ split completely in~$E$ (\cref{sec:level}), each has $\#\mathcal G$ primes of~$E$ above it, of norm~$g_i$. So the logarithm of the order is at most $\#\mathcal G(\mathfrak n t)^2\log(g_0g_1)$. By~(a), $(\mathfrak n t)^2\le2025x^{20}$ and $g_0g_1\le b^{22}$, the logarithm of this bound is at most $(11X+H/5+c_\ast)+(20X+22)+(H+100)$, which is below $32X$ by $X-6H/5-c_\ast-122>0$.
\end{proof}

Bound~(a) is used by the denominator bound, the one-place defect, the Ribet element and the twist fitting, and its last clause by the generator of the vacuum and the Gaussian estimate for the Galois conjugates of the jets; (b) by the class-number bound of the twist fitting; and (c) by the twist fitting. These include the size inequality that the bound~\eqref{eq:oddE} must meet. The separate bounds for the generator of the different are proved in \cref{sec:different}.

\subsection{The odd half by \texorpdfstring{$L$}{L}-values}\label{sec:oddhalf}
Let $E$ be a CM field with $n_+=[E^+:\Q]\ge2$, $e\ge1$, and let $\varphi_e$ be the trivial character of $G_{E^+}$ if $e$ is odd and the quadratic character $\eta$ of $E/E^+$ if $e$ is even, so that $\varphi_e(c)=(-1)^{e+1}$. Let $S'$ be the set of places of $E^+$ ramified in $E/E^+$ together with the real places, $S_\ell$ the places above $\ell$ and~$\infty$, and $w_{e+1}(E)=\#H^0(E,\Q/\Z(e+1))$. Put
\[
Y_e=w_{e+1}(E)\,L_{E^+,S'}(-e,\varphi_e),\qquad
\delta_e(v)=\begin{cases}\ell^{\,1+v_\ell([E^+_v:\Q_\ell])+v_\ell(e)}&\text{if }[E^+_v(\mu_\ell):E^+_v]\mid2e,\\ 1&\text{otherwise,}\end{cases}
\]
for a place $v\mid\ell$ of~$E^+$. For $\ell=2$ let $S=S'\cup S_2$, let $q\notin S$ be a prime of $E^+$ of residue characteristic greater than $n_++1$, and put
\[
a_e=2^{1-n_+}\bigl(1-\varphi_e(q)\Nm q^{1+e}\bigr)L_{E^+,S}(-e,\varphi_e).
\]
Both are rational by Siegel's theorem~\cite[\S0, pp.~230--231]{DeligneRibet}, as $\varphi_e$ takes rational values and the removed Euler factors are rational, and the parity of~$\varphi_e$ makes them non-zero.

\needspace{5\baselineskip}
\begin{theorem}\label{thm:oddhalf}
Let $E$ be a CM field with $[E^+:\Q]\ge2$ and $e\ge1$.
\begin{enumerate}
\item If $\ell$ is odd, $\len_\cO\Shm(\ell,E,\cO,e,\nu)\le v_\cO(Y_e)+\sum_{v\mid\ell}v_\cO(\delta_e(v))$.
\item If $\ell=2$, then $a_e\in\Z_2$ and $2a_e$ annihilates $\Shm(2,E,\cO,e,\nu)$; and for every finite $\Sigma\subset G_E$ such that every cocycle $G_E\to(\cO/2^\nu)(-e)$ unramified outside~$2$ that vanishes on~$\Sigma$ is zero (for $E$ as in~\ref{D1}, the set given there),
\[
\len_\cO\Shm(2,E,\cO,e,\nu)\le\#\Sigma\cdot v_\cO\bigl(2^{1+v_2(a_e)}\bigr).
\]
\end{enumerate}
\end{theorem}

The first step passes from $E$ to $E^+$. Let $A_e$ be $\cO/\ell^\nu$ with $G_{E^+}$ acting through $\chi_e=\cyc^{-e}\varphi_e$; then $c$ acts by $-1$.

\begin{lemma}\label{lem:descent}
Restriction to $G_E$ is a bijection from the continuous cocycles $Z\colon G_{E^+}\to A_e$ with $Z(c)=0$ onto the continuous cocycles $z\colon G_E\to(\cO/\ell^\nu)(-e)$ with $z(cgc)=-z(g)$, for every prime~$\ell$.
\end{lemma}

\begin{proof}
If $Z(c)=0$, then $Z(cgc)=c\cdot Z(gc)=c\cdot Z(g)=-Z(g)$ for $g\in G_E$. Conversely, given an odd~$z$, put $Z(h)=Z(hc)=z(h)$ for $h\in G_E$. Using $ch=(chc)c$ and $z(chc)=-z(h)$, the cocycle rule for the products $h_1\cdot h_2c$, $h_1c\cdot h_2$ and $h_1c\cdot h_2c$ reduces to that of~$z$. Uniqueness: $Z(hc)=Z(h)+h\cdot Z(c)=Z(h)$.
\end{proof}

The only arithmetic input at odd~$\ell$ is the following lemma.

\needspace{5\baselineskip}
\begin{lemma}[the orders at odd primes]\label{lem:orders}
Let $\ell$ be odd and $S$ a finite set of places of $E^+$ containing $S'$ and the places above~$\ell$; if $e$ is odd, it suffices that $S$ contain the infinite places and those above~$\ell$. Then
\[
v_\ell\#H^2\bigl(\cO_{E^+,S},\Z_\ell(e+1)\otimes\varphi_e\bigr)=v_\ell\bigl(w_{e+1}(E)\,L_{E^+,S}(-e,\varphi_e)\bigr).
\]
\end{lemma}

\begin{proof}
Write $n=e+1$. For a number field~$\Omega$ and finite sets $P\subseteq P'$ of places of~$\Omega$ containing those above $\ell$ and~$\infty$, the localization sequence
\[
0\to H^2(\cO_{\Omega,P},\Z_\ell(n))\to H^2(\cO_{\Omega,P'},\Z_\ell(n))\to\bigoplus_{w\in P'\smallsetminus P}H^1(k_w,\Z_\ell(e))\to0
\]
is exact, as $H^0(k_w,\Z_\ell(e))=0$, and $H^1(k_w,\Z_\ell(e))\cong\Z_\ell/(\Nm w^e-1)$.

Let $e$ be odd, so that $\varphi_e=1$ and $n$ is even. By Wiles's theorem~\cite[Thm.~1.6]{Wiles} for the totally real field~$E^+$, $\zeta_{E^+}(-e)$ and $\#H^2(\cO_{E^+}[1/\ell],\Z_\ell(n))/\#H^1(\cO_{E^+}[1/\ell],\Z_\ell(n))$ have the same $\ell$-adic valuation. The group $H^1(\cO_{E^+}[1/\ell],\Z_\ell(n))$ is finite of order $\#H^0(E^+,\Q_\ell/\Z_\ell(n))$~\cite[p.~669]{Kolster}, which is the $\ell$-part of $w_n(E)$, as $c$ acts on $\Q_\ell/\Z_\ell(n)$ by $(-1)^n=1$. The localization sequence for $\Omega=E^+$ then multiplies the order by $|1-\Nm w^e|_\ell^{-1}$ for each finite $w\in S$ not above~$\ell$: these are the Euler factors removed from $L_{E^+,S}(-e,1)$, apart from those at $w\mid\ell$, which are $\ell$-adic units.

Let $e$ be even, so that $\varphi_e=\eta$ and $n\ge3$ is odd, and let a superscript~$-$ denote the part on which $c$ acts by~$-1$. Kolster's formula~\cite[Prop.~1.1]{Kolster} rests on Wiles's main conjecture~\cite[Thm.~1.3]{Wiles} for the even character $\eta\omega^n$, with $\omega$ the Teichmüller character modulo~$\ell$ ($\psi=\chi\omega^{-n}$ on p.~670 of~\cite{Kolster}, with $\chi=\eta$; the two relations Kolster states after it hold for $\chi\omega^{n}$), and on the equality of $\mu$-invariants for the $\ell$-ramified module~\cite[p.~671]{Kolster}, which comes from~\cite[Thm.~1.4]{Wiles} by Iwasawa's reflection. With the isomorphism $H^1(\cO_E[1/\ell],\Q_\ell/\Z_\ell(n))^-\cong H^2(\cO_E[1/\ell],\Z_\ell(n))^-$ of the proof of~\cite[Prop.~1.2]{Kolster}, it gives
\[
v_\ell\#H^2(\cO_E[1/\ell],\Z_\ell(n))^-=v_\ell\bigl(w_n(E)\,L_{E^+,S'}(-e,\eta)\bigr).
\]
The localization sequence for $\Omega=E$, from the places above $\ell$ and~$\infty$ to those above~$S$, commutes with~$c$. For a finite $v\in S$ not above~$\ell$, the minus part of $\bigoplus_{w\mid v}H^1(k_w,\Z_\ell(e))$ has order $|1-\eta(v)\Nm v^e|_\ell^{-1}$: if $v$ splits, $c$ exchanges the two summands; if $v$ is inert, $c$ acts on $\Z_\ell/(\Nm v^{2e}-1)$ by $\Nm v^e$; if $v$ is ramified, it acts trivially. These are the Euler factors removed from $L_{E^+,S}(-e,\eta)$ and not from $L_{E^+,S'}(-e,\eta)$, apart from those at $v\mid\ell$, which are units. Finally, as $S$ contains the places ramified in $E/E^+$, Shapiro's lemma identifies $H^2(\cO_{E^+,S},\Z_\ell(n)\otimes\eta)$ with $H^2(\cO_{E,S},\Z_\ell(n))^-$, $\ell$ being odd.
\end{proof}

\begin{proof}[Proof of \cref{thm:oddhalf}\,\textup{(a)}]
Let $S=S'\cup S_\ell$ if $e$ is even and $S=S_\ell$ if $e$ is odd. By \cref{lem:descent} the module is that of the cocycles $Z$ on $G_{E^+}$ with $Z(c)=0$ whose restrictions satisfy the local conditions. A coboundary $(g-1)a$ takes the value $-2a$ at~$c$, so these cocycles inject into $H^1(G_{E^+},A_e)$; the local conditions concern subgroups of $G_E$ on which $\chi_e$ is trivial, so they are conditions on classes. Let $\mathcal S$ be the image.

\emph{Away from $\ell$.} For $v\nmid\ell$ the class vanishes on $I_v\cap G_E$, of index at most two in~$I_v$, so it vanishes on~$I_v$, $\ell$ being odd. Thus $\mathcal S\subseteq H^1(G_{E^+,S},A_e)$; for $e$ odd this uses that $A_e$ is unramified outside~$\ell$, and for $e$ even that $\chi_e$ is unramified outside~$S$. If $e$ is even and $v\in S'$ is finite and prime to~$\ell$, the class is moreover trivial on the decomposition group $D_v$: an element of $I_v\smallsetminus G_E$ acts on $A_e$ by $-1$, so $A_e^{I_v}=A_e[2]=0$ and $H^1(D_v,A_e)\to H^1(I_v,A_e)$ is injective. At the real places $H^1$ vanishes.

\emph{Above $\ell$.} Let $U_v=D_v\cap G_E\cap\ker\cyc$ and $\Pi_v=D_v/U_v\cong\Gal(E_w(\mu_{\ell^\infty})/E^+_v)$, an abelian group with a finite part $\Pi'_v$ of order prime to~$\ell$ and an open pro-$\ell$ part $\cong\Z_\ell$. The local condition says the class lies in $H^1(\Pi_v,A_e)$. If $\chi_e$ is non-trivial on $\Pi'_v$ this group is zero; otherwise $\cyc^{2e}=\chi_e^{-2}$ is trivial on~$\Pi'_v$, which maps onto $\Gal(E^+_v(\mu_\ell)/E^+_v)$, so $\cyc^{2e}\equiv1\bmod\ell$ there, that is, $[E^+_v(\mu_\ell):E^+_v]\mid2e$; and the group is $A_e/(\cyc(\gamma)^{-e}-1)A_e$ for a generator $\gamma$ of the pro-$\ell$ part. Since $\cyc(\gamma)$ generates $1+\ell^{1+j}\Z_\ell$ with $j\le v_\ell([E^+_v:\Q_\ell])$, the length is at most $v_\cO(\delta_e(v))$. So $\mathcal S$ maps to $\bigoplus_{v\mid\ell}H^1(\Pi_v,A_e)$ with kernel in $\Sha^1(G_{E^+,S},A_e)$.

\emph{Duality.} At each real place $c_v$ acts on $\Q_\ell/\Z_\ell(\chi_e)$ by $-1$, so $H^0(G_{E^+,S},\Q_\ell/\Z_\ell(\chi_e))=0$ and $\Sha^1(G_{E^+,S},A_e)$ injects into $\Sha^1(G_{E^+,S},\Q_\ell/\Z_\ell(\chi_e))\otimes_{\Z_\ell}\cO$. Before the coefficients are extended, Poitou--Tate duality~\cite[(8.6.7)]{NSW}, at finite levels and in the limit, identifies the dual of $\Sha^1(G_{E^+,S},\Q_\ell/\Z_\ell(\chi_e))$ with a subgroup of $H^2(G_{E^+,S},\Z_\ell(e+1)\otimes\varphi_e)$. The length inequality then extends to~$\cO$ by $\len_\cO(T\otimes_{\Z_\ell}\cO)=v_\cO(\#T)$ for finite~$T$. For $e$ odd, $S=S_\ell$ and this group injects into the one at level $S'\cup S_\ell$, as the localization sequence has $H^0(k_v,\Z_\ell(e))=0$ at the added places. \Cref{lem:orders} at level $S'\cup S_\ell$ then bounds the length by $v_\cO(w_{e+1}(E)L_{E^+,S'\cup S_\ell}(-e,\varphi_e))=v_\cO(Y_e)$, since the Euler factors $1-\varphi_e(v)\Nm v^{e}$ at the places $v\mid\ell$ not in~$S'$ are $\ell$-adic units.
\end{proof}

\begin{proof}[Proof of \cref{thm:oddhalf}\,\textup{(b)}]
Let $E_\infty=E(\mu_{2^\infty})$, $E_m=E(\mu_{2^m})$ for $m\ge2$, and $\chi_e=\cyc^{-e}\varphi_e$ on $G_{E^+}$, so $\chi_e(c)=-1$; the group $\Gal(E_\infty/E^+)$ is abelian.

\emph{To equivariant homomorphisms.} Let $z\in\Shm(2,E,\cO,e,\nu)$. On $G_{E_\infty}$, $\cyc=1$, so $z$ restricts to a homomorphism~$z_\infty$, which by the local conditions kills every inertia and every decomposition group above~$2$ of $E_\infty$. The cocycle rule and oddness give $z_\infty(gxg^{-1})=\chi_e(g)z_\infty(x)$ for $g\in G_{E^+}$. So $z_\infty$ factors through the Galois group $X'_\infty$ of the maximal abelian pro-$2$ extension of $E_\infty$ unramified everywhere and split above~$2$, and, since $z_\infty((1+c)x)=(1+\chi_e(c))z_\infty(x)=0$, through the minus quotient $X'^-_\infty=X'_\infty/(1+c)X'_\infty$. Here $M^-=M/(1+c)M$ for a module~$M$ on which $c$ acts, as in~\cite{DKSW}. If $z_\infty=0$, then $z$ factors through the abelian group $\Gal(E_\infty/E)$, where $cgc$ and $g$ have the same image, so $z(g)=-z(g)$ and $2z=0$.

\emph{Brumer--Stark at the layers.} $E_m/E^+$ is abelian and CM, ramified only in~$S$, and $T=\{q\}$ satisfies the Deligne--Ribet condition. By Dasgupta, Kakde, Silliman and Wang~\cite[Thm.~2.4]{DKSW}, $\Theta_m=\Theta_{S,T}(E_m/E^+)/2^{n_+-1}$ annihilates $\mathrm{Cl}^T(E_m)^-$, hence its quotient $A_m^-$, where $A_m=\mathrm{Cl}(E_m)\otimes\Z_2$.

\emph{The limit.} The $\Theta_m$ are compatible, as $S$ contains every place ramified in every~$E_m$, and define $\Theta_\infty\in\Z_2[[\Gal(E_\infty/E^+)]]^-$. For $m_0$ large, $E_\infty/E_{m_0}$ is a $\Z_2$-extension in which every prime above~$2$ is totally ramified, so the unramified Iwasawa module $X_\infty$ is the limit of the~$A_m$~\cite[(11.1.5)]{NSW}, equivariantly. As the $A_m$ are finite, the limit is exact on them, so $X_\infty^-=X_\infty/(1+c)X_\infty=\varprojlim A_m^-$. So $\Theta_\infty$ annihilates $X_\infty^-$ and its quotient $X'^-_\infty$.

\emph{Evaluation.} $z_\infty(\Theta_\infty x)=\chi_e(\Theta_\infty)z_\infty(x)$, so $\chi_e(\Theta_\infty)z_\infty=0$. Let $\mathfrak f=\mathfrak f(E/E^+)\prod_{v\mid2}v$, and let $P$ be the image in $\Z_2[[\Gal(E_\infty/E^+)]]^-$ of Deligne and Ribet's measure $\mu_{[q],1}$ on the ray class group of conductor~$\mathfrak f^\infty$~\cite[(0.4)--(0.5)]{DeligneRibet}, which applies as $E^+\ne\Q$, under restriction followed by $g\mapsto g^{-1}$. At each layer, $\Z_2[\Gal(E_m/E^+)]^-$ is free over~$\Z_2$ on one element of each pair $\{g,cg\}$, so it embeds in its scalar extension, the product of the factors of the odd characters. For every odd finite-order character~$\psi$ of $\Gal(E_m/E^+)$, $\psi(P_m)=L_{S,T}(\psi^{-1},0)=2^{n_+-1}\psi(\Theta_m)$, so $P_m=2^{n_+-1}\Theta_m$, and hence $P=2^{n_+-1}\Theta_\infty$. Since $\chi_e$ is odd and continuous, (0.5) of~\cite{DeligneRibet} at $k=e+1$ gives $2^{n_+-1}\chi_e(\Theta_\infty)=\chi_e(P)=(1-\varphi_e(q)\Nm q^{1+e})L_{E^+,S}(-e,\varphi_e)$. Therefore $\chi_e(\Theta_\infty)=a_e$, which lies in $\Z_2$ as $\Theta_\infty$ is integral. So $a_ez$ vanishes on $G_{E_\infty}$, and by the first step $2a_ez=0$. Finally $z\mapsto(z(g))_{g\in\Sigma}$ embeds the module in $(\cO/2^\nu)^{\#\Sigma}$, with image killed by $2^{1+v_2(a_e)}$.
\end{proof}

For our field this gives the statement the chain uses.

\begin{corollary}\label{cor:oddE}
Let $E=L\cdot k_d(\zeta_{N_1})$ with $37\mid N_0$, $y=N+t+3$, $\Sigma$ the set of~\ref{D1} for $\ell=2$, and $q$ a prime of $E^+$ above the least prime $p>n_++1$ with $p\nmid2d_E$. For a non-zero rational~$Y$ write $|Y|_{\mathrm{odd}}=\prod_{\ell\text{ odd}}\ell^{v_\ell(Y)}$, and put $\Delta_e=\prod_{\ell\text{ odd}}\prod_{v\mid\ell}\delta_e(v)$ and
\[
X=h_E\prod_{1\le e<t}|Y_e|_{\mathrm{odd}}\,\Delta_e\,2^{\#\Sigma(1+v_2(a_e))}.
\]
Then $X$ is a positive integer, $X\le\exp(O(y^{24}))\,h_E$, and the odd-class bound~\eqref{eq:oddE} holds with this~$X$.
\end{corollary}

\begin{proof}
By \cref{lem:orders} with $S=S'\cup S_\ell$, $v_\ell(Y_e)\ge0$ for every odd~$\ell$, so $|Y_e|_{\mathrm{odd}}$ is an integer; and $v_2(a_e)\ge0$. The lengths are bounded by \cref{thm:oddhalf} for $e\ge1$ and by $v_\cO(h_E)$ for $e=0$, and in each case the length bound is at most $v_\cO(X)$ by the product formula for~$X$. The size has three inputs, for $1\le e<t$, where $t<y$. First, $\#\Sigma\le y^{20}$ by~\ref{D1}. Second, $\log_2|Y_e|\le8y^3$ and $\log\Delta_e\le60y^3$. Here $[E:\Q]\le6N$ by \cref{lem:E}, so $n_+\le3y$; $\log|d_E|\le N^2$, as $E$ is unramified outside $74dN_1$ and the exponents of the discriminant are bounded as in~\cite[III \S6]{SerreLocal}; the functional equations of $\zeta_E$ and $\zeta_{E^+}$ then give $\log|L_{E^+}(-e,\varphi_e)|\le3y^3$, and $w_{e+1}(E)\le(4(e+1)[E:\Q])^{\pi(4(e+1)[E:\Q])}$ is bounded by~\cite{RosserSchoenfeld}; a factor $\delta_e(v)\ne1$ needs $\ell-1\le2en_+$, so $\ell\le7y^2$, and $\delta_e(v)\le\ell\,[E^+_v:\Q_\ell]\,e$. So $\prod_{v\mid\ell}\delta_e(v)\le(\ell n_+e)^{n_+}$, and as $7y^2n_+e\le(7y^2)^2$ and $\pi(u)<1.25506\,u/\log u$~\cite{RosserSchoenfeld}, $\log\Delta_e\le n_+\pi(7y^2)\cdot2\log(7y^2)<60y^3$. Third, $v_2(a_e)\le10y^3$ and $\log_2|Y_e|_{\mathrm{odd}}\le10y^3$. The Euler factors above~$2$ are odd, $n_+\ge2$ and $w_{e+1}(E)$ is even, so $v_2(a_e)\le v_2(Y_e)+v_2(1-\varphi_e(q)\Nm q^{1+e})$ with $v_2(Y_e)\le\log_2|Y_e|$, and, as $a_e\in\Z_2$, $-v_2(Y_e)\le v_2(1-\varphi_e(q)\Nm q^{1+e})\le2y^3$, since $\log_2\Nm q\le n_+\log_2p\le y^2$, where $p\le6N^2\log N$ as at most $2N^2$ primes divide~$d_E$ and at most $3N+1$ are at most $n_++1$, while $\pi(u)\ge u/\log u$ for $u\ge17$~\cite{RosserSchoenfeld}. Summing gives $\log_2(X/h_E)\le12y^{24}\le4y^{27}$.
\end{proof}

\begin{remark}
For $E=L\cdot k_d(\zeta_{N_1})$ the extension $E/E^+$ is unramified at every finite place (\cref{lem:E}), so $S'$ consists of the real places and both parities in the proof of \cref{thm:oddhalf}(a) use $S=S_\ell$.
\end{remark}

\section{The Weil data and the tight frames}\label{sec:frame}

Write $B=k_d(\zeta_{N_1})$ for the development's field, so that $E=L\cdot B$, and $\zeta$ for its primitive $N_1$-th root of unity. Throughout, $37\mid N_0$, and the CM type of~$E$ consists of the embeddings that extend $\sqrt{-d}\mapsto i\sqrt d$. Fix one of them, $\Phi_1$, extending the development's embedding of~$B$. Then $\sigma\mapsto\Phi_\sigma=\Phi_1\circ\sigma$ identifies the group $\mathcal G=\Gal(E/k_d)$ with the CM type, and as complex conjugation~$c$ is central in $\Gal(E/\Q)$, since $L$ is Galois and totally real and $B$ is abelian, $\overline{\Phi_\sigma(x)}=\Phi_\sigma(\bar x)$. This section gives the Weil data of~$E$, the tight frames that the theta products and the generator of the vacuum use, and a generator of the different of~$E$ with its size at every infinite place.

\subsection{The Weil data}\label{sec:weil}
The development's Weil data on a CM field~$E$ that contains a primitive $5040$-th root of unity (\decl{WeilData}) are an element $j\in E$ with $\bar j=-j$, $\operatorname{Im}\Phi_\sigma(j)>0$ for all~$\sigma$ and $(1-j^{-1})/2$ integral; a finite idele~$\alpha$ with
\begin{equation}\label{eq:selfdual}
\ord_w(j\alpha\bar\alpha)=-\ord_w\mathfrak D_{E/\Q}\qquad\text{at every finite place }w;
\end{equation}
and a splitting character~$\upsilon$, a unitary character of the ideles of~$E$ trivial on $E^\times$, with $\upsilon(\bar x)=\upsilon(x)^{-1}$, equal to $\prod_\sigma x_\sigma/|x_\sigma|$ whenever all the finite components of~$x$ are units and to $-1$ at the uniformizers of the places $w=\bar w$. The mass ratio is controlled for every CM field with Weil data (\decl{abs_log_mass_ratio_sub_le}), so for~$E$ only the data themselves and their period factor are needed. Write $\chi_{\mathrm{fin}}(x)=\upsilon_{\mathrm{fin}}(x)\,|x|_{\mathrm f}^{-1/2}$ for the normalized finite part of~$\upsilon$, with $|x|_{\mathrm f}=\prod_w(\Nm w)^{-\ord_wx_w}$, let $s_0$ be the principal $[E:k_d]$-th root of $\chi_{\mathrm{fin}}(\alpha)^{-1}$, and let $S_E=s_0/u_0$ be the period factor, with $u_0$ the development's Chowla--Selberg unit.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:weil}
Let $c_0=(1+\sqrt{-d})/2$ and $j=-1/\sqrt{-d}$. Let $\alpha_E$ be the finite idele with $\alpha_w=\pi_w^{-r_w}$, $r_w=\ord_w\mathfrak D_{E/k_d}$ and $\pi_w$ a uniformizer, at every place~$w$ above a prime of~$k_d$ dividing~$c_0$, and $\alpha_w=1$ elsewhere.
\begin{enumerate}
\item There is a splitting character~$\upsilon$ such that $(j,\alpha_E,\upsilon)$ are Weil data for~$E$.
\item The lattice $\fa=\{x\in E:\alpha_E^{-1}x\text{ is integral at every finite place}\}$ is its own dual for $h(x,y)=\operatorname{Tr}_{E/k_d}(x\bar y)$; in particular $h(\fa,\fa)\subset\cO_{k_d}$.
\item For every~$\sigma$ and every extension $\widetilde\Phi_\sigma$ of $\Phi_\sigma$ to $E(s_0)$, $|\widetilde\Phi_\sigma(s_0)|^2=\rd_E/\sqrt d$.
\item For every prime~$p$, every embedding~$\iota$ of $\bar\Q$ in $\bar\Q_p$ and every~$\sigma$, $|\iota(S_E)|_p=|\alpha_{w_\sigma}|_p^{-1}$, where $w_\sigma$ is the place of $\iota\circ\Phi_\sigma\circ c$; and $|\iota(S_E)|_p=1$ if $p\nmid N_1$.
\end{enumerate}
\end{proposition}

\begin{proof}
The element $j$ satisfies $\bar j=1/\sqrt{-d}=-j$, $\Phi_\sigma(j)=i/\sqrt d$, and $(1-j^{-1})/2=c_0$, which is integral as $d\equiv3\bmod4$.

For~\eqref{eq:selfdual}, $\mathfrak D_{E/\Q}=\mathfrak D_{E/k_d}\mathfrak D_{k_d/\Q}$ and $(j)=(\sqrt{-d})^{-1}=\mathfrak D_{k_d/\Q}^{-1}$, so it says $\ord_w(\alpha_E\bar\alpha_E)=-r_w$. By \cref{lem:field}, $L/F$ is ramified only above~$2$, so $E/k_d$ is ramified only above the primes dividing~$N_1$. Each such~$p$ divides $c_0\bar c_0=(d+1)/4$, as $N_0\mid2(d+1)$ and $16\mid N_0$, so $p$ splits in~$k_d$ and, as $c_0+\bar c_0=1$, exactly one of its two primes divides~$c_0$. At a place~$w$ above that prime $\ord_w\alpha_E=-r_w$ and $\ord_w\bar\alpha_E=\ord_{\bar w}\alpha_E=0$, and at $\bar w$ the roles are exchanged; as the different is stable under~$c$, $\ord_w(\alpha_E\bar\alpha_E)=-r_w$ at every~$w$.

For the splitting character, the commutator subgroup of $\Gal(E/\Q)$ maps onto $[S_3,S_3]$ and lies in $\Gal(E/B)$, so $B$ is the maximal abelian subfield of~$E$ and every root of unity~$y$ of~$E$ is a power~$\zeta^m$. Put $u=\zeta^{N_1/4}(\zeta-1)$. Then $\bar u=\zeta^{-1}u$, and $\Nm_{B/k_d}u=1$, as $\Nm_{B/k_d}\zeta=1$ and $\Nm_{B/k_d}(\zeta-1)=\Phi_{N_1}(1)=1$, the cyclotomic polynomial being irreducible over~$k_d$ and $N_1$ not a prime power. So the unit $\delta=u^{m}$ has $\delta/\bar\delta=y$, and its product over the CM type of~$E$ is $\Nm_{E/k_d}\delta=(\Nm_{B/k_d}\delta)^3=1$. These are the inputs of the development's construction of a splitting character (\decl{nonempty_splittingChar}). Its value at the uniformizers of the places $w=\bar w$ is $-1$, as for~$B$ (\decl{exists_eq_principalIdele_mul_norm}). For \decl{Data.exists_char_hasWeight}, an integral unitary element is a root of unity, hence a power of~$\zeta$. Its constant-weight contribution is trivial as $\Nm_{E/k_d}\zeta=1$, the rounded weights are multiples of~$N_1$, and the tame contribution is trivial by the level congruence.

(b) The dual of a fractional ideal $\mathfrak b$ under $\operatorname{Tr}_{E/k_d}(xy)$ is $\mathfrak b^{-1}\mathfrak D_{E/k_d}^{-1}$, so the dual of~$\fa$ under~$h$ is $\bar\fa^{-1}\mathfrak D_{E/k_d}^{-1}$. By~\eqref{eq:selfdual}, $\fa\bar\fa=\mathfrak D_{E/k_d}^{-1}$, so this is~$\fa$.

(c) By~(b), $|\alpha_E|_{\mathrm f}^2=\Nm\mathfrak D_{E/k_d}=|d_E|/d^{[E:k_d]}$, and $|\chi_{\mathrm{fin}}(\alpha_E)|=|\alpha_E|_{\mathrm f}^{-1/2}$. So $|\widetilde\Phi_\sigma(s_0)|^2=|\alpha_E|_{\mathrm f}^{1/[E:k_d]}=|d_E|^{1/(2[E:k_d])}/\sqrt d=\rd_E/\sqrt d$; the modulus is the same at every~$\sigma$ and every extension, as a power of $\chi_{\mathrm{fin}}(\alpha_E)$ is a norm from~$E$ to~$k_d$.

(d) The $p$-adic absolute value of $\iota(\chi_{\mathrm{fin}}(\alpha_E))$ is $\prod_{\sigma\in\mathcal G}|\alpha_{w_\sigma}|_p$ (\decl{WeilData.norm_map_chiFin}). All $\Phi_\sigma$ agree on~$k_d$, so the $w_\sigma$ lie above one prime~$\mathfrak q$ of~$k_d$, and as $\sigma$ runs over~$\mathcal G$ they run over the places above~$\mathfrak q$, each equally often. If $\mathfrak q\nmid c_0$ every factor is~$1$. If $\mathfrak q\mid c_0$ every factor has order $-r_w$, the same for all $w\mid\mathfrak q$, since the different is Galois-stable and $\mathcal G$ is transitive on these places, which have one ramification index and one residue degree. So all factors are equal, $|\iota(s_0)|_p=|\alpha_{w_\sigma}|_p^{-1}$, and $|\iota(u_0)|_p=1$. If $p\nmid N_1$, no place above~$p$ ramifies in $E/k_d$ and $\alpha_E=1$ there.
\end{proof}

For~$B$ the development's Weil data are \decl{Parameters.instWeilDataE}, and its norm statement for the period factor is \decl{Parameters.norm_iota_periodFactor}. Its idele~$\alpha_B$ has the component $1/\Phi_{N_1}'(\zeta)$ at the places of~$B$ above the primes of~$k_d$ dividing~$c_0$ and~$1$ elsewhere, and $\Phi_{N_1}'(\zeta)$ generates $\mathfrak D_{B/k_d}$ and divides~$N_1$. The development uses elsewhere (row~12 of \cref{tab:uses}) that $N_1\alpha_B$ and $\alpha_B^{-1}$ are integral and that $N_1d$ lies in~$\mathfrak D_{B/\Q}$. The following lemma gives these for~$E$, and it compares~$\alpha_E$ with the extension of~$\alpha_B$ to~$E$: their fractional ideals agree away from~$2$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:R12}
Let $a_2=\ord_2N_1$ and $e_2=2^{a_2-1}$.
\begin{enumerate}
\item $E/B$ is unramified outside~$2$, and at each place of~$B$ above~$2$ it is totally and tamely ramified of degree~$3$.
\item Let $w$ be a place of~$E$ above a prime~$p$ dividing~$N_1$. If $p$ is odd, $\ord_w\mathfrak D_{E/k_d}=\ord_w\mathfrak D_{B/k_d}$. If $p=2$, $\ord_w\mathfrak D_{E/k_d}=3(a_2-1)e_2+2$ and $\ord_wN_1=3a_2e_2$. In both cases $\ord_w\mathfrak D_{E/k_d}\le\ord_wN_1$, so $\mathfrak D_{E/k_d}$ divides~$N_1$.
\item $N_1\alpha_E$ and $\alpha_E^{-1}$ are integral at every finite place of~$E$.
\item $N_1d$ lies in the absolute different $\mathfrak D_{E/\Q}$.
\item $\ord_w(\alpha_E^{-1}\alpha_B)=2$ at each place~$w$ of~$E$ above the prime of~$k_d$ above~$2$ that divides~$c_0$, and~$0$ at every other finite place. In particular these orders are non-negative.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Gal(E/B)\cong\Gal(L/F)$ is cyclic of order three, and a prime of~$B$ ramifies in~$E$ only if the prime of~$F$ below it ramifies in~$L$. By \cref{lem:field}, $L/F$ is ramified only above~$2$, and $2$ is inert in~$F$, so the ramification index of~$2$ in~$L$ is~$3$. In~$B$ it is~$e_2$: $k_d$ is unramified at~$2$, as $-d\equiv1\bmod8$, and $\Q(\zeta_{N_1})$ has index $\varphi(2^{a_2})=e_2$ at~$2$. The index of~$2$ in~$E$ is divisible by $3$ and by~$e_2$, which are coprime, and it is at most~$3e_2$, as $[E:B]=3$. So it is~$3e_2$, and $E/B$ is totally ramified of degree~$3$ at every place above~$2$, tamely as $2\nmid3$.

(b) The different is transitive, $\mathfrak D_{E/k_d}=\mathfrak D_{E/B}\mathfrak D_{B/k_d}$, and by~(a) and the tame case of the different~\cite[III (2.6)]{Neukirch}, $\mathfrak D_{E/B}=\prod_{w\mid2}w^2$. If $p$ is odd, $\ord_w\mathfrak D_{E/B}=0$, and $\ord_w\mathfrak D_{B/k_d}\le\ord_wN_1$, as $\Phi_{N_1}'(\zeta)$ divides~$N_1$. If $p=2$, let $W$ be the place of~$B$ below~$w$ and $v$ the place of~$k_d$ below~$W$. Then $k_{d,v}=\Q_2$, and $B_W$ is unramified over $\Q_2(\zeta_{2^{a_2}})$, so $\ord_W\mathfrak D_{B/k_d}$ is the exponent of the different of $\Q_2(\zeta_{2^{a_2}})/\Q_2$. For a prime~$p$ and $\zeta'$ a primitive $p^a$-th root of unity, $\Z_p[\zeta']$ is the ring of integers of $\Q_p(\zeta')$, so the different is generated by $\Phi_{p^a}'(\zeta')=p^a\zeta'^{\,p^a-1}/(\zeta'^{\,p^{a-1}}-1)$. In the normalized valuation, of index $\varphi(p^a)$ over~$p$, the numerator has order $a\varphi(p^a)$, and the denominator, a primitive $p$-th root of unity less~$1$, has order~$p^{a-1}$. So the exponent is $p^{a-1}(a(p-1)-1)$, which at $p=2$, $a=a_2$ is $(a_2-1)e_2$. As $e(w/W)=3$, $\ord_w\mathfrak D_{B/k_d}=3(a_2-1)e_2$, and adding $\ord_w\mathfrak D_{E/B}=2$ gives the formula. Also $\ord_wN_1=a_2\,e(w/2)=3a_2e_2$, and the difference is $3e_2-2>0$.

(c) At a place~$w$ above a prime of~$k_d$ dividing~$c_0$, $\ord_w(N_1\alpha_E)=\ord_wN_1-r_w$. If $w$ lies above a prime dividing~$N_1$, this is non-negative by~(b). Otherwise $r_w=0$, as $E/k_d$ is unramified away from~$N_1$: $B/k_d$ is ramified only above~$N_1$, and $E/B$ only above~$2$. At every other place $\alpha_w=1$, and $N_1$ is integral. The orders of~$\alpha_E$ are $-r_w\le0$ at the places above~$c_0$ and~$0$ elsewhere (\cref{prop:weil}), so $\alpha_E^{-1}$ is integral.

(d) $\mathfrak D_{E/\Q}=\mathfrak D_{E/k_d}\mathfrak D_{k_d/\Q}$ and $\mathfrak D_{k_d/\Q}=(\sqrt{-d})$, as $-d\equiv1\bmod4$. By~(b), $\mathfrak D_{E/k_d}$ divides~$N_1$, and $\sqrt{-d}$ divides~$d$. So $\mathfrak D_{E/\Q}$ divides~$N_1d$.

(e) At a place~$w$ above a prime of~$k_d$ dividing~$c_0$, with $W$ the place of~$B$ below it, $\ord_w\alpha_B=-e(w/W)\ord_W\mathfrak D_{B/k_d}$ and $\ord_w\alpha_E=-\ord_w\mathfrak D_{E/k_d}$, so by transitivity $\ord_w(\alpha_E^{-1}\alpha_B)=\ord_w\mathfrak D_{E/B}$. By~(a) this is~$2$ above~$2$ and~$0$ above odd primes. Elsewhere both components are~$1$. The dyadic prime exists: $\Nm c_0=(1+d)/4$ is even, as $d\equiv7\bmod8$, and exactly one of the two primes of~$k_d$ above~$2$ divides~$c_0$, as $c_0+\bar c_0=1$.
\end{proof}

\subsection{Tight frames}\label{sec:frames}
A tight frame of~$E$ of constant~$q$ (\decl{IsTightFrame}) is a family of vectors $w_i\in\fa$ with multiplicities $c_i\ge0$ such that
\[
\sum_ic_i\,\Phi_\sigma(w_i)\overline{\Phi_\tau(w_i)}=q\,\delta_{\sigma\tau}\qquad(\sigma,\tau\in\mathcal G).
\]
The development builds the frames of~$B$ from the powers of~$\zeta$ (\decl{Parameters.isTightFrame_zeta_pow}). These do not give frames of~$E$, as two embeddings of~$E$ that agree on~$B$ give equal rows, and the frames of~$E$ are built here.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:frames}
There is an odd integer $Q$ with $15\le Q\le15+20250\,d^2\varphi(N_1)^5$ with the following property. For every prime~$p$, every embedding~$\iota$ of $\bar\Q$ in $\bar\Q_p$, every integer $R\ge0$ and every integer
\[
q\ge(dN_1)^6(R+1)(9Q+52)+27Q+112,
\]
$E$ has a tight frame of constant~$q$ with every multiplicity at least~$R$ and with one index~$i$ such that $|\iota(S_E\,\overline{\Phi_\sigma(w_i)})|_p=1$ for every $\sigma\in\mathcal G$.
\end{proposition}

The scalar $S_E$ here is the period factor of \cref{prop:weil}, which enters the jet scale as $S_E(2\pi/\sqrt d)^{1/2}/\Omega_0$, with $\Omega_0\cO_{k_d}$ the lattice of the chosen elliptic curve (\cref{sec:vacuum}). The theta products use the proposition at $q=g_0g_1$ with $R$ three times the degree (\decl{Data.depth_indicator_jet}), and the conjugates of the jets at $q=(p(dN_1)^6+1)^2$ with $R=0$ (\decl{Parameters.norm_jetSeries_le}). Both lie above the threshold. With $U=(dN_1)^6$ one has $Q\le U/100$, as $d>64$ and $N_1\ge18480$, so at $R=0$ the threshold is below $(2U+1)^2\le(pU+1)^2$. It is also below $2U^2(R+1)$. As the degree is at most~$2b$ at each of the $\#\mathcal G$ places (\decl{Data.nominalWeight_add_le}), $R\le6\#\mathcal G\,b$, so $2U^2(R+1)\le2U^2(6\#\mathcal G\,b+1)<b^3\le g_0g_1$, as $U$ and~$\#\mathcal G$ are at most a fixed power of~$x$ and $\log b\ge10^{12}\log x$ (\decl{Data.scale}). So neither bound changes.

\begin{proof}
\emph{Products.} Let $\rho$ generate $\Gal(E/B)\cong\Gal(L/F)$. A relative frame of constant~$n$ is a family $\mu_k\in E$ with multiplicities $m_k\ge1$ such that $\sum_km_k\,\rho^j(\mu_k)\bar\mu_k=n\,\delta_{j0}$ in~$E$ for $j\in\Z/3$. If $(v_i,c_i)$ is a tight frame of~$B$ of constant~$A$ with $v_i$ in the development's lattice of~$B$, and $(\mu_k,m_k)$ is a relative frame of constant~$n$ with $\alpha_E^{-1}\alpha_B\mu_k$ integral, then $(v_i\mu_k,c_im_k)$ is a tight frame of~$E$ of constant~$An$. Indeed the sum for $\sigma,\tau$ factors as $\sum_ic_i\Phi_\sigma(v_i)\overline{\Phi_\tau(v_i)}$ times $\sum_km_k\Phi_\sigma(\mu_k)\overline{\Phi_\tau(\mu_k)}$. The first factor vanishes unless $\sigma$ and~$\tau$ agree on~$B$, and then it is~$A$ and $\tau=\sigma\rho^j$ for some~$j$, so the second is $\Phi_\sigma\bigl(\sum_km_k\mu_k\overline{\rho^j(\mu_k)}\bigr)=n\,\delta_{j0}$, using $\overline{\rho^j x}=\rho^j\bar x$ and applying~$\rho^{-j}$.

\emph{Two relative frames from~$L$.} Number the roots $\alpha_1,\alpha_2,\alpha_3$ of $x^3-x^2-3x+1$ so that $\rho$ permutes them cyclically. Their elementary symmetric functions are $1,-3,-1$, so $\sum\alpha_i^2=7$; and $\alpha_i^2-1$ are the roots of $x^3-4x^2+4$. As $L$ is real, the family $1,\alpha_1,\alpha_2,\alpha_3$ with multiplicities $6,2,2,2$ has correlations $6+2\cdot7=20$ at $j=0$ and $6+2\cdot(-3)=0$ at $j\ne0$, and the family $\alpha_i^2-1$ with multiplicities $2,2,2$ has $2\cdot16=32$ and $2\cdot0=0$. They are relative frames of constants $20$ and~$32$ in~$\cO_L$. The orders of $\alpha_E^{-1}\alpha_B$ are non-negative (\cref{lem:R12}(e)), so both integral relative frames satisfy the local integrality condition.

\emph{A Kummer generator.} Let $\zeta_3=\zeta^{N_1/3}$ and $\theta=\alpha_1+\zeta_3^2\alpha_2+\zeta_3\alpha_3$. Then $\rho\theta=\zeta_3\theta$, $\bar\theta=\alpha_1+\zeta_3\alpha_2+\zeta_3^2\alpha_3$, $\theta\bar\theta=7+3=10$ and $\theta^3+\bar\theta^3=2$. So $\theta^3\in B$ is $1\pm3\sqrt{-111}$, with $\theta^3\bar\theta^3=1000$. As $2$ splits in $\Q(\sqrt{-111})$ and the $2$-adic valuation of $\theta^3+\bar\theta^3$ is~$1$, the two roots have valuations $1$ and~$2$ in the two completions. Let $a_2=\ord_2N_1$ and $e_2=2^{a_2-1}$, the ramification index of~$B$ at~$2$ ($2$ splits in~$k_d$ as $d\equiv7\bmod8$). For each place~$W$ of~$B$ above~$2$, $b_W=\ord_W\theta^3$ is $e_2$ or~$2e_2$, $b_W+b_{\bar W}=3e_2$, and $b_W$ is prime to~$3$. The extension $E/B$ is tamely and totally ramified of degree~$3$ at~$W$, so at the place of~$E$ above~$W$ the order of~$\theta$ is~$b_W$, and $\theta$ is integral everywhere. Let $\sigma_3\in\mathcal G$ be trivial on~$L$ and invert~$\zeta_3$; it exists as $L\cap B=F$ (\cref{lem:E}) and the class of $u\in(\Z/N_1)^\times$ with $u\equiv-1\bmod3$ and $u\equiv1\bmod37$ has $(\frac u{37})=1$. Then $\sigma_3\theta=\bar\theta$.

\emph{A coefficient with prescribed orders.} By \cref{lem:R12}(e), an element $x\theta$ with $x\in B$ satisfies $\alpha_E^{-1}\alpha_Bx\theta$ integral at the place above~$W$ if and only if $3\ord_Wx+b_W\ge c_W$, where $c_W=-2$ if $W$ divides~$c_0$ and $c_W=0$ otherwise. Put $k_W=\lceil(c_W-b_W)/3\rceil$. In both cases $k_W+k_{\bar W}=-e_2$ and $-e_2\le k_W\le0$. Choose $s_W\in B_W$ of order~$k_W$ at each $W\mid c_0$, and put $s_{\bar W}=\overline{(10s_W)^{-1}}$, of order $k_{\bar W}$. By the Chinese remainder theorem in $\cO_B/4$ there is $t\in B$, integral away from~$2$, with $2t\equiv2s_W\bmod4$ at every~$W$, taking the coordinates of~$2t$ in the integral basis $\zeta^i,c_0\zeta^i$ ($0\le i<\varphi(N_1)$) of~$\cO_B$ in $\{0,1,2,3\}$. Then $t-s_W\in2\cO_W$ has order at least $e_2>k_W$, so $t$ has order exactly~$k_W$, and $10t\bar t-1\in2\cO_W$, as $10s_W$ and $10\bar s_{\bar W}$ are integral. So $X=10t\bar t$ and $T=(X-1)/2$ lie in $\cO_{B^+}$. Under every embedding $|t|\le\tfrac32\varphi(N_1)(1+\sqrt{(d+1)/4})\le3\varphi(N_1)\sqrt d$, so $|T|\le45\varphi(N_1)^2d$.

\emph{A positive completion.} Take the list of coefficients consisting of $t$ five times, $T+\zeta_3$ once, and $\gamma(T)$ once for each $\gamma\ne1$ in $\Gal(B^+/\Q)$. As $\zeta_3+\bar\zeta_3=-1$,
\[
\sum_x10x\bar x=5X+10(T^2-T+1)+10\bigl(\operatorname{Tr}_{B^+/\Q}(T^2)-T^2\bigr)=15+10\operatorname{Tr}_{B^+/\Q}(T^2)=:Q,
\]
an odd integer with $15\le Q\le15+10\varphi(N_1)(45\varphi(N_1)^2d)^2=15+20250\,d^2\varphi(N_1)^5$. All coefficients but~$t$ are integral, so every $x\theta$ satisfies the condition above.

\emph{The relative frame of constant~$9Q$.} Mark one copy of~$t$ and put $v_0=1+t\theta+\sigma_3(t)\bar\theta$. Take the vector $v_0$, the vector~$1$ with multiplicity $Q-1$, and, for every other coefficient~$x$ of the list, the vectors $x\theta$ and $\sigma_3(x)\bar\theta$; and for each vector~$v$ take $v,\rho v,\rho^2v$. For $v=a+b\theta+b'\bar\theta$ with $a,b,b'\in B$,
\[
\sum_{k\in\Z/3}\rho^{k+j}(v)\,\overline{\rho^k(v)}=3\bigl(a\bar a+10\,\zeta_3^{\,j}\,b\bar b+10\,\zeta_3^{2j}\,b'\bar b'\bigr),
\]
as the mixed terms carry $\sum_k\zeta_3^{\pm k}=0$. Summed over the family the three energies are $1+(Q-1)=Q$, $\sum_x10x\bar x=Q$ and $\sigma_3(Q)=Q$, so the correlations are $3Q(1+\zeta_3^j+\zeta_3^{2j})=9Q\,\delta_{j0}$. As the condition is stable under~$\mathcal G$, all these vectors satisfy it.

\emph{The unit vector.} At a place~$w$ of~$E$ above~$2$ the three terms of~$v_0$ have orders congruent to $0$, $b_W$ and $-b_W$ modulo~$3$, so the order of~$v_0$ is their minimum. If $W\mid c_0$ the two non-constant orders are $-2$ and~$-1$, and otherwise they are $1$ and~$2$. So $\ord_wv_0=\ord_w(\alpha_E/\alpha_B)$ at every such~$w$, and $v_0$ is integral elsewhere. By \cref{prop:weil}(d), if $v^*$ is a vector of a frame of~$B$ with $|\iota(S_B\overline{\Phi_\sigma(v^*)})|_p=1$ for all~$\sigma$, then $v^*v_0$ satisfies the unit clause of the proposition at $p=2$, and $v^*\cdot1$ at odd~$p$, since $\alpha_E/\alpha_B$ has unit components above odd primes.

\emph{Every large constant.} Put $A_0=(dN_1)^6(R+1)$. The development gives, for every $A\ge A_0$ and every~$p$, a tight frame of~$B$ of constant~$A$ with multiplicities at least~$R$ and a vector~$v^*$ as above (\decl{Parameters.exists_isTightFrame}). Given $q\ge A_0(9Q+52)+27Q+112$, choose $x\in\{0,1,2,3\}$ with $9Qx\equiv q-A_0(9Q+52)\bmod4$. Then $q-A_0(9Q+52)-9Qx=4h$ with $h\ge28$, and $h=5j'+8k'$ with $j',k'\ge0$, as every integer above $27=5\cdot8-5-8$ is so. The union of the products of frames of~$B$ of constants $A_0+x$, $A_0+j'$ and $A_0+k'$ with the relative frames of constants $9Q$, $20$ and~$32$ has constant $A_0(9Q+52)+9Qx+4(5j'+8k')=q$, multiplicities at least~$R$, and the unit vector of the first product.
\end{proof}

\subsection{The generator of the vacuum}\label{sec:vacuum}
The development's theta functions in $n$ variables over its field form a standard space~$V$ of rank~$n$, a model of the Weil representation on which the finite adeles act by translations $\varrho(x)$. In it $\operatorname{vac}$ is the vacuum vector, $\mathcal W_f$ the span of the translates of~$\operatorname{vac}$ under the finite Heisenberg group (\decl{Space.finitePart}), $\theta$ the theta functional, and $T_af$ the Taylor series at~$0$ of the theta function of~$f$ with its variables scaled by~$a$ (\decl{Space.jetSeries}). The jets are taken at the scale $\mathrm{per}=S_E(2\pi/\sqrt d)^{1/2}/\Omega_0$, with $S_E$ the period factor of \cref{prop:weil} and $\Omega_0\cO_{k_d}$ the lattice of the chosen elliptic curve with complex multiplication by~$\cO_{k_d}$ (\decl{Parameters.jetScale}), and $\Omega=e^{c_d}\,2\pi/\rd_E$, with $c_d$ the constant of \cref{lem:primeterm}. The development's generator lemma (\decl{Parameters.exists_isJetConjugate_generator}) states~(a)--(c) of the following proposition for its field~$B$, with a constant~$C_0$ for~$B$ that its argument provides, depending only on $(N_0,d)$. Its proof uses the frame of powers of~$\zeta$ to translate a theta series to its conjugates.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:vacuum}
Put $C_E=C_0+240^2+240$. For every~$r$ there are finite adeles~$\beta_\sigma$ of~$E$, one for each automorphism~$\sigma$ of~$\C$ over~$k_d$, such that every standard space~$V$ over~$E$ of rank~$n$ has the following properties, where $x$ runs over the vectors of length~$n$ of finite adeles of~$E$, each read as an adele vector with infinite component~$0$.
\begin{enumerate}
\item There is $c\ne0$ such that, for every~$x$, $c\operatorname{vac}(x)$ is integral at every finite place and $|\sigma(c\operatorname{vac}(x))|\le\exp(C_EN_1^2n)$ for every~$\sigma$.
\item There is $F\in\mathcal W_f$ with $\theta F=1$ whose translates $\varrho(x)F$ span~$\mathcal W_f$ and which satisfies~(c).
\item For every~$\sigma$ there are $t\in\C$ with $|t|^2=1/\Omega$ and $F'\in\mathcal W_f$ such that, for every~$x$, applying~$\sigma$ to the coefficients of $T_{\mathrm{per}}\,\varrho(x)F$ gives $T_t\,\varrho(\beta_\sigma x)F'$ with the places of its variables permuted by~$\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow the development's proof, with the frame of powers of~$\zeta$ replaced by the vectors $\zeta^j\mu_k$ ($0\le j<N_1$, $0\le k\le3$), $\mu=(1,\alpha_1,\alpha_2,\alpha_3)$, with multiplicities $20N_1\cdot(6,2,2,2)_k$. Over~$B$ the three relative rows of $(\mu_k)$ have Gram matrix $20\,I$ (\cref{sec:frames}), and the powers of~$\zeta$ have Gram matrix $N_1\,I$ on the embeddings of~$B$. By the product rule of \cref{sec:frames} the family therefore has Gram matrix $(20N_1)^2\,I$, and the relative factor separates the embeddings of~$E$ that agree on~$B$. With the multiplicities taken as repeated vectors, the development's proof runs with this family. In it the place group becomes~$\mathcal G$ acting by left composition, the trace is $\operatorname{Tr}_{E/k_d}=\sum_\sigma\Phi_\sigma$, the rational shift is $-\operatorname{Tr}_{E/k_d}(\gamma_i\,\overline{\zeta^j\mu_k})/(20N_1)$, and the number of places is $[E:k_d]=3\varphi(N_1)\le3N_1$. The theta product has $240N_1^2$ factors per coordinate, as the multiplicities sum to $20\cdot12=240$ times~$N_1$, and the number of shifts is $(20N_1)^{4[E:k_d]n}$ in a standard space of rank~$n$. In the development's argument $C_0=\lceil M\rceil+4$, with $M\ge1$ a bound for the elliptic theta factors at zero. The logarithm of the number of shifts is at most $240N_1^2n$, and $240\log M\le M+240^2$, which gives the constant~$C_E$. For the conjugate curve the development's proof takes $\Omega_\sigma\ne0$ and a positive integer~$e_\sigma$ with $e_\sigma\Omega_\sigma$ in its lattice, whose area is $|\Omega_\sigma|^2\sqrt d/2$, and calls the frame a second time, with the same family, of Gram matrix $(20N_1)^2\,I$, the lattice point $e_\sigma\Omega_\sigma$ and the shift denominator $20N_1e_\sigma$. The factor~$e_\sigma$ cancels in the shift, $e_\sigma\Omega_\sigma/(20N_1e_\sigma)=\Omega_\sigma/(20N_1)$, and in the area that the call asks of the lattice, $|e_\sigma\Omega_\sigma|^2(20N_1)^2\sqrt d/(2(20N_1e_\sigma)^2)=|\Omega_\sigma|^2\sqrt d/2$. The vacuum root has the norm the lemma needs by \cref{prop:weil}(c).
\end{proof}

\subsection{A generator of the different}\label{sec:different}
The development's filling step, which shows that few translates of a Bessel function at the real places almost span the rows, uses a skew generator of the absolute different of its field (\decl{Parameters.different_eq_span_varpi}). It also uses the size of the generator at every infinite place (\decl{Data.hasLogBound_varpi}). For~$B$ it is an element $\gamma_B$ with $\bar\gamma_B=-\gamma_B$, $(\gamma_B)=\mathfrak D_{B/\Q}$ and $x^{10}\le|v\gamma_B|\le x^{12}$ at every infinite place~$v$ of~$B$.

\needspace{5\baselineskip}
\begin{proposition}\label{prop:different}
Let $a_2=\ord_2N_1$, $e_2=2^{a_2-1}$, $m_2\in\{\pm1\}$ with $e_2m_2\equiv1\bmod3$, $n_2=(1-e_2m_2)/3$, and $I$ the set of positions of the binary digits~$1$ of $|n_2|$. With $\zeta_{2^k}=\zeta^{N_1/2^k}$, put
\[
\Delta=(\alpha-1)^{m_2}\prod_{i\in I}\bigl(1-\zeta_{2^{a_2-i}}\bigr)^{\sgn n_2},\qquad\gamma_E=\gamma_B\,\Delta\,\bar\Delta .
\]
Then $\Delta$ has order~$1$ at every place of~$E$ above~$2$ and~$0$ elsewhere, $\gamma_E$ is integral and skew and generates $\mathfrak D_{E/\Q}$, and $\gamma_E/\sqrt{-d}$ generates $\mathfrak D_{E/k_d}$. At every infinite place~$v$ of~$E$,
\[
\bigl|\log|v\gamma_E|\bigr|\le1200(\log x)^2\le\tfrac12\log b,
\]
and $\prod_\sigma|\Phi_\sigma(\gamma_E)|=\rd_E^{[E:\Q]/2}$.
\end{proposition}

\begin{proof}
By \cref{lem:field}, $L/F$ is unramified away from~$2$, so $E/B$ is. At~$2$ the ramification index of~$B$ is~$e_2$, and that of~$E$ is divisible by $e_2$ and by~$3$ and at most~$3e_2$; so $E/B$ is tame of index~$3$ at every place above~$2$, and $\mathfrak D_{E/B}=\mathfrak J^2$, with $\mathfrak J$ the product of the places of~$E$ above~$2$. The norm of $\alpha-1$ from~$K$ is $-(1-1-3+1)=2$; in~$L$ the only prime above~$2$ has norm~$4$, which is the norm of $\alpha-1$ from~$L$, so $(\alpha-1)\cO_L$ is that prime and $(\alpha-1)=\mathfrak J^{e_2}$ in~$E$. For $k\ge2$, $1-\zeta_{2^k}$ generates the prime above~$2$ of $\Q(\zeta_{2^k})$, of ramification index $2^{k-1}$, so $(1-\zeta_{2^k})=\mathfrak J^{3\cdot2^{a_2-k}}$. As $16\mid N_0$, $a_2\ge4$ and $0<|n_2|<e_2$, so $a_2-i\ge2$ for $i\in I$, and the order of~$\Delta$ at every place above~$2$ is $e_2m_2+3n_2=1$. Neither factor has other prime divisors, so $(\Delta)=\mathfrak J=(\bar\Delta)$, $(\gamma_E)=\mathfrak D_{B/\Q}\mathfrak J^2=\mathfrak D_{E/\Q}$, and $\bar\gamma_E=\bar\gamma_B\bar\Delta\Delta=-\gamma_E$. As $\mathfrak D_{k_d/\Q}=(\sqrt{-d})$, $\gamma_E/\sqrt{-d}$ generates $\mathfrak D_{E/k_d}$.

For the size, restricting~$v$ to~$B$ gives $|\log|v\gamma_B||\le12\log x$. The roots of the cubic have modulus at most~$4$, so $|\alpha_i-1|\le5$, and as $\prod_i|\alpha_i-1|=2$ each is at least $2/25$; so $|\log|v(\alpha-1)||<3$. For odd~$u$ and $k\ge2$, $2^{2-k}\le|1-e^{2\pi iu/2^k}|\le2$, so $|\log|v(1-\zeta_{2^k})||\le k\log2$; the conductors $a_2-i$ are distinct and at most~$a_2$, so $|\log|v\Delta||\le3+\tfrac12a_2(a_2+1)\log2$, and $|v\bar\Delta|=|v\Delta|$. Write $X=\log x$. The scale conditions of the data (\decl{Data.scale}, \decl{Data.s_le}) give $N_0\le X$, $r\le32X$, $X\ge2$ and $\log b\ge(10^6X)^6$, so $a_2\le N_0+r\le33X$ and
\[
\bigl|\log|v\gamma_E|\bigr|\le12X+6+a_2(a_2+1)\log2\le1200X^2\le\tfrac12\log b .
\]
Finally $\prod_\sigma|\Phi_\sigma(\gamma_E)|^2=|\Nm_{E/\Q}\gamma_E|=|d_E|=\rd_E^{[E:\Q]}$.
\end{proof}

The filling step takes $\gamma_E$ in place of~$\gamma_B$. Its three inequalities hold. With $g=g_0g_1$ and $b^{20}\le g\le b^{22}$, the proposition gives $|v\gamma_E|\le b$ and $1\le g|v\gamma_E|/(2\pi)\le b^{23}$, using $b\ge1000$. Its grading constant $-1/(jg\gamma_E)$ is real and non-zero, as $j$ and~$\gamma_E$ are skew, and \eqref{eq:selfdual} reads $\ord_w(j\alpha_E\bar\alpha_E)=-\ord_w\gamma_E$. The development's lower bound $x^{10}\le|v\gamma_B|$, which can fail for~$\gamma_E$, is used twice, for the root discriminant bound (\decl{Data.hasLogBound_rootDisc}) and for the admissibility of the filling data. For~$E$ the first follows from the product formula of the proposition and $\rd_E\le\rd_L\rd_B$, at the cost of $\log10$ in the upper exponent, and the second from the three inequalities just stated.

\section{Proof of the theorem}\label{sec:proof}

\begin{theorem}\label{thm:onesided}
Let $37\mid N_0$, let $d$ be a prime with $d\equiv N_0/2-1\bmod N_0$ (\cref{sec:chain}), let $0<\varepsilon<\tfrac1{100}$, and let $R_E$ be the prime error of \cref{sec:polarity} at $M=N_0$ with $f$ the indicator of the identity, $f=(1+\sgn+2\chi_{\std})/6$. Then
\[
R_E(x)\le x^{8\varepsilon-1/2}\qquad\text{for all large }x .
\]
\end{theorem}

Here $f_\pi\ge0$ for all~$\pi$ and $f_{\std}=\tfrac13$. The proof is the development's proof of~\eqref{eq:onesided}, run on~$E$ at the data whose primes $g_0,g_1$ and level~$\mathcal N$ split completely in~$L$ (\cref{sec:level}). \Cref{tab:uses} gives each fact of the old field that a step of the development uses and that fails for~$E$ or must be proved again, where it is used, what replaces it for~$E$ and what that needs, and the statements of this paper that prove the replacement. \Cref{sec:places,sec:primesum} prove the replacements not proved earlier, the proof of \cref{thm:onesided} ends in \cref{sec:assembly}, and \cref{thm:main} follows in \cref{sec:mainproof}.

A step of the development not in \cref{tab:uses} is used for~$E$ unchanged, by three checks (\cref{app:lean}). Its values: Lean's kernel accepts the step with the values of the field's set-up replaced by axioms of the same type, and each constant it rejects lies in a row of \cref{tab:uses}. Its statements: every statement of the set-up that it names is true for~$E$, under the reading of \cref{app:lean}, or is one of the twenty that are false for~$E$ or cannot be formed for it, and then every user of that statement is in a row. Its structure: the step compiles when the places are given only a group structure, and with the abelian-extension instances of the field replaced by the facts that it is Galois over~$\Q$ and over~$k_d$ and is CM.

In the development the field is $B=k_d(\zeta_{N_1})$, cyclotomic over~$k_d$ and abelian over~$\Q$, and its infinite places are identified with $\Gal(B/k_d)\cong(\Z/N_1)^\times$, a commutative group. Here the field is $E=L\cdot B$, with $H=\Gal(E/B)$ of order three, and its places are identified, as in \cref{sec:frame}, with
\[
\mathcal G=\Gal(E/k_d)=\Bigl\{(t,u)\in S_3\times(\Z/N_1)^\times:\sgn t=\Bigl(\frac u{37}\Bigr)\Bigr\},
\]
which is not commutative; we write its elements as pairs of their restrictions to~$L$ and to~$B$. The class of a place is its second coordinate; the class map onto $(\Z/N_1)^\times$ has the cosets of~$H$ as fibers, of three elements each, and the class map modulo~$N_0$ has fibers of $3\varphi(N_1)/\varphi(N_0)$ elements. Complex conjugation~$c$ is central in $\Gal(E/\Q)$, as $L$ is Galois and totally real and $B$ is abelian (row~5), and so are the elements $(1,u)$ of~$\mathcal G$. Three central subgroups enter: the group generated by $z=(1,-1)$; the tops
\[
\mathcal T_1=\{(1,u):u\equiv1\bmod N_0\},
\]
of order $\varphi(N_1)/\varphi(N_0)$, as $(\frac u{37})=1$ for these~$u$; and $C=\{(1,u):(\frac u{37})=1\}$, which contains~$z$ and~$\mathcal T_1$. For a prime~$p$ inert in~$k_d$ and unramified in~$E$, and a prime~$\mathfrak P$ of~$E$ above it, put $t_p=\Frob_{\mathfrak P}|_L$ and
\[
h_{\mathfrak P}=c\Frob_{\mathfrak P}=(t_p,-p)\in\mathcal G ,
\]
and at~$d$ let $t_d$ be the restriction to~$L$ of the Frobenius of a prime of~$E$ above~$d$ over~$k_d$ (\cref{lem:partners}).

{\footnotesize
\setlength{\tabcolsep}{3pt}\crefname{proposition}{Prop.}{Props.}\crefname{lemma}{Lem.}{Lems.}\crefname{corollary}{Cor.}{Cors.}\crefname{section}{\S}{\S\S}\crefname{subsection}{\S}{\S\S}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.022\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.125\textwidth}@{}}
\caption{Each use of the old field and its replacement. The declarations are located in \cref{app:lean}.}\label{tab:uses}\\
\toprule
& Fact of the old field that is used & Where it is used & What replaces it for~$E$, and what that needs & Proved in\\
\midrule
\endfirsthead
\toprule
& Fact of the old field that is used & Where it is used & What replaces it for~$E$, and what that needs & Proved in\\
\midrule
\endhead
\bottomrule
\endlastfoot
1 & $B$ has the power basis $1,\zeta,\dots$ over~$k_d$, which gives its tight frames & \decl{Parameters.isTightFrame_zeta_pow}, \decl{Parameters.exists_isTightFrame} & Frames of~$E$, products of frames of~$B$ with relative frames from~$L$, at every constant above a threshold that the theta products and the conjugates of the jets meet; the generator of the vacuum takes its own frame. Needs $37\mid N_0$ and the Weil data of row~13. & \cref{prop:frames,prop:vacuum}\\\addlinespace
2 & Norms from~$B$ to~$k_d$: $\Nm\zeta=1$ and $\Nm(\zeta^{N_1/4}(\zeta-1))=1$ & \decl{Data.exists_char_hasWeight}; the Weil data & The same elements, as $\Nm_{E/k_d}=\Nm_{B/k_d}^3$ on~$B$. Needs $N_1$ not a prime power and $\Phi_{N_1}$ irreducible over~$k_d$. & \cref{prop:weil}\\\addlinespace
3 & $B$ embeds in $\Q(\mu_{N_1d})$ & \decl{Parameters.toCycloField}, \decl{Data.algebraMap_mem_cycloField}; used by the twist fitting, the denominator bound and the odd-class bound & Every embedding of~$E$ lies in $L\cdot\Q(\zeta_{N_1d})$, and the three users hold for that field. Needs the CM field with a primitive $5040$-th root of unity of \cref{lem:E}, the odd-class bound~\eqref{eq:oddE}, and the size bounds. & \cref{cor:oddE,lem:sizes}\\\addlinespace
4 & An element of a local Galois group at~$\ell$ that fixes $\mu_{N_1d}$ fixes~$B$ & \decl{fixes_emb_of_fixes_rootsOfUnity}; used by the one-place defect & It fixes~$E$ if it also fixes~$L$: at $\ell=g_0,g_1$, which split completely in~$L$, and at an inertia element above $\ell\nmid N$, as every prime dividing~$d_L$ divides~$74$, which divides~$N$. No bound changes. & \cref{sec:changes,sec:level}\\\addlinespace
5 & $B$ is abelian over~$\Q$, so it is CM with central complex conjugation, and $\Gal(B/\Q)$ is transitive on the primes above~$p$ & the abelian instance and the CM type; \decl{Parameters.exists_smul_eq_or_star} & $E$ is Galois over~$\Q$ and CM, with central complex conjugation, as $L$ is Galois and totally real and $B$ is abelian. No bound changes. & \cref{lem:E,lem:partners}\\\addlinespace
6 & The places of~$B$ form a commutative group & the group law, as a group law only & The places are~$\mathcal G$, with its own group law; $E/k_d$ is Galois. No bound changes. & \cref{sec:places}\\\addlinespace
7 & Commutativity of the places: commuting factors, canceling a ratio, normalizing products, three-term-free sets in a commutative group & the existence of data, the marked primes, the frame rows, the induced places, the thick spacing, the remainder and the split level & Left multiplication by~$h_{\mathfrak P}$ and the partners; orbits, marking, collisions and the thick set built from the central $\mathcal T_1$, $z$ and~$C$; a ratio of places is $v'^{-1}v$. The groups of uses and their lemmas are listed after \cref{lem:thick}. & \cref{lem:partners,lem:orbits,lem:marking,lem:collisions,lem:thick}\\\addlinespace
8 & The permutation of the places by $\sigma\in\operatorname{Aut}(\C/k_d)$, and the trace as a sum over places & \decl{Parameters.placePerm}; the Galois conjugates of the lift; \decl{Parameters.coe_trace_eq_sum} & Left multiplication by the place of $\sigma\circ\Phi_1$, and $\operatorname{Tr}_{E/k_d}y=\sum_\tau\Phi_\tau(y)$, true for every CM field Galois over~$k_d$. No bound changes. & \cref{sec:frame}\\\addlinespace
9 & The class of a place modulo~$N_1$ is a cyclotomic character, with a global inverse that labels integers by places & \decl{Parameters.placeClass}, \decl{Parameters.placeOfInt}, used by the marking, the admissible pairings of places and the frame rows; \decl{placeClass_ratio} & The class map modulo~$N_1$ is the cyclotomic character of~$\mathcal G$, onto with fibers the cosets of~$H$; the integers are labeled by their partners $u_j$, with the exact residue degree $\operatorname{lcm}(2,\ord h_{\mathfrak P})$ and Frobenius $\sigma^{-1}\Frob_{\mathfrak P}\sigma$ at the prime of~$\sigma$. The return order becomes~$o_{\mathfrak P}$. Needs $p$ inert in~$k_d$ and unramified in~$E$. & \cref{lem:partners,lem:orbits,lem:marking}\\\addlinespace
10 & The Frobenius at a prime is the label of the prime & \decl{Parameters.frobElem_eq_one}, \decl{Parameters.frob_ext}, \decl{Parameters.frob_iff_eq_frobElem_pow} & False for~$E$ in general. At inert~$p$ and at~$d$ the congruence with the partner~$u_j$, at $d$ for every $j\ge0$; at $g_0$, $g_1$ and~$\mathcal N$, complete splitting in~$E$. The data's window property and the choice of the level from it (\decl{Data.exists_prime_window}, \decl{Data.N}) carry this splitting at every datum. Needs these three primes split completely in~$L$, which \cref{cor:windows} gives in every window for large~$x$. & \cref{lem:partners}, \cref{sec:level}\\\addlinespace
11 & There are $[B:k_d]=\varphi(N_1)$ places, of which $\varphi(N_1)/\varphi(N_0)$ have class~$1$ modulo~$N_0$ & \decl{Parameters.card_infinitePlace_E}, used by the size bound, the generator of the vacuum, the Gaussian estimate, the Hecke trace and the remainder; \decl{Parameters.card_placeClass_eq}, used by the remainder and the prime sum & There are $\#\mathcal G=3\varphi(N_1)$ places, and the tops are~$\mathcal T_1$, of order $\varphi(N_1)/\varphi(N_0)$; the thick count gains the factor $[t_p^j=1]$. The size bounds hold with the same~$c_\ast$, as $3\varphi(N_0)\le3c_\ast\le e^{c_\ast}$. & \cref{lem:sizes,lem:thick,prop:remainder}\\\addlinespace
12 & The relative different of $B/k_d$ is generated by $\Phi_{N_1}'(\zeta)$, which divides~$N_1$ & \decl{Parameters.relDifferentGen}, \decl{Parameters.relDifferent_spec}; used by the valuation identity, the strong size control (\decl{Data.hasLogBound_varpi}) and \decl{Parameters.herm_mem_quadInt} & The generator $\gamma_E/\sqrt{-d}$ of $\mathfrak D_{E/k_d}$, with $\gamma_E$ the skew generator of $\mathfrak D_{E/\Q}$ of \cref{prop:different}, and the idele~$\alpha_E$ of \cref{prop:weil}: equal orders above each prime of~$k_d$, by the component choices in \cref{prop:weil} and the Galois stability of the relative different, and $\fa\bar\fa=\mathfrak D_{E/k_d}^{-1}$ by~\eqref{eq:selfdual}, hence $h(\fa,\fa)\subset\cO_{k_d}$; the norms of the period factor and of the vacuum root (\cref{prop:weil}(c),(d)); $\ord_w(j\alpha_E\bar\alpha_E)=-\ord_w\gamma_E$, the sizes of~$\gamma_E$ at the infinite places and the product of its conjugates (\cref{prop:different} and the paragraph after it, \cref{lem:sizes}(b)); $N_1\alpha_E$ and $\alpha_E^{-1}$ integral and $N_1d\in\mathfrak D_{E/\Q}$ (\cref{lem:R12}(c),(d)). Needs $37\mid N_0$. & \cref{prop:weil,prop:different,lem:R12,lem:sizes}\\\addlinespace
13 & The Weil data and the period factor of~$B$ & \decl{Parameters.instWeilDataE}, \decl{Parameters.norm_iota_periodFactor} & The Weil data of \cref{prop:weil}, with $\alpha_E$ above~$c_0$, and its norm statement. Needs $37\mid N_0$, so that $F$ is the maximal abelian subfield of~$L$ and $B$ that of~$E$, and the CM type. & \cref{prop:weil}\\
\end{longtable}
}

\subsection{The places}\label{sec:places}
This section proves the replacements of rows 5, 7, 9 and~10 of \cref{tab:uses}. Let $p$ be a prime, $\iota_p$ an embedding of~$\bar\Q$ in~$\bar\Q_p$, and $v_p$ the valuation of~$\bar\Q_p$ with $v_p(p)=1$. Let $\mathfrak P$ be the prime of~$E$ induced by $\iota_p\circ\Phi_1$; for $\sigma\in\Gal(E/\Q)$ the prime induced by $\iota_p\circ\Phi_1\circ\sigma$ is $w_\sigma=\sigma^{-1}\mathfrak P$, and $\bar w_\sigma=w_{c\sigma}$. \Cref{lem:partners} replaces the development's rule that Frobenius moves the places by the class of~$-p$ (\decl{Parameters.frob_ext}, \decl{Parameters.frob_iff_eq_frobElem_pow}, \decl{Parameters.smul_eq_iff_inert}, \decl{Parameters.smul_eq_star_iff_inert}, \decl{Parameters.q_eq_inert}) and its statements at the primes $\equiv1\bmod N_1d$ (\decl{Parameters.frobElem_eq_one}, \decl{Parameters.smul_ne_star}, \decl{Parameters.q_eq_of_modEq_one}).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:partners}
\begin{enumerate}
\item Let $p$ be inert in~$k_d$ and unramified in~$E$, $\mathrm{Fr}=\Frob_{\mathfrak P}$ and $h=h_{\mathfrak P}=c\mathrm{Fr}$. For $\sigma,\sigma'\in\mathcal G$, $w_{\sigma'}=w_\sigma$ if and only if $\sigma'\in\langle h^2\rangle\sigma$, and $w_{\sigma'}=\bar w_\sigma$ if and only if $\sigma'\in h\langle h^2\rangle\sigma$. The residue degree of~$w_\sigma$ over~$p$ is $\operatorname{lcm}(2,\ord h)$, with $\ord h=\operatorname{lcm}(\ord t_p,\ord(-p\bmod N_1))$, and its Frobenius is $\sigma^{-1}\mathrm{Fr}\sigma$.
\item Let $p=d$, let $j_0$ generate the inertia group of~$\mathfrak P$ in $\Gal(E/\Q)$, and let $\mathrm{Fr}_d\in\mathcal G$ be the Frobenius of~$\mathfrak P$ over the prime~$\mathfrak d$ of~$k_d$ above~$d$. Then $j_0$ is central, $cj_0=z$ and $\mathrm{Fr}_d=(t_d,d)$, and $w_{\sigma'}=w_\sigma$ or $w_{\sigma'}=\bar w_\sigma$ according as $\sigma'\in\langle \mathrm{Fr}_d\rangle\sigma$ or $\sigma'\in z\langle \mathrm{Fr}_d\rangle\sigma$. The residue degree of~$w_\sigma$ over~$d$ is $\ord \mathrm{Fr}_d$, and its Frobenius over~$\mathfrak d$ is $\sigma^{-1}\mathrm{Fr}_d\sigma$.
\item Put $u_j=h^j$ in~(a) and $u_j=z\mathrm{Fr}_d^j=(t_d^j,-d^j)$ in~(b), for every $j\ge0$. For odd~$j$ in~(a) and every $j\ge0$ in~(b), and for every $y\in\cO_E$ and every $\sigma\in\mathcal G$,
\[
v_p\bigl(\iota_p\Phi_{u_j\sigma}(y)-\iota_p\Phi_\sigma(\bar y)^{p^j}\bigr)\ge\tfrac12\bigl(1-(\tfrac pd)\bigr),
\]
that is, at least~$1$ in~(a) and at least~$\tfrac12$ in~(b); and $u_j$ is the only element of~$\mathcal G$ with this property.
\item In (a) and~(b), let $(w_i)$ be a tight frame of~$E$ of constant~$q$, each vector repeated by its multiplicity, and put $z_{\sigma,i}=\iota_p\Phi_\sigma(\bar w_i)$. Then every $z_{\sigma,i}$ is integral, and for every $j$ as in~(c) and all $\sigma,\sigma'\in\mathcal G$
\[
\sum_iz_{\sigma,i}^{p^j}z_{\sigma',i}\equiv q\,[\sigma'=u_j\sigma]
\]
modulo the elements of valuation at least $\tfrac12(1-(\frac pd))$.
\item If $p\equiv1\bmod N_1d$ splits completely in~$L$, it splits completely in~$E$: the $2\#\mathcal G$ primes $w_\sigma$ and $\bar w_\sigma$, $\sigma\in\mathcal G$, are distinct, and each has norm~$p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $p$ is unramified, the decomposition group of~$\mathfrak P$ is~$\langle \mathrm{Fr}\rangle$. The equation $w_{\sigma'}=w_\sigma$ says $\sigma'\sigma^{-1}\mathfrak P=\mathfrak P$, and $w_{\sigma'}=\bar w_\sigma$ says $c\sigma'\sigma^{-1}\mathfrak P=\mathfrak P$, as $c$ is central. So the two conditions are $\sigma'\sigma^{-1}\in\langle \mathrm{Fr}\rangle\cap\mathcal G$ and $\sigma'\sigma^{-1}\in c\langle \mathrm{Fr}\rangle\cap\mathcal G$. As $p$ is inert in~$k_d$, $\mathrm{Fr}^i$ lies in~$\mathcal G$ exactly for even~$i$, and $c\mathrm{Fr}^i$ exactly for odd~$i$; as $c$ is central and $c^2=1$, $\mathrm{Fr}^i=c^ih^i$, so these two sets are $\langle h^2\rangle$ and $h\langle h^2\rangle$. Since $c\notin\mathcal G$, $\mathrm{Fr}^i=c^ih^i=1$ exactly when $i$ is even and divisible by $\ord h$; so the residue degree $\ord \mathrm{Fr}$ is $\operatorname{lcm}(2,\ord h)$, and $\ord h$ is the lcm of the orders of its two coordinates. Transporting the residue map by~$\sigma^{-1}$ gives $\Frob_{\sigma^{-1}\mathfrak P}=\sigma^{-1}\mathrm{Fr}\sigma$.

(b) The field $L(\zeta_{N_1})$ is unramified at~$d$, as $L$ is ramified only at $2$ and~$37$ and $d\nmid N_1$, while $k_d$ is ramified there. So the inertia group $\langle j_0\rangle$ has order two, and $j_0$ is the element of $\Gal(E/\Q)$ trivial on $L(\zeta_{N_1})$ and non-trivial on~$k_d$. As $E$ is the compositum of these two fields, which meet in~$\Q$, $\Gal(E/\Q)$ is the product of their groups and $j_0$ is central; and $cj_0$ is trivial on~$k_d$ and equal to~$c$ on $L(\zeta_{N_1})$, so $cj_0=z$. As $\mathfrak d$ is the only prime above~$d$ and $E/k_d$ is unramified at~$\mathfrak d$, the decomposition group of~$\mathfrak P$ is $\langle \mathrm{Fr}_d\rangle\cup j_0\langle \mathrm{Fr}_d\rangle$, with $\langle \mathrm{Fr}_d\rangle$ its intersection with~$\mathcal G$. The argument of~(a) gives the two cosets, as $c\langle \mathrm{Fr}_d\rangle\cap\mathcal G$ is empty and $cj_0\langle \mathrm{Fr}_d\rangle=z\langle \mathrm{Fr}_d\rangle$. The residue field of~$\mathfrak d$ is~$\mathbb F_d$, so the residue degree of~$\mathfrak P$ over~$d$ is $\ord \mathrm{Fr}_d$, and $\mathrm{Fr}_d$ acts on~$\zeta$ as the Frobenius at~$d$, $\zeta\mapsto\zeta^d$; so $\mathrm{Fr}_d=(t_d,d)$, and the Frobenius at $\sigma^{-1}\mathfrak P$ is $\sigma^{-1}\mathrm{Fr}_d\sigma$.

(c) In~(a), for odd~$j$, $u_j\sigma y=c\mathrm{Fr}^j\sigma y=\mathrm{Fr}^j(\sigma\bar y)$, as $c$ is central; $\mathrm{Fr}^j$ induces $x\mapsto x^{p^j}$ on $\cO_E/\mathfrak P$, and $\iota_p\circ\Phi_1$ maps~$\mathfrak P$ into the elements of valuation at least~$1$, as $\mathfrak P$ is unramified. In~(b), $u_j\sigma y=cj_0\mathrm{Fr}_d^j\sigma y=j_0\mathrm{Fr}_d^j(\sigma\bar y)$; $j_0$ acts trivially on $\cO_E/\mathfrak P$, $\mathrm{Fr}_d$ as $x\mapsto x^d$, and $\iota_d\circ\Phi_1$ maps~$\mathfrak P$ into the elements of valuation at least~$\tfrac12$, as $\mathfrak P$ has ramification index~$2$ over~$d$. If $u\in\mathcal G$ has the same property, then $g=uu_j^{-1}$ satisfies $gx-x\in\mathfrak P$ for every $x\in\cO_E$, so $g$ stabilizes~$\mathfrak P$ and acts trivially on its residue field; that is, $g$ lies in the inertia group, which meets~$\mathcal G$ trivially (in~(b), $j_0\notin\mathcal G$). So $u=u_j$.

(d) The vectors of a tight frame lie in the lattice~$\fa$ of \cref{prop:weil}, and $N_1\alpha_E$ is integral (\cref{lem:R12}(c)), so $N_1w_i\in\cO_E$; as $p\nmid N_1$, every $z_{\sigma,i}$ is integral. By~(c) for $y=N_1w_i$, and as $N_1^{p^j}\equiv N_1\bmod p$ and $N_1$ is a unit at~$p$, $z_{\sigma,i}^{p^j}\equiv\iota_p\Phi_{u_j\sigma}(w_i)$. As $c$ is central, $z_{\sigma',i}=\iota_p\bigl(\overline{\Phi_{\sigma'}(w_i)}\bigr)$, and the frame identity $\sum_i\Phi_{u_j\sigma}(w_i)\overline{\Phi_{\sigma'}(w_i)}=q\,[\sigma'=u_j\sigma]$ holds in~$\Phi_1(E)$; applying~$\iota_p$ gives the congruence.

(e) Such a prime splits completely in~$B$, as $p\equiv1\bmod N_1$ and $(\frac{-d}p)=(\frac pd)=1$, and so in the compositum $E=L\cdot B$. So every decomposition group above~$p$ is trivial, $\sigma\mapsto\sigma^{-1}\mathfrak P$ is a bijection from $\Gal(E/\Q)=\mathcal G\cup c\mathcal G$ onto the primes above~$p$, and every residue degree is~$1$.
\end{proof}

At the primes $g_0$, $g_1$ and~$\mathcal N$ of the data, which split completely in~$L$ (\cref{sec:level}), part~(e) is what the development's statements at these primes use. At each prime not split in~$k_d$ the development's partner $v_{-p^j}\sigma$ becomes $u_j\sigma$, for every $j\ge0$. The development forms the partner also at a zero multiplicity and at the even powers of an inert prime, where the prime sum has weight $1-(\frac\nu d)=0$, and it reads the congruences of (c) and~(d) only for odd~$j$ at an inert prime and for every $j\ge0$ at~$d$.

\Cref{lem:orbits} replaces the development's return order, the order of~$-p$ modulo~$N_0$ (\decl{Data.o₀}, \decl{Data.placeOfInt_mul_mem_tops_iff}), and the divisibility of the orbit length at a served prime (\decl{Data.IsServed.m_dvd_orderOf}).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:orbits}
Let $p$, $\mathrm{Fr}$ and~$h$ be as in \cref{lem:partners}(a), $D=\ord h$, and
\[
o=o_{\mathfrak P}=\operatorname{lcm}\bigl(\ord t_p,\ord(-p\bmod N_0)\bigr).
\]
\begin{enumerate}
\item For $\tau\in\mathcal T_1$ and $e\in\Z$, $h^e\tau\in\mathcal T_1$ if and only if $o\mid e$. So $o\mid D$, and the tops in $\langle h\rangle\tau$ are the $D/o$ distinct places $h^{ko}\tau$, $0\le k<D/o$.
\item $o$ differs from $\ord(-p\bmod N_0)$ exactly when $t_p$ is a $3$-cycle and $3\nmid\ord(-p\bmod N_0)$, and then it is three times that order. In particular $o$ and $\ord(-p\bmod N_0)$ have the same parity.
\item Let $m=2^{r/22}$ be the number of lifts, $\mathfrak r$ the least integer with $p^{\mathfrak r}\ge m$, and call~$p$ \emph{served} if it is inert in~$k_d$, $p\not\equiv\pm1\bmod m$, and $o$ is odd with $o\le\mathfrak r$. Then $m\mid D$ for every served~$p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integers~$e$ with $h^e\tau\in\mathcal T_1$ are those with $h^e\in\mathcal T_1$, the preimage of the subgroup~$\mathcal T_1$ under $e\mapsto h^e$, so a subgroup of~$\Z$ containing~$D$. As $h^e=(t_p^e,(-p)^e)$ and $\mathcal T_1=\{(1,u):u\equiv1\bmod N_0\}$, it is~$o\Z$. The exponent~$e$ matters only modulo~$D$.

(b) If $t_p$ is a transposition, $(\frac{-p}{37})=\sgn t_p=-1$, as $h\in\mathcal G$, so $\ord(-p\bmod37)$ is even and $o=\ord(-p\bmod N_0)$. If $t_p=1$ there is nothing to prove, and if $t_p$ is a $3$-cycle, $o=\operatorname{lcm}(3,\ord(-p\bmod N_0))$.

(c) Write $m=2^{b_0+1}$, so that $r=22(b_0+1)$, and $p'=-p$. As $h^D=1$, $p'^D\equiv1\bmod N_1$, hence modulo $2^{r+1}$, so $2^r$ divides $(p'-1)D$ or $(p'+1)D$ (\decl{two_pow_dvd_or_of_pow_eq_one}). At a served prime $p'-1$ and $p'+1$ have $2$-adic valuation at most~$b_0$, so $2^{r-b_0}\mid D$, and $m\mid D$ as $r-b_0\ge b_0+1$.
\end{proof}

The change in~(b) occurs at served primes. For $N_0=683760$ and $d=341879$, the prime $p=10256399$ is inert in~$k_d$ and $\equiv-1\bmod N_0$, and the cubic is irreducible modulo~$p$, so $o=3$, where the development's order is~$1$. For all large~$x$, $p<x_1$ and $m>p^2$, so $p$ is not $\equiv\pm1\bmod m$, $\mathfrak r\ge3$, and $p$ is served.

For a prime~$w$ of~$E$ above~$p$ put $A_w=a\,\#\{\tau\in\mathcal T_1:w_\tau=w\}$, with $a$ the scale of \cref{lem:primeterm} (\decl{Data.markExponent}). A set~$\Lambda$ of primes above~$p$ is \emph{marked} if $p<x_1$, $p$ is not split in~$k_d$, $\Lambda$ contains no conjugate pair, each of its primes is induced by a top, and $p$ is served when $\Lambda\ne\varnothing$; it is \emph{fully marked} if moreover every top induces a prime in~$\Lambda$ or the conjugate of one (\decl{Data.IsMarked}, \decl{Data.IsFullMark}).

\Cref{lem:marking} replaces the cyclic data that the development builds at a marked prime from the class of~$-p$ (\decl{Data.IsMarked.hasType_markOperator}).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:marking}
Let $p$, $\mathrm{Fr}$, $h$, $D$ and~$o$ be as in \cref{lem:orbits}.
\begin{enumerate}
\item Suppose $o$ is odd and $D$ even, let $\tau\in\mathcal T_1$, $w=w_\tau$ and $n=D/o$. The $n$ tops $h^{ko}\tau$, $0\le k<n$, are all the tops that induce $w$ or~$\bar w$, and they alternate between the two. So $A_w=A_{\bar w}=an/2$. For a fully marked~$\Lambda$, $\sum_{w\in\Lambda}A_w=a\#\mathcal T_1/2$, and for a marked~$\Lambda$, $\sum_{w\in\Lambda}A_w\le a\#\mathcal T_1/2$.
\item Let $p$ be served, let $w$ be a prime of a marked~$\Lambda$, and let $\tau\in\mathcal T_1$ be a top with $w_\tau=w$. The embeddings $\iota_p\circ\Phi_1\circ \mathrm{Fr}^{ko}\tau$, $0\le k<n$, all induce~$w$; for every~$y$ integral at~$w$,
\[
\iota_p\Phi_1\bigl(\mathrm{Fr}^{(k+1)o}\tau y\bigr)\equiv\bigl(\iota_p\Phi_1(\mathrm{Fr}^{ko}\tau y)\bigr)^{p^o}\pmod p ;
\]
and the residue field of~$w$ has $p^D=(p^o)^n$ elements.
\item In~(b) the development's twisted Hecke estimate applies at~$w$ with this cycle of embeddings. Let $I$ be the integral columns. For every truncation~$J$, the operator $p^{A_w}T_{w,\mathfrak r}$ maps~$I$ into itself, and the index of $p^{A_w}T_{w,\mathfrak r}I+p^JI$ in~$I$ divides~$p^e$ for an integer~$e$ at most the dimension of the columns times
\[
128A_w\log b/(mp)+J/x^{14}+x^{40}.
\]
Here a submodule~$I'$ of~$I$ has index dividing~$p^e$ when every finite family in~$I$ is carried into~$I'$ by a square matrix over the coefficient ring whose determinant divides~$p^e$ (\decl{IndexDvd}).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:partners}(a), $w_{h^e\tau}$ is $w$ for even~$e$ and~$\bar w$ for odd~$e$, the parity being well defined modulo the even number~$D$. The tops inducing $w$ or~$\bar w$ lie in $\langle h\rangle\tau$, so by \cref{lem:orbits}(a) they are the $h^{ko}\tau$, and as $o$ is odd, $ko$ has the parity of~$k$. So $n$ is even and each of the two primes is induced by $n/2$ of them. A fully marked~$\Lambda$ contains exactly one prime of each pair met by the tops, so exactly half the tops induce a prime of~$\Lambda$; a marked~$\Lambda$ contains at most one prime of each pair.

(b) As $c$ is central, $c^{ko}h^{ko}\tau=\mathrm{Fr}^{ko}\tau$: the labels $h^{ko}\tau$ with $k$ odd are corrected by conjugation. The prime induced by $\iota_p\circ\Phi_1\circ \mathrm{Fr}^{ko}\tau$ is $\tau^{-1}\mathrm{Fr}^{-ko}\mathfrak P=\tau^{-1}\mathfrak P=w$. As $\mathrm{Fr}^o$ induces $x\mapsto x^{p^o}$ on $\cO_E/\mathfrak P$, the reductions advance by the $p^o$-power map, and modulo~$p$ this holds on the local valuation ring, as $p$ is unramified. By \cref{lem:partners}(a) the residue field has $p^{\operatorname{lcm}(2,D)}=p^D$ elements, as $m\mid D$ (\cref{lem:orbits}(c)) and $m$ is even.

(c) A square root of~$p$ is integral in the valuation ring of the coefficients, $p$ is a uniformizer at $w\ne\bar w$, and $p<x_1\le\min(g_0,g_1,\mathcal N)$ gives maximal compact level at~$w$. With~(b) these are the range, signs, residue maps and cardinality of the cyclic twisting data of the estimate (\decl{Columns.hasType_markOperator}). Its numerical hypotheses (\decl{HeckeSizes}) hold as for~$B$. Put $\ell=n/2$, $Y=x^{40}$, $\kappa=x^{-14}$ and $X=\log x$, and let $k'=\mathfrak n+1-m$ (\decl{Data.k}). By the data and \cref{lem:sizes}(a), $D,n\le\#\mathcal G\le x^{12}$, $1\le o\le\mathfrak r\le32X$, $e^{-2}x^5\le k'\le x^6$, $x^{1/2}\le m\le2x^{1/2}$ and $bx\le a\le ebx$. So $2\mathfrak r\le k'$, $\kappa\le1\le Y$ and $2\ell=n$. As $p\ge13$ and $m\mid D$, $nak'(\ell+2)+a+k'\le10bx^{31}<b^2\le e^m\le P^\ell$, with $P=p^o$. Also $6(2(k'+k'^2)Dn+2)+2\le24x^{36}+14\le Y$, and $2(n+2)k'/Y\le6x^{-22}\le\kappa$. With $Z=\log x_1$, $10^6X\le Z$ and $Z^6\le\log b$, so $3\mathfrak ro\log p\le3(32X)^2Z\le\tfrac12\log b$, and $(Y+n(k'+1))k'P^{3\mathfrak r}+k'+2\le4x^{46}b^{1/2}\le a/Y$. Finally $P^{2\mathfrak r}\ge mp$ and $m\mathfrak r^2\le k'$, so the last error $na(P^{-2\mathfrak r}+\mathfrak r^2/(k'P))$ is at most $2na/(mp)\le128A_w\log b/(mp)$.
\end{proof}

For the ordered product of these operators over~$\Lambda$, repeated $m$ times, take $J=\lceil2m\#\mathcal G\,a/p\rceil$ and add the exponents. Each of the three resulting terms is at most $L_p=\#\mathcal G\,a(\log b)^2/p$: the first as $\sum_{w\in\Lambda}A_w\le a\#\mathcal G/2$; the second as $m\#\Lambda J/x^{14}\le(\#\mathcal G\,a/p)(8/x)+m\#\mathcal G/x^{14}$; and the third as $m\#\Lambda x^{40}\le m\#\mathcal G\,x^{40}$ and $p<x_1\le b^{10^{-6}}$. This gives $3\,\mathrm{loss}(p)$ per dimension, the development's bound for this product (\decl{Data.IsMarked.hasType_prod_markOperator_pow}), where $\mathrm{loss}(p)=L_p$, multiplied by~$m$ if $p\equiv\pm1\bmod m$ (\decl{Data.loss}).

For a set~$S$ of places, a \emph{collision} outside~$S$ at~$p$ is a pair $(\tau,e)$ with $e\ge1$, $e$ odd or $p=d$, and $\tau$ and $u_e\tau$ both in $\mathcal T_1\setminus S$; its weight is~$a/p^e$, and $B_p(S)$ is the total weight of the collisions outside~$S$ (\decl{Data.IsCollision}, \decl{Data.collisionSum}). \Cref{lem:collisions} replaces the development's count of collisions and its avoidance of the thick places, which use the class of~$-p^e$.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:collisions}
Let $p<x_1$ be inert in~$k_d$ or $p=d$.
\begin{enumerate}
\item At inert~$p$ every collision exponent is odd and divisible by~$o$, so there is no collision if $o$ is even. At~$d$, for every $e\ge0$ and $\tau\in\mathcal T_1$, the class of $u_e\tau$ modulo~$N_0$ is $-d^e\not\equiv1$, so $u_e\tau$ is not a top (\decl{Data.ne_d_of_placeClass_eq}); in particular there is no collision.
\item If every collision exponent outside~$S$ is at least~$v$, then $B_p(S)\le2\#\mathcal G\,a/p^v$.
\item If $p$ is not served, $m\,B_p(\varnothing)\le\mathrm{loss}(p)$. If $p$ is served and $\Lambda$ is fully marked, then $B_p(S)=0$ for the set~$S$ of tops that induce a prime of~$\Lambda$.
\item At inert~$p$ with $o$ odd, no place $h^e\tau$ with $\tau\in\mathcal T_1$ and $e\in\Z$ is thick.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At inert~$p$ this is \cref{lem:orbits}(a). At~$d$, the class of $u_e\tau$ modulo~$N_0$ is $-d^e$. As $d\equiv N_0/2-1\bmod N_0$ and $4\mid N_0$, $d^2\equiv1\bmod N_0$, so $-d^e$ is $-1$ or~$-d$ modulo~$N_0$, and neither is~$1$, as $N_0\nmid d+1$.

(b) There are at most $\#\mathcal T_1\le\#\mathcal G$ tops, and $\sum_{e\ge v}p^{-e}\le2p^{-v}$.

(c) If $p\equiv\pm1\bmod m$, take $v=1$: $mB_p(\varnothing)\le2m\#\mathcal G\,a/p\le\mathrm{loss}(p)$, as $(\log b)^2\ge2$. Otherwise a collision at inert~$p$ forces $o$ odd by~(a), and as $p$ is not served, $o>\mathfrak r$, so every collision exponent is at least $\mathfrak r+1$; as $p^{\mathfrak r}\ge m$, $mB_p(\varnothing)\le2m\#\mathcal G\,a/p^{\mathfrak r+1}\le\mathrm{loss}(p)$. At~$d$, $B_d(\varnothing)=0$ by~(a). If $p$ is served, a collision $(\tau,e)$ has $e$ odd, so $\tau$ and $h^e\tau$ induce conjugate primes (\cref{lem:partners}(a)), one of which is in~$\Lambda$; so $\tau$ or $h^e\tau$ lies in~$S$.

(d) The map $\pi\colon\mathcal G\to(\Z/N_0)^\times$, $(t,u)\mapsto u\bmod N_0$, is a homomorphism. The image of~$h$ is $-p$, of order dividing the odd number~$o$, and every top maps to~$1$, so $\pi(h^e\tau)$ lies in a subgroup of odd order; every thick place maps to~$-1$, of order two.
\end{proof}

\Cref{lem:thick} replaces the development's thick set, built in the commutative group of places (\decl{exists_three_term_free}, \decl{exists_data}), and its count of the thick places met by the translates of the tops (\decl{Data.remainder_eq}).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:thick}
Let $M=N_03^{\lfloor\log_3r\rfloor+5}$ and $\phi\colon C\to(\Z/2^{r+1})^\times$, $(1,u)\mapsto u\bmod2^{r+1}$.
\begin{enumerate}
\item For all large~$x$ there is a set $\Theta\subset z\mathcal T_1$ with $\#\Theta\ge(N_1/N_0)/\log b$, whose elements have second coordinate $\equiv-1\bmod M$, such that for $\sigma,\tau,\rho\in\Theta$ and $0<i<j\le324r$, $\phi(\sigma^{-1}\tau)^j=\phi(\sigma^{-1}\rho)^i$ implies $\phi(\sigma^{-1}\tau)=1$.
\item Let $\nu=p^j$, with $p$ inert in~$k_d$ and $j$ odd or $p=d$, and let $u_j$ be its partner (\cref{lem:partners}(c)). The number of tops~$\tau$ with $u_j\tau\in\Theta$ is
\[
n(\nu)=\#\Theta\cdot[\nu\equiv1\bmod N_0]\cdot[t_p^j=1].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The base $z=(1,-1)$ lies in~$C$, as $37\equiv1\bmod4$, and so does $g=(1,M+1)$, as $37\mid M$ and every prime divisor of~$N_1$ divides~$M$; and $g\in\mathcal T_1$, as $N_0\mid M$. Apply \decl{exists_three_term_free} to~$\phi$ on the commutative group~$C$, with base~$z$ and step~$g$, as \decl{exists_data} does in $(\Z/N_1)^\times$. The order~$a_0$ of~$\phi(g)$ satisfies $2^r\le(M+2)a_0$ (\decl{two_pow_le_of_pow_eq_one}). Put $W=x^{\varepsilon/6}$, so that $\log b=W^6$. In the construction for large~$x$, fix its dimension~$n_0$ with $2^r\le W^{n_0}$, and take a power of two~$Y$ with $Y^{n_0}\le2^r/W<(2Y)^{n_0}$. As $r\le32\log x$ and $M\le243N_0r$, for large~$x$ one has $(M+2)(324r)^{n_0}\le W$ and $2^{n_0}n_0\cdot243r\le W^3$, hence $(324rY)^{n_0}\le a_0$. The construction gives $\Theta\subset\{zg^e:e\ge0\}\subset z\mathcal T_1$ of size at least $Y^{n_0}/(n_0Y^2)>2^r/(2^{n_0}n_0W^3)\ge(N_1/N_0)/\log b$, as $Y\le W$; its second coordinates are $\equiv-1\bmod M$, and it has the stated property, with $\sigma^{-1}\tau$ for the ratio.

(b) Multiplication by $(1,u)\in C$ on either side of $(t,v)$ gives $(t,uv)$, so the count is the same with right multiplication. As $u_j=(t_p^j,-\nu)$ (with $t_d$ at $p=d$), each $\theta=(1,\theta_2)\in\Theta$ has the one candidate $\tau=u_j^{-1}\theta$, whose first coordinate is $t_p^{-j}$; so it can be a top only if $t_p^j=1$, and then it is $(1,-\nu^{-1}\theta_2)$, a top exactly when $\nu\equiv-\theta_2\equiv1\bmod N_0$.
\end{proof}

With these lemmas the proofs of the development's two column files, JetExponentBound and LocalStatement, run for~$E$ at the small nonsplit primes of the local argument, with~$h$ and the partners~$u_j$ acting on the left in place of the class of $-p$ and the places it names. \Cref{lem:partners}(a) tells which places induce a prime and which its conjugate, so that at a served~$p$ the odd partners of a place inducing~$w$ induce~$\bar w$, and it gives the residue field of a marked prime, with $p^{\operatorname{lcm}(2,D)}=(p^{D/2})^2$ elements, as $D$ is even at a served prime (\cref{lem:orbits}(c)); as an inert prime is unramified in~$E$, $p$ is a uniformizer at its primes. By \cref{lem:orbits}(a),(c), $h^e\tau$ returns to the tops exactly when $o\mid e$, and $m\mid D$ at a served prime. \Cref{lem:collisions} restricts the collision exponents, bounds the weight of the collisions by a geometric tail, gives the allowance at an unserved prime and the absence of collisions outside a full mark, and shows that at~$d$ the partners of the tops have the classes $-d^e\not\equiv1$, and at inert~$p$ with $o$ odd that the orbits of the tops avoid the thick places. These facts, with the marking of \cref{lem:marking}(a), the estimate at one marked prime in part~(c) and the estimate for the product that follows its proof, the frame congruences of \cref{lem:partners}(c),(d) and the period norm of \cref{prop:weil}(d) at $p\nmid N_1$, give the marked-sum, jet, low-column and Hecke estimates of the two files, and hence the local divisibility at served and unserved primes, with the same index bound and thresholds.

The uses of commutativity that row~7 of \cref{tab:uses} replaces fall into the following groups.
\begin{itemize}
\item The prime dictionary: the equal-or-conjugate and the odd shifts, the frame row, and the solution $v=\tau^{-1}\sigma$ of $\tau v=\sigma$ at the split primes (\cref{lem:partners}).
\item The cyclic ordering of the marked operator and the full marking (\cref{lem:orbits,lem:marking}).
\item The thick construction and the spacing of the thick places, with the ratio $v'^{-1}v$ (\cref{lem:thick}, \cref{sec:slots}).
\item The admissible pairings of places and their extraction, through $h^{-1}v$ and $(h^i\sigma)\sigma^{-1}=h^i$ in the three-term test (\cref{lem:partners,lem:collisions,lem:thick}).
\item The thick correction of the remainder (\cref{lem:thick}(b)).
\item The field set-up: left composition permutes the embeddings, Galois transitivity up to~$c$ gives transitivity up to conjugation, and summing the embeddings gives the relative trace (row~8).
\item The period norm: the primes induced above the fixed prime of~$k_d$ have equal multiplicity and equal idele norms (\cref{prop:weil}(d)).
\item The remaining uses: the group law itself, the old abelian instance and the CM type (rows 5 and~6).
\end{itemize}
All of these use only the group law of~$\mathcal G$ and the embeddings extending the fixed embedding of~$k_d$.

Two of these uses also depend on the scales of the data. In the three-term test, for $p\le k'=\mathfrak n+1-m$ and $0<i\le324r$, a trivial projected power would force $x^{11}\le2^r\le(p+1)i\le(k'+1)324r$, which is impossible at these scales. In the spacing of the thick places, three places $\sigma,\rho,\tau$ with $\sigma^{-1}\rho\equiv\pm\ell^n$ and $\sigma^{-1}\tau\equiv\pm\ell^i$ modulo the divisors of~$N_1$ prime to~$\ell$ (\decl{placeClass_ratio}), where $\ell\le k't$ is prime, $t=5\mathfrak n$ and $0<i<n\le27r$, are not all thick. For odd~$\ell$, \cref{lem:thick}(a) at $(2i,2n)$, as $2n\le324r$, would give $\ell^{2i}\equiv1\bmod2^{r+1}$, forcing $x^{11}\le2^r\le(\ell+1)\,2i\le54(k't+1)r$, which is impossible (\decl{Data.HasLogBound}), as $k't\le5\mathfrak n(\mathfrak n+1)<46x^{10}$ and $r\le32\log x$. For $\ell=2$, as $\sigma$ and~$\tau$ have second coordinates $\equiv-1\bmod M$, $\sigma^{-1}\tau\equiv1\bmod M$, so $4^i\equiv1\bmod3^{\lfloor\log_3r\rfloor+5}$; as~$4$ has order $3^{\lfloor\log_3r\rfloor+4}$ there, $3^{\lfloor\log_3r\rfloor+4}\le i<27r$, which is false, as $r<3^{\lfloor\log_3r\rfloor+1}$.

For example, take $N_0=683760$ and $d=341879$. The prime $4102561$ is $\equiv1\bmod N_0$ and its $t_p$ is a $3$-cycle, so at $\nu=p$ the development's tops meet $\#\Theta$ thick places and~$\mathcal T_1$ meets none; its first return to the tops is at $j=2$ in the development and at $j=6=o_{\mathfrak P}$ for~$\mathcal T_1$.

\subsection{The prime sum}\label{sec:primesum}
Every prime that ramifies in~$E$ divides~$N_1d$, and every prime dividing~$N_1$ splits in~$k_d$ (proof of \cref{prop:weil}); so a prime inert in~$k_d$ is unramified in~$E$. For each prime~$p$ inert in~$k_d$, and for $p=d$, fix a reference embedding~$\iota_p$, and with it the partners $u_{p,j}$ of \cref{lem:partners}(c): $h_{\mathfrak P}^j$ for odd~$j$, and $z\mathrm{Fr}_d^j$ at~$d$. The prime sum at a place~$\sigma$ is that of \cref{lem:primeterm} with these partners,
\[
P(y,\sigma)=\sum_{\nu=p^j\le a}\Lambda(\nu)\Bigl(1-\Bigl(\frac\nu d\Bigr)\Bigr)\bigl(y/\nu-w(u_{p,j}\sigma)\bigr)^+,
\]
the sum over the prime powers $\nu=p^j\le a$ with $p$ inert in~$k_d$ and $j$ odd, or $p=d$ and $j\ge1$; at the remaining prime powers $(\nu/d)=1$, so their terms are zero. By \cref{lem:thick}(b) the translate of~$\mathcal T_1$ by~$u_{p,j}$ meets~$\Theta$ in $n(\nu)=\#\Theta\cdot[\nu\equiv1\bmod N_0]\cdot[t_p^j=1]$ places.

\Cref{lem:reference} replaces the development's single embedding at each prime.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:reference}
Let $p$ be inert in~$k_d$ or $p=d$, let $\iota'$ be another embedding of~$\bar\Q$ in~$\bar\Q_p$, whose prime is $k\mathfrak P$ with $k\in\mathcal G$, and let $u'_j$ be its partners. Then $u'_j=ku_{p,j}k^{-1}$. Let $\nu=p^j$, and let $y$ be a real function on~$\mathcal G$ with $y(k\sigma k^{-1})=y(\sigma)$ for all $k,\sigma\in\mathcal G$. Then for every top~$\tau$
\[
\bigl(y(\tau)/\nu-w(u'_j\tau)\bigr)^+=\bigl(y(\tau)/\nu-w(u_{p,j}\tau)\bigr)^+,
\]
and
\[
\sum_{\sigma\in\mathcal G}\bigl(y(\sigma)/\nu-w(u'_j\sigma)\bigr)^+=\sum_{\sigma\in\mathcal G}\bigl(y(\sigma)/\nu-w(u_{p,j}\sigma)\bigr)^+ .
\]
\end{lemma}

\begin{proof}
The element~$k$ exists as $\mathcal G$ is transitive on the primes above the prime of~$k_d$ below~$\mathfrak P$. Transporting the residue map by~$k$ gives $\Frob_{k\mathfrak P}=k\Frob_{\mathfrak P}k^{-1}$, so $h_{k\mathfrak P}=kh_{\mathfrak P}k^{-1}$, as $c$ is central; the same holds for~$\mathrm{Fr}_d$, and $z$ is central. So $u'_j=ku_{p,j}k^{-1}$. The tops and the thick places are central, so conjugation by~$k$ fixes each top and maps~$\Theta$ and its complement onto themselves; hence $w(k\sigma k^{-1})=w(\sigma)$, as $w$ is $a/x$ on~$\Theta$ and $a/x_1$ elsewhere. At a top, $u'_j\tau=k(u_{p,j}\tau)k^{-1}$, which gives the first identity, and the change of variable $\sigma\mapsto k\sigma k^{-1}$ in the sum, with $y(k\sigma k^{-1})=y(\sigma)$, gives the second.
\end{proof}

The development's quantities built from these terms are of two kinds. The local divisibility asked at a top at order~$a$ (\decl{Data.localAsk}) and the prime sum at a top (\decl{Data.primeSum}) are top terms. The forced divisibility (\decl{Data.forcedPart}), the sum of the local asks at $y=w(\sigma)$ over all places~$\sigma$, and the cost of a direction (\decl{Data.dirCost}), the sum over all places~$\sigma$ of a term that does not depend on the reference less $P(w(\sigma),\sigma)$, are sums over all places. The divisibility asked of the chain (\decl{Data.gain}) is $m$ times the sum of the top asks at order~$a$ plus $mk'$ times the forced divisibility, with $k'=\mathfrak n+1-m$. At a place that is not a top, a local ask or a prime sum can change with the reference. For $N_0=683760$ and $d=341879$, $13$ is inert in~$k_d$ and $t_{13}$ is a transposition; take $x>13$, $\theta\in\Theta$ and $\sigma=u_{13,1}^{-1}\theta$. At order~$a$ the term of $\nu=13$ is $a/13-a/x$ for this reference and $a/13-a/x_1$ for a reference whose $t_{13}$ is another transposition, with coefficient~$1$ in the local ask and $2\log13$ in the prime sum; for the second reference the partner of~$\sigma$ at each odd power $13^j$, $j\ge3$, lies outside~$\Theta$, so that its term can only increase.

For $y\le a$ and every integer $U\ge\lceil x_1\rceil$, the prime sum at a place is the sum over the primes $p<U$ of its local asks times $2\log p$, with the same reference on both sides (\decl{Data.primeSum_eq_sum_localAsk}), and the development builds identities on this. Otherwise it reads local asks and prime sums through the top terms and the sums over all places, through the summability of the terms of one local ask inside its proofs at one embedding, through the vanishing of the local ask at a split prime, and in bounds that hold for every choice of partners. So the identities that sum over primes hold with the reference embeddings. Where an estimate at one $p$-adic embedding, which keeps that embedding's own partners, meets these quantities, in the Frobenius packing (\decl{Data.exists_isFrobPacking}) and in the lower bound for the jet exponent, \cref{lem:reference} moves the top terms and the sums over all places to those partners.

\needspace{4\baselineskip}
\begin{proposition}[the remainder identity]\label{prop:remainder}
In the notation of \cref{lem:primeterm}, with the tops~$\mathcal T_1$,
\begin{equation}\label{eq:remainderE}
\sum_{\tau\in\mathcal T_1}\bigl(P(a,\tau)-A\bigr)=a\Bigl(\#\Theta\bigl(R_E(x)-R_E(x_1)\bigr)+\#\mathcal T_1\,R_1(x_1)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Write $\lambda_1(\nu)=\Lambda(\nu)(1-(\frac\nu d))$ and $b_y(\nu)=(1/\nu-1/y)^+$. At each~$\nu$, $\#\mathcal T_1-n(\nu)$ tops are sent outside~$\Theta$, where $w=a/x_1$, and $n(\nu)$ into~$\Theta$, where $w=a/x$. So
\[
\frac1a\sum_{\tau\in\mathcal T_1}P(a,\tau)=\#\mathcal T_1\sum_\nu\lambda_1(\nu)b_{x_1}(\nu)+\#\Theta\sum_\nu\lambda_1(\nu)[\nu\equiv1\bmod N_0][t_p^j=1]\bigl(b_x(\nu)-b_{x_1}(\nu)\bigr).
\]
The first sum is $R_1(x_1)+\log x_1-1-c_d$. In the second, $[t_p^j=1]=f(\Frob_\nu)$, so it is $R_E(x)-R_E(x_1)+\delta(\log x-\log x_1)$, with $\delta=f_{\mathrm{pole}}/\varphi(N_0)=1/(3\varphi(N_0))$; the constant~$\kappa_E$ cancels. As $w$ is $a/x$ on~$\Theta$ and $a/x_1$ elsewhere, $\bar w=\log a-\log x_1-(\#\Theta/\#\mathcal G)(\log x-\log x_1)$, and $\#\mathcal T_1/\#\mathcal G=1/(3\varphi(N_0))=\delta$. So $\#\mathcal T_1A$ equals $a$ times $\#\mathcal T_1(\log x_1-1-c_d)+\#\Theta\,\delta(\log x-\log x_1)$, and subtracting gives~\eqref{eq:remainderE}. By \cref{lem:reference} the actual top sums may be used in this computation.
\end{proof}

\subsection{The last step}\label{sec:assembly}
For every large~$x$ the development gives a datum~$D$ (\decl{exists_data}), whose primes $g_0,g_1$ and level~$\mathcal N$ are chosen among the primes of their windows that split completely in~$L$ (\cref{cor:windows}). At every such datum the development's Theorems A, B and~C, run on~$E$ with the replacements of \cref{tab:uses}, give the two covolume bounds of \cref{sec:analytic-end} for a family~$\mathcal F$ of independent rows, with $\#\mathcal F$, $\mathcal I$ and~$\mathcal V$ as there, $\mathcal B=\#\mathcal G\,a(\log b)^3$ and $\mathrm{rem}$ the left side of~\eqref{eq:remainderE}; the space of rows is non-zero, by the filling step run with~$\gamma_E$ (\cref{sec:different}; \decl{Data.finrank_rows_ne_zero}), so the bounds may be divided by~$\dim\mathcal W$:
\[
\mathfrak h-3\,\mathcal B\log b\;\le\;\frac{\mathcal V+2\mathcal I}{\dim\mathcal W}\;\le\;\mathfrak h-m\,\mathrm{rem}+\mathcal B\log b+4x^{99}+10\,\mathcal B\log(1+b^2).
\]
The main term~$\mathfrak h$ common to the two bounds cancels, the errors are at most $(\log b)^2\mathcal B$ as over~$\Q$, and~\eqref{eq:star} holds for~$E$: $m\,\mathrm{rem}\le(\log b)^2\mathcal B$. Both bounds use the frames, the generator of the vacuum, the Weil data and the different (\cref{prop:frames,prop:vacuum,prop:weil,lem:R12,prop:different}), the size bounds (\cref{lem:sizes}), and the partners, the thick places and the change of embedding at~$p$ (\cref{lem:partners,lem:thick,lem:reference}). The upper bound also uses the return orders, the marking and the collisions (\cref{lem:orbits,lem:marking,lem:collisions}), and the lower bound the computation at~$d$ in \cref{lem:collisions}(a) and the odd-class bound (\cref{cor:oddE}).

The development's last step moves the second scale. For all large~$x$ its window lemma (\decl{IsPolar.exists_window_sub_mul_le}), applied to $v\mapsto R_E(e^v)$, polar by \cref{prop:polar}, and to $v\mapsto R_1(e^v)$, polar by the development's \decl{isPolar_primeError} at modulus~$1$, gives a point $u\in[10^6\log x,(10^6\log x)^2]$ at which
\[
R_E(e^u)-\frac{\#\mathcal T_1}{\#\Theta}\,R_1(e^u)\le x^{-10^6},
\]
as the lemma allows any multiplier of~$R_1$ in $[0,x^{10^6}]$, and $\#\mathcal T_1/\#\Theta$ lies in $[0,\log b]$ by \cref{lem:thick}(a), with $\log b=x^\varepsilon\le x^{10^6}$. Let $D'$ be~$D$ with $\log x_1$ replaced by~$u$. It is again a datum. Of its scale conditions, those that involve the second scale are $10^6\log x\le u$, which holds by the choice of~$u$, and $10^6u\le\log b$ and $6\log u\le\log\log b$, which hold at~$\log x_1$ and so at~$u$, as $u\le(10^6\log x)^2\le\log x_1$ by the construction of the data. Its other entries are those of~$D$, and its level is chosen again, in its own window, among the primes that split completely in~$L$ (\cref{sec:level}). At~$D'$, whose second scale is $x_1=e^u$, divide the main inequality by $m\,a\,\#\Theta$, and use \cref{prop:remainder}, $\#\Theta\ge\#\mathcal T_1/\log b$ (\cref{lem:thick}(a)) and $\#\mathcal G/\#\mathcal T_1=3\varphi(N_0)$. This gives
\[
R_E(x)-R_E(x_1)+\frac{\#\mathcal T_1}{\#\Theta}\,R_1(x_1)\le\frac{3\varphi(N_0)(\log b)^6}{m}\le3\varphi(N_0)\,x^{6\varepsilon-1/2},
\]
as $m\ge\sqrt x$. So, at fixed $(N_0,d)$ and $0<\varepsilon<\tfrac1{100}$,
\[
R_E(x)\le3\varphi(N_0)\,x^{6\varepsilon-1/2}+x^{-10^6}\le x^{8\varepsilon-1/2}
\]
for all large~$x$. This proves \cref{thm:onesided}.

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:mainproof}
Let $\rho$ be a zero of $L_F(s,\psi_3)$ with $\operatorname{Re}\rho>\tfrac12$. Choose $\varepsilon\in(0,\tfrac1{100})$ with $\beta=\tfrac12+8\varepsilon<\operatorname{Re}\rho$, take $37\mid N_0$, and let $d$ be the prime that \cref{thm:choice} gives for $\beta$ and $y=|\operatorname{Im}\rho|$, with $d\equiv N_0/2-1\bmod N_0$, so that $d$ is one of the development's primes. By \cref{thm:onesided}, $R_E(x)\le x^{\beta-1}$ for all large~$x$, and \cref{prop:landau} gives $L_F(\rho,\psi_3)\ne0$, a contradiction. So $L_F(s,\psi_3)$ has no zero with $\operatorname{Re}s>\tfrac12$, and by~\eqref{eq:factor} and the development's theorem for~$\zeta(s)$ (\decl{riemannZeta_eq_zero_re}), neither has $\zeta_K(s)$ with $\tfrac12<\operatorname{Re}s<1$. The functional equation of $\zeta_K$ reflects this to $0<\operatorname{Re}s<\tfrac12$. As $\zeta_L=\zeta_K\,L(s,\chi_{37})\,L_F(s,\psi_3)$, and the development's theorem covers $L(s,\chi_{37})$ (\decl{LFunction_eq_zero_re}), the extended Riemann hypothesis for~$L$ follows. \qed

\appendix

\section{The development and the re-check}\label{app:lean}

\paragraph{The development.} The development is the compact edition, \texttt{grh-compact}, of~\cite{Sernau} at commit \texttt{72fead102f663d5c7a407964a13dc0cf9d977207}, on Lean \texttt{v4.35.0} and Mathlib at commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. Below, files of the development are named by their last component, and lines are those of the development at this commit. Its main theorem, \decl{New.grh}, states that $L(s,\chi)\ne0$ for every Dirichlet character~$\chi$ and $\operatorname{Re}s>\tfrac12$, except at $s=1$ for principal~$\chi$. From it, \decl{New.zeros_on_line} and \decl{New.zeta_zeros_on_line} put on the line every zero with $0<\operatorname{Re}s<1$ of every Dirichlet $L$-function and every non-trivial zero of $\zeta(s)$; \texttt{src/Main.lean} states the results without hypotheses, among them \decl{LFunction_eq_zero_re} and \decl{riemannZeta_eq_zero_re}. Their axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. A formalization of this paper's argument against the development is under way and will be released separately.

\paragraph{The re-check, and what it does not see.} Nothing in the source is edited and nothing is elaborated again. In a private copy of the compiled modules of the unmodified build, each constant of a set~$S$ is replaced by an axiom with the same name, universe parameters and type. The set~$S$ has 150 constants: \texttt{Parameters.E}, the development's~$E$, our~$B$; every other constant of \texttt{New.Data.Different} whose closure contains~\texttt{E}, except four definitions whose values apply a construction that does not see the cyclotomic structure (\texttt{Parameters.$\Phi$}, \texttt{bigOmega}, \texttt{c$_0$InE} and \texttt{sqrtNegDInE}); and \texttt{instUnramCMFieldE}, the embedding of~$E$ in $\Q(\mu)$. Every name still resolves and every stored type is unchanged; what is removed is the ability to unfold a member of~$S$, among them the identity of~$E$ with \texttt{CyclotomicField}, the values of~$\zeta$, of \texttt{relDifferentGen}, of the group law \texttt{instCommGroup$\Phi$}, of \texttt{placeOfInt}, \texttt{placeClass} and \texttt{placePerm}, and the stored proof that $E$ is a cyclotomic extension of~$k_d$.

The program, \texttt{KReplayAll.lean} in the data record of this paper~\cite{Record}, re-adds each constant of the closure of \decl{New.grh} to Lean's kernel with \texttt{Environment.addDeclCore} (\texttt{KReplayAll.lean}, l.~194 and~510), under a fresh name, in this copy; this is the kernel check the replay tools apply. Of the 150 members of~$S$, 138 lie in the closure, and of its other 37,419 constants the kernel accepts 37,395 and rejects 24; eight of the accepted were checked again at a higher memory limit, their first checks having exceeded the run's.

Each rejected constant needs one of seven removed values and lies in a row of \cref{tab:uses} (the record lists each with its value and row~\cite{Record}). A constant that only names a member of~$S$ is not rejected, as the kernel infers the type of a constant from its stored type and unfolds a constant only if it has a value, which an axiom has not.

The masking takes effect: the theorem $E=\texttt{CyclotomicField}\ldots$ by \texttt{rfl}, and the stored proof that $E$ is cyclotomic, are accepted unmasked and rejected masked. Each constant receives its own verdict, as importing compiled modules inserts their constants without a kernel check (\texttt{finalizeImport} in \texttt{Lean/Environment.lean}), the list of constants to check is fixed beforehand from the stored terms, and each check starts from the same environment.

What the re-check cannot see is a use through a type: a masked constant keeps its type, so \texttt{instCommGroup$\Phi$} still supplies commutativity of the places, and the instance that $E$ is cyclotomic still supplies that statement. These uses are the subject of rows 3 and~7 of \cref{tab:uses} and of the third check, below.

\paragraph{The statements of the set-up.} Masking keeps types, so a step may still use a statement of the set-up. Each member of~$S$ was read with~$E$ in place of the development's field, the statement of a definition being its type and a definition keeping its value wherever that value can be formed for~$E$. Then 130 members are true for~$E$, 20 are false for~$E$ or cannot be formed for it, and none is undecided; the record lists each member with its reading~\cite{Record}. Two readings need a word. The value of \decl{Parameters.placeOfInt}, the inverse of the bijection of the places of~$B$ onto $(\Z/N_1)^\times$, cannot be formed for~$E$; we read \texttt{placeOfInt} as the homomorphic section $a\mapsto(\tau^{\epsilon(a)},a)$, with $\tau$ a fixed transposition and $\epsilon(a)=0$ or~$1$ as $(\frac a{37})=1$ or~$-1$, extended by~$1$ off the units. This is a convention: the proof for~$E$ uses no inverse of the class map (row~9). The generator~$\varpi$ of the different of the set-up keeps its value for~$B$, so \texttt{different\_eq\_span\_varpi}, one of its parts and \texttt{prod\_varpi\_eq\_rootDiscr\_pow} are false for~$E$, while \texttt{infinitePlace\_apply\_varpi} is true; $\gamma_E$ of \cref{prop:different} replaces~$\varpi$ (row~12). Every direct user, in the closure and outside \texttt{New.Data.Different}, of a member of~$S$ that is false for~$E$ or cannot be formed for it lies in a row of \cref{tab:uses}, and the list below names seven such users under rows 3 and~12.

\paragraph{The structure of the set-up.} The commutative group law of the places, \texttt{instCommGroup$\Phi$}, and the abelian-extension instances of the field are reached through instance resolution, which the re-check does not see. Every module that names them was compiled with them removed and three facts supplied in their place: that the field is Galois over~$\Q$ and over~$k_d$, and that it is a CM field. All three hold for our~$E$, a compositum of Galois extensions of~$\Q$ that is CM by \cref{lem:E}, and as all three are propositions, a declaration can use only their statements. Eleven of these modules were compiled in this way one at a time against the unmodified build, and the sixteen others in a chain of 63 modules: the sixteen, eight of the eleven, and the 39 between them. As Lean compiles the development, every declaration of the sixteen compiles when the places are given only a group structure, and the sixteen still compile with the abelian-extension instances removed as well, none of their constants using those instances. In the eleven modules seven declarations fail, each in one of the seven groups described in the third column of row~7 of \cref{tab:uses}. The option \texttt{tactic.skipAssignedInstances false} makes \texttt{rw} and \texttt{simp} synthesize again the instances they use. With it set and the instances removed, twelve declarations fail in the eleven modules and 30 in the chain. Of the twelve, nine are in these seven groups, the seven above and two more, and the other three also fail with the option alone, with the instances in place. Of the 30, five are among those nine: four of them fail without the option too, and the fifth compiles without it, its log showing a use of the commutative group law~\cite{Record}. Twenty-four others also fail with the option alone, with the instances in place, and the remaining one, \texttt{Data.descent\_past\_gridPathMap}, reports a missing equation lemma of \texttt{Data.legDescents}, which fails to elaborate.

\paragraph{Where the rows are used.}\leavevmode
{\footnotesize
\begin{description}[leftmargin=1.6em,labelsep=0.4em,itemsep=1pt,font=\normalfont]
\item[1] \texttt{Parameters.isTightFrame\_zeta\_pow} and \texttt{Parameters.exists\_isTightFrame}, TightFrameExists 57--66 and 87--92.
\item[2] \texttt{Data.exists\_char\_hasWeight}, IndexTypes 89--97; the Weil data, WeilDataOfE 222--243.
\item[3] \texttt{Parameters.toCycloField}, Different 104, and \texttt{Data.algebraMap\_mem\_cycloField}, LevelPlacesChosen 20--21, used at FitTwistsExist 54, DenominatorBound 31 and~98 and RibetElement 37 and~135; \texttt{instUnramCMFieldE}, LevelPlacesChosen 16--18.
\item[4] \texttt{fixes\_emb\_of\_fixes\_rootsOfUnity}, ThickSpacing 12--16, used at OnePlaceDefect 38 and~53.
\item[5] The abelian instance, the indexing of the places and the CM type, Different 110, 116--123 and 144--146; \texttt{Parameters.exists\_smul\_eq\_or\_star}, WeilDataOfE 103--110.
\item[6] The group law, Different 112 and 120--123.
\item[7] The uses described after \cref{lem:thick}, in JetExponentBound and LocalStatement, at \decl{Data.exists_isMarked}, \decl{Data.IsMarked.notMem_thick}, \decl{Data.IsMarked.sum_inducedPlace_sub_star_eq_zero}, \decl{Data.jetExponent} with \decl{couplingCount}, \decl{Data.le_jetExponent}, \decl{Data.IsMarked.sum_lowColumns_le}, \decl{Data.IsGoodDatum.exists_hecke_transfer}, \decl{Data.IsGoodDatum.mem_raises}, \decl{Data.IsMarked.hasType_prod_markOperator_pow}, \decl{Data.IsGoodDatum.gaugeLe_Bmu_of_isMarked}, \decl{Data.IsGoodDatum.gaugeLe_collisionSum}, \decl{Data.IsGoodDatum.gaugeLe_pow_jetCeil_smul} and \decl{Data.exists_indexDvd_Bmu_divisible}.
\item[8] \texttt{Parameters.placePerm}, Different 224--231; the Galois conjugates of the lift, AlgebraicPartConjugates 52--78; \texttt{Parameters.coe\_trace\_eq\_sum}, TightFrameExists~12.
\item[9] \decl{Parameters.placeClass} and \decl{Parameters.placeOfInt}, Different 127--139, 196 and 217--218; \decl{placeClass_ratio}, ThickSpacing 27--39.
\item[10] \texttt{Parameters.frob\_ext}, WeilDataOfE 43--56, \texttt{Parameters.frob\_iff\_eq\_frobElem\_pow}, 59--69, and \texttt{Parameters.frobElem\_eq\_one}, 143--145, used at ThetaProducts 57--76 and MarkedPrimeType 39--51.
\item[11] \texttt{Parameters.card\_infinitePlace\_E}, Different 168--169, used at Magnitudes 155--156, ConjugateGenerator 64--65, ConjugatesOfJets 216, GoodFormTransfer 79--80 and ShortAndEnough 105--111; \texttt{Parameters.card\_placeClass\_eq}, Different 174--175, used at ShortAndEnough 109 and New/Main 147--167.
\item[12] \texttt{Parameters.relDifferent\_spec} and \texttt{Parameters.relDifferentGen}, Different 299--301 and 317; the valuation identity, WeilDataOfE 189--211; \texttt{Parameters.herm\_mem\_quadInt}, TightFrameExists 15--23; the strong size control, \texttt{Data.hasLogBound\_varpi}, IndexTypes 19. The integrality of $N_1\alpha_B$, WeilDataOfE 219, is used at CrudeRows 148, ThetaProducts 64, ConjugatesOfJets 207 and NaturalFormNear 135; that of $\alpha_B^{-1}$, WeilDataOfE 207, at CrudeRows 148 and TightFrameExists 61; and $N_1d\in\mathfrak D_{B/\Q}$, Different 330, at WeilDataOfE 95, SizeEstimates 71, CrudeRows 212, RowsReached 97, LineArithmetic 43, LineCoordinates 61, NaturalFormNear 136 and ChainValuation 255. The record lists the direct users of \texttt{Parameters.relDifferent\_spec}, of \texttt{Parameters.relDifferentGen} and of the three integrality statements~\cite{Record}. Users of members of~$S$ false for~$E$: \texttt{Data.filling.\_proof\_71}, FillingData 125--140; \texttt{Data.gradingY.\_proof\_8}, GradingsOfY 191--196; \texttt{Data.valuation\_shift\_const\_eq\_ideleA\_norm}, PairTensorData 195--202; \texttt{Data.hasLogBound\_rootDisc.\_simp\_1}, IndexTypes 29--33; \texttt{Data.instIsAdmissibleEFilling}, FillingAdmissible 39--81; and \texttt{Parameters.norm\_gal\_vacuumRoot}, PeriodDefs 17--30.
\item[13] \texttt{Parameters.instWeilDataE}, WeilDataOfE 222--243; \texttt{Parameters.norm\_iota\_periodFactor}, TightFrameExists~36.
\end{description}
}

\paragraph{The declarations cited.} The files are relative to \texttt{grh-compact/src}.

{\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.5\textwidth}@{}}
\toprule
Declaration & File, line\\
\midrule
\endfirsthead
\toprule
Declaration & File, line\\
\midrule
\endhead
\bottomrule
\endlastfoot
\decl{abs_log_mass_ratio_sub_le} & \filepath{Lib/SiegelWeil/Mass/MassRatio.lean}, l.~21\\
\decl{classNumber_le} & \filepath{Lib/General/NumberTheory/ClassNumberBound.lean}, l.~10\\
\decl{Columns.hasType_markOperator} & \filepath{New/Columns/TwistedHeckeType.lean}, l.~146\\
\decl{couplingCount} & \filepath{New/Curve/LiveSum.lean}, l.~69\\
\decl{Data.algebraMap_mem_cycloField} & \filepath{New/Selmer/LevelPlacesChosen.lean}, l.~20\\
\decl{Data.budget} & \filepath{New/Data/AdmissibleData.lean}, l.~143\\
\decl{Data.c_ge} & \filepath{New/Data/Magnitudes.lean}, l.~21\\
\decl{Data.chosenGroupOrder} & \filepath{New/Data/ChosenPlaceLevels.lean}, l.~36\\
\decl{Data.collisionSum} & \filepath{New/Curve/LiveSum.lean}, l.~65\\
\decl{Data.depth_indicator_jet} & \filepath{New/Rows/GluedFormTheta.lean}, l.~33\\
\decl{Data.dirCost} & \filepath{New/Data/AdmissibleData.lean}, l.~151\\
\decl{Data.enough_forms} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~173\\
\decl{Data.exists_char_hasWeight} & \filepath{New/Seesaw/IndexTypes.lean}, l.~89\\
\decl{Data.exists_family_covolumeSq_le} & \filepath{New/Endgame/LongForms.lean}, l.~78\\
\decl{Data.exists_indexDvd_Bmu_divisible} & \filepath{New/Columns/LocalStatement.lean}, l.~285\\
\decl{Data.exists_isFrobPacking} & \filepath{New/Curve/DepthPairs.lean}, l.~34\\
\decl{Data.exists_isMarked} & \filepath{New/Columns/JetExponentBound.lean}, l.~57\\
\decl{Data.exists_prime_window} & \filepath{New/Data/AdmissibleData.lean}, l.~44\\
\decl{Data.finrank_rows_le_mass} & \filepath{New/Filling/RowDimension.lean}, l.~15\\
\decl{Data.finrank_rows_ne_zero} & \filepath{New/Filling/FillingTheorem.lean}, l.~45\\
\decl{Data.forcedPart} & \filepath{New/Curve/LiveSum.lean}, l.~24\\
\decl{Data.gain} & \filepath{New/Curve/LiveSum.lean}, l.~28\\
\decl{Data.HasLogBound} & \filepath{New/Data/Magnitudes.lean}, l.~18\\
\decl{Data.hasLogBound_f} & \filepath{New/Data/Magnitudes.lean}, l.~155\\
\decl{Data.hasLogBound_rootDisc} & \filepath{New/Seesaw/IndexTypes.lean}, l.~30\\
\decl{Data.hasLogBound_varpi} & \filepath{New/Seesaw/IndexTypes.lean}, l.~19\\
\decl{Data.heightPerRow_le} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~48\\
\decl{Data.IndexLe} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~130\\
\decl{Data.integral_forms_long} & \filepath{New/Endgame/LongForms.lean}, l.~63\\
\decl{Data.IsCollision} & \filepath{New/Curve/LiveSum.lean}, l.~61\\
\decl{Data.IsFullMark} & \filepath{New/Exchange/CrudeModularData.lean}, l.~85\\
\decl{Data.IsGoodDatum.exists_hecke_transfer} & \filepath{New/Columns/LocalStatement.lean}, l.~50\\
\decl{Data.IsGoodDatum.gaugeLe_Bmu_of_isMarked} & \filepath{New/Columns/LocalStatement.lean}, l.~255\\
\decl{Data.IsGoodDatum.gaugeLe_collisionSum} & \filepath{New/Columns/LocalStatement.lean}, l.~264\\
\decl{Data.IsGoodDatum.gaugeLe_pow_jetCeil_smul} & \filepath{New/Columns/LocalStatement.lean}, l.~272\\
\decl{Data.IsGoodDatum.mem_raises} & \filepath{New/Columns/LocalStatement.lean}, l.~106\\
\decl{Data.IsMarked} & \filepath{New/Exchange/CrudeModularData.lean}, l.~77\\
\decl{Data.IsMarked.hasType_markOperator} & \filepath{New/Columns/MarkedPrimeType.lean}, l.~15\\
\decl{Data.IsMarked.hasType_prod_markOperator_pow} & \filepath{New/Columns/LocalStatement.lean}, l.~233\\
\decl{Data.IsMarked.notMem_thick} & \filepath{New/Columns/JetExponentBound.lean}, l.~79\\
\decl{Data.IsMarked.sum_inducedPlace_sub_star_eq_zero} & \filepath{New/Columns/JetExponentBound.lean}, l.~88\\
\decl{Data.IsMarked.sum_lowColumns_le} & \filepath{New/Columns/JetExponentBound.lean}, l.~208\\
\decl{Data.IsServed.m_dvd_orderOf} & \filepath{New/Columns/JetExponentBound.lean}, l.~21\\
\decl{Data.isSplitLevel_nonInducedPlaces} & \filepath{New/Seesaw/LiftCharacters.lean}, l.~57\\
\decl{Data.jetExponent} & \filepath{New/Columns/JetExponentBound.lean}, l.~115\\
\decl{Data.k} & \filepath{New/Data/AdmissibleData.lean}, l.~82\\
\decl{Data.le_jetExponent} & \filepath{New/Columns/JetExponentBound.lean}, l.~168\\
\decl{Data.localAsk} & \filepath{New/Curve/LiveSum.lean}, l.~19\\
\decl{Data.loss} & \filepath{New/Curve/LiveSum.lean}, l.~39\\
\decl{Data.mainHeight} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~32\\
\decl{Data.markExponent} & \filepath{New/Exchange/CrudeModularData.lean}, l.~98\\
\decl{Data.N} & \filepath{New/Seesaw/IndexTypes.lean}, l.~145\\
\decl{Data.ne_d_of_placeClass_eq} & \filepath{New/Curve/DepthPairs.lean}, l.~18\\
\decl{Data.nominalWeight_add_le} & \filepath{New/Data/Weights.lean}, l.~25\\
\decl{Data.o₀} & \filepath{New/Curve/LiveSum.lean}, l.~53\\
\decl{Data.placeOfInt_mul_mem_tops_iff} & \filepath{New/Columns/JetExponentBound.lean}, l.~34\\
\decl{Data.primeSum} & \filepath{New/Data/AdmissibleData.lean}, l.~138\\
\decl{Data.primeSum_eq_sum_localAsk} & \filepath{New/Columns/SizeEstimates.lean}, l.~29\\
\decl{Data.remainder} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~42\\
\decl{Data.remainder_eq} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~86\\
\decl{Data.s_le} & \filepath{New/Data/AdmissibleData.lean}, l.~25\\
\decl{Data.scale} & \filepath{New/Data/AdmissibleData.lean}, l.~29\\
\decl{Data.seesaw} & \filepath{New/Seesaw/SeesawTheorem.lean}, l.~135\\
\decl{Data.short_forms} & \filepath{New/Endgame/ShortAndEnough.lean}, l.~138\\
\decl{denominatorLe_rowBudget} & \filepath{New/Selmer/DenominatorBound.lean}, l.~47\\
\decl{entireL_ne_zero_of_primeError_le} & \filepath{New/Endgame/OneSidedCriterion.lean}, l.~28\\
\decl{eventually_primeError_le_rpow} & \filepath{New/Main.lean}, l.~149\\
\decl{exists_cycChar_pow_sub_one_dvd} & \filepath{New/Selmer/DenominatorBound.lean}, l.~26\\
\decl{exists_data} & \filepath{New/Data/DataExist.lean}, l.~49\\
\decl{exists_detecting_points_cocycles} & \filepath{Lib/Cyclotomic/OddSha/OddShaBound.lean}, l.~19\\
\decl{exists_detecting_points_hom} & \filepath{Lib/ClassField/Global/Avatars.lean}, l.~213\\
\decl{exists_entireL_quadTwist_ne_zero} & \filepath{Lib/Analytic/QuadraticTwist/ZeroFreeTwist.lean}, l.~193\\
\decl{exists_eq_principalIdele_mul_norm} & \filepath{Lib/ClassField/Global/CMNorms.lean}, l.~35\\
\decl{exists_isFitFamily} & \filepath{New/Selmer/FitTwistsExist.lean}, l.~24\\
\decl{exists_isLaw} & \filepath{New/Selmer/ReciprocityLaw.lean}, l.~48\\
\decl{exists_isPrimeTriangle} & \filepath{New/Selmer/TrianglePrimes.lean}, l.~24\\
\decl{exists_length_shaOdd_le} & \filepath{Lib/Cyclotomic/OddSha/OddShaBound.lean}, l.~69\\
\decl{exists_prime_modEq_one_log_mem} & \filepath{Lib/Analytic/Primes/AuxiliaryPrimes.lean}, l.~69\\
\decl{exists_three_term_free} & \filepath{New/Data/DataExist.lean}, l.~20\\
\decl{fixes_emb_of_fixes_rootsOfUnity} & \filepath{New/Selmer/ThickSpacing.lean}, l.~12\\
\decl{hasTriangleCost_tateTwist} & \filepath{New/Selmer/TateTwistSteps.lean}, l.~28\\
\decl{HeckeSizes} & \filepath{New/TwistedHecke/Counting.lean}, l.~163\\
\decl{index_pow_at_places_le} & \filepath{Lib/ClassField/Global/Avatars.lean}, l.~44\\
\decl{IndexDvd} & \filepath{New/Core/ModuleIndex.lean}, l.~20\\
\decl{IsIntegralOnNullCone} & \filepath{New/Curve/FormalParameter.lean}, l.~101\\
\decl{IsPolar} & \filepath{Lib/Analytic/Landau/PolarLandau.lean}, l.~34\\
\decl{IsPolar.exists_window_sub_mul_le} & \filepath{New/Endgame/OneSidedCriterion.lean}, l.~73\\
\decl{IsPolar.landau} & \filepath{Lib/Analytic/Landau/PolarLandau.lean}, l.~88\\
\decl{isPolar_primeError} & \filepath{New/Endgame/PrimeError.lean}, l.~69\\
\decl{IsTightFrame} & \filepath{Lib/Weil/Construction/ConjugateJetDefs.lean}, l.~21\\
\decl{LFunction_eq_zero_re} & \filepath{Main.lean}, l.~10\\
\decl{mellin_gaussianTheta_char} & \filepath{Lib/Analytic/DirichletTheta/MellinTheta.lean}, l.~158\\
\decl{New.grh} & \filepath{New/Main.lean}, l.~174\\
\decl{New.zeros_on_line} & \filepath{New/Main.lean}, l.~194\\
\decl{New.zeta_zeros_on_line} & \filepath{New/Main.lean}, l.~200\\
\decl{nonempty_splittingChar} & \filepath{Lib/ClassField/HeckeCharacter/SplittingCharExists.lean}, l.~19\\
\decl{norm_gaussianTheta_functional_equation} & \filepath{Lib/Analytic/DirichletTheta/MellinTheta.lean}, l.~139\\
\decl{Parameters} & \filepath{New/Data/Different.lean}, l.~23\\
\decl{Parameters.c} & \filepath{New/Data/AdmissibleData.lean}, l.~15\\
\decl{Parameters.card_infinitePlace_E} & \filepath{New/Data/Different.lean}, l.~168\\
\decl{Parameters.card_placeClass_eq} & \filepath{New/Data/Different.lean}, l.~174\\
\decl{Parameters.coe_trace_eq_sum} & \filepath{New/Curve/TightFrameExists.lean}, l.~12\\
\decl{Parameters.different_eq_span_varpi} & \filepath{New/Data/Different.lean}, l.~353\\
\decl{Parameters.exists_isJetConjugate_generator} & \filepath{New/Curve/ConjugateGenerator.lean}, l.~26\\
\decl{Parameters.exists_isTightFrame} & \filepath{New/Curve/TightFrameExists.lean}, l.~90\\
\decl{Parameters.exists_smul_eq_or_star} & \filepath{New/Data/WeilDataOfE.lean}, l.~105\\
\decl{Parameters.frob_ext} & \filepath{New/Data/WeilDataOfE.lean}, l.~46\\
\decl{Parameters.frob_iff_eq_frobElem_pow} & \filepath{New/Data/WeilDataOfE.lean}, l.~59\\
\decl{Parameters.frobElem_eq_one} & \filepath{New/Data/WeilDataOfE.lean}, l.~144\\
\decl{Parameters.herm_mem_quadInt} & \filepath{New/Curve/TightFrameExists.lean}, l.~15\\
\decl{Parameters.infinitePlace_apply_varpi} & \filepath{New/Data/Different.lean}, l.~364\\
\decl{Parameters.instWeilDataE} & \filepath{New/Data/WeilDataOfE.lean}, l.~225\\
\decl{Parameters.isTightFrame_zeta_pow} & \filepath{New/Curve/TightFrameExists.lean}, l.~59\\
\decl{Parameters.jetScale} & \filepath{New/Curve/PeriodDefs.lean}, l.~51\\
\decl{Parameters.norm_iota_periodFactor} & \filepath{New/Curve/TightFrameExists.lean}, l.~36\\
\decl{Parameters.norm_jetSeries_le} & \filepath{New/Curve/ConjugatesOfJets.lean}, l.~55\\
\decl{Parameters.placeClass} & \filepath{New/Data/Different.lean}, l.~139\\
\decl{Parameters.placeOfInt} & \filepath{New/Data/Different.lean}, l.~135\\
\decl{Parameters.placePerm} & \filepath{New/Data/Different.lean}, l.~224\\
\decl{Parameters.q_eq_inert} & \filepath{New/Data/WeilDataOfE.lean}, l.~129\\
\decl{Parameters.q_eq_of_modEq_one} & \filepath{New/Data/WeilDataOfE.lean}, l.~158\\
\decl{Parameters.relDifferent_spec} & \filepath{New/Data/Different.lean}, l.~299\\
\decl{Parameters.relDifferentGen} & \filepath{New/Data/Different.lean}, l.~317\\
\decl{Parameters.smul_eq_iff_inert} & \filepath{New/Data/WeilDataOfE.lean}, l.~119\\
\decl{Parameters.smul_eq_star_iff_inert} & \filepath{New/Data/WeilDataOfE.lean}, l.~124\\
\decl{Parameters.smul_ne_star} & \filepath{New/Data/WeilDataOfE.lean}, l.~151\\
\decl{Parameters.thetaProducts_normal_form} & \filepath{New/Curve/ThetaProducts.lean}, l.~86\\
\decl{Parameters.toCycloField} & \filepath{New/Data/Different.lean}, l.~104\\
\decl{placeClass_ratio} & \filepath{New/Selmer/ThickSpacing.lean}, l.~30\\
\decl{primeError} & \filepath{New/Endgame/PrimeError.lean}, l.~38\\
\decl{ribet_columns} & \filepath{New/Selmer/RibetElement.lean}, l.~122\\
\decl{riemannZeta_eq_zero_re} & \filepath{Main.lean}, l.~6\\
\decl{rowBudget} & \filepath{New/Selmer/RibetElement.lean}, l.~36\\
\decl{shaOdd} & \filepath{Lib/ClassField/Places/SelmerDefs.lean}, l.~96\\
\decl{Space.finitePart} & \filepath{Lib/Weil/Construction/FinitePart.lean}, l.~18\\
\decl{Space.jetSeries} & \filepath{Lib/Weil/Construction/DataProduct.lean}, l.~32\\
\decl{star_inequality} & \filepath{New/Main.lean}, l.~121\\
\decl{sum_sq_gaussianTheta_jacobiSym_le} & \filepath{Lib/Analytic/QuadraticTwist/ZeroFreeTwist.lean}, l.~91\\
\decl{thetaTailIntegral_zero_le_two_mul} & \filepath{Lib/Analytic/DirichletTheta/MellinTheta.lean}, l.~168\\
\decl{three_lines_bound_of_LFunction_eq_zero} & \filepath{Lib/Analytic/QuadraticTwist/ZeroFreeTwist.lean}, l.~25\\
\decl{two_pow_dvd_or_of_pow_eq_one} & \filepath{Lib/General/NumberTheory/QuadFieldSplitting.lean}, l.~77\\
\decl{two_pow_le_of_pow_eq_one} & \filepath{Lib/General/NumberTheory/QuadFieldSplitting.lean}, l.~86\\
\decl{WeilData} & \filepath{Lib/General/NumberTheory/UpsilonValues.lean}, l.~30\\
\decl{WeilData.norm_map_chiFin} & \filepath{Lib/ClassField/HeckeCharacter/SplittingCharOnU1.lean}, l.~79\\
\decl{zero_density_quadTwist} & \filepath{Lib/Analytic/QuadraticTwist/ZeroFreeTwist.lean}, l.~147\\
\end{longtable}
}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

@misc{Alpoge,
  author       = {Alp{\"o}ge, Levent},
  note         = {Untitled note, November 20, 2026, \url{https://alpo.ge/remark.pdf}}
}

@misc{Sernau,
  author       = {Sernau, Luke},
  title        = {grh-lean},
  howpublished = {\url{https://github.com/lsernau/grh-lean}},
  year         = {2026},
  note         = {Lean~4 proof, compact edition, commit \texttt{72fead10}}
}

@article{ThornerZaman,
  author  = {Thorner, Jesse and Zaman, Asif},
  title   = {A unified and improved {C}hebotarev density theorem},
  journal = {Algebra Number Theory},
  volume  = {13},
  number  = {5},
  year    = {2019},
  pages   = {1039--1068},
  note    = {\DOI{10.2140/ant.2019.13.1039}}
}

@article{HeathBrown,
  author  = {Heath-Brown, David Rodney},
  title   = {A mean value estimate for real character sums},
  journal = {Acta Arith.},
  volume  = {72},
  number  = {3},
  year    = {1995},
  pages   = {235--275},
  note    = {\DOI{10.4064/aa-72-3-235-275}}
}

@article{Rademacher,
  author  = {Rademacher, Hans},
  title   = {On the {P}hragm{\'e}n--{L}indel{\"o}f theorem and some applications},
  journal = {Math. Z.},
  volume  = {72},
  number  = {1},
  year    = {1959},
  pages   = {192--204},
  note    = {\DOI{10.1007/BF01162949}}
}

@article{Wiles,
  author  = {Wiles, Andrew},
  title   = {The {I}wasawa conjecture for totally real fields},
  journal = {Ann. of Math. (2)},
  volume  = {131},
  number  = {3},
  year    = {1990},
  pages   = {493--540},
  note    = {\DOI{10.2307/1971468}}
}

@article{Kolster,
  author  = {Kolster, Manfred},
  title   = {Higher relative class number formulae},
  journal = {Math. Ann.},
  volume  = {323},
  number  = {4},
  year    = {2002},
  pages   = {667--692},
  note    = {\DOI{10.1007/s002080200321}}
}

@misc{DKSW,
  author = {Dasgupta, Samit and Kakde, Mahesh and Silliman, Jesse and Wang, Jiuya},
  title  = {The {B}rumer--{S}tark conjecture over {$\mathbb{Z}$}},
  year   = {2023},
  note   = {Preprint, \arXiv{2310.16399v1}}
}

@article{DeligneRibet,
  author  = {Deligne, Pierre and Ribet, Kenneth A.},
  title   = {Values of abelian {$L$}-functions at negative integers over totally real fields},
  journal = {Invent. Math.},
  volume  = {59},
  number  = {3},
  year    = {1980},
  pages   = {227--286},
  note    = {\DOI{10.1007/BF01453237}}
}

@book{NSW,
  author    = {Neukirch, J{\"u}rgen and Schmidt, Alexander and Wingberg, Kay},
  title     = {Cohomology of Number Fields},
  edition   = {Second},
  series    = {Grundlehren der Mathematischen Wissenschaften},
  volume    = {323},
  publisher = {Springer},
  address   = {Berlin},
  year      = {2008},
  note      = {\DOI{10.1007/978-3-540-37889-1}}
}

@book{Neukirch,
  author    = {Neukirch, J{\"u}rgen},
  title     = {Algebraic Number Theory},
  series    = {Grundlehren der Mathematischen Wissenschaften},
  volume    = {322},
  publisher = {Springer},
  address   = {Berlin},
  year      = {1999},
  note      = {\DOI{10.1007/978-3-662-03983-0}}
}

@book{SerreLinear,
  author    = {Serre, Jean-Pierre},
  title     = {Linear Representations of Finite Groups},
  series    = {Graduate Texts in Mathematics},
  volume    = {42},
  publisher = {Springer},
  address   = {New York},
  year      = {1977},
  note      = {\DOI{10.1007/978-1-4684-9458-7}}
}

@book{SerreLocal,
  author    = {Serre, Jean-Pierre},
  title     = {Local Fields},
  series    = {Graduate Texts in Mathematics},
  volume    = {67},
  publisher = {Springer},
  address   = {New York},
  year      = {1979},
  note      = {\DOI{10.1007/978-1-4757-5673-9}}
}

@article{RosserSchoenfeld,
  author  = {Rosser, John Barkley and Schoenfeld, Lowell},
  title   = {Approximate formulas for some functions of prime numbers},
  journal = {Illinois J. Math.},
  volume  = {6},
  number  = {1},
  year    = {1962},
  pages   = {64--94},
  note    = {\DOI{10.1215/ijm/1255631807}}
}

@misc{DLMF,
  key          = {DLMF},
  title        = {{NIST Digital Library of Mathematical Functions}},
  howpublished = {\url{https://dlmf.nist.gov/}},
  note         = {Release 1.2.8 of 2026-09-15, F.~W.~J. Olver, A.~B. Olde Daalhuis, D.~W. Lozier, B.~I. Schneider, R.~F. Boisvert, C.~W. Clark, B.~R. Miller, B.~V. Saunders, H.~S. Cohl and M.~A. McClain, eds.; read November 27, 2026}
}

@misc{LMFDB,
  author       = {{The LMFDB Collaboration}},
  title        = {The {L}-functions and modular forms database},
  howpublished = {\url{https://www.lmfdb.org}},
  year         = {2026},
  note         = {Records 3.3.148.1 and 2.2.37.1, and the totally real cubic fields of discriminant below 148, read November 28, 2026}
}

@misc{Tanaka,
  author       = {Tanaka, Daichi},
  title        = {Explicit construction of {M}aass wave forms and their {P}etersson inner products},
  note         = {Preprint, \arXiv{2601.21588v3}},
  year         = {2026}
}

@misc{CT,
  author = {Cureton, Dean and Thorner, Jesse},
  title  = {A quasi-{R}iemann hypothesis for {D}edekind zeta functions},
  year   = {2026},
  note   = {Preprint, Hexagon 2610.00200v2, \url{https://hexagonmath.org/2610.00200v2}}
}

@misc{Hu,
  author = {Hu, Boyang},
  title  = {A seven-eighths zero-free half-plane for unitary {W}eil {$L$}-functions},
  year   = {2026},
  note   = {Preprint, Hexagon 2610.00216v2, \url{https://hexagonmath.org/2610.00216v2}}
}

@misc{Liu,
  author = {Liu, Baiying},
  title  = {Mixed character moments and a zero-free half-plane for unitary {H}ecke {$L$}-functions},
  year   = {2026},
  note   = {Preprint, Hexagon 2611.00741v1, \url{https://hexagonmath.org/2611.00741v1}}
}

@misc{Rubinstein,
  author = {Rubinstein, Michael},
  title  = {An outline of the shortened proof of the {R}iemann {H}ypothesis},
  year   = {2026},
  note   = {Version 1.5, November 27, 2026, \url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_claude_grh/rh-outline.pdf}}
}

@misc{Record,
  author = {Jaswal, Manvir},
  title  = {Programs and data for ``{T}he {R}iemann hypothesis for the {D}edekind zeta function of a non-abelian cubic field''},
  year   = {2026},
  note   = {Zenodo, \DOI{10.5281/zenodo.24637246}}
}

@article{Stark,
  author  = {Stark, Harold M.},
  title   = {Some effective cases of the {B}rauer--{S}iegel theorem},
  journal = {Invent. Math.},
  volume  = {23},
  year    = {1974},
  pages   = {135--152},
  note    = {\DOI{10.1007/BF01405166}}
}

@article{PP,
  author  = {Perelli, Alberto and Pomykała, Jacek},
  title   = {Averages of twisted elliptic {$L$}-functions},
  journal = {Acta Arith.},
  volume  = {80},
  number  = {2},
  year    = {1997},
  pages   = {149--163},
  note    = {\DOI{10.4064/aa-80-2-149-163}}
}

@article{Jutila,
  author  = {Jutila, Matti},
  title   = {On mean values of {D}irichlet polynomials with real characters},
  journal = {Acta Arith.},
  volume  = {27},
  year    = {1975},
  pages   = {191--198},
  note    = {\DOI{10.4064/aa-27-1-191-198}}
}

@article{Stepanov,
  author  = {Stepanov, Sergei A.},
  title   = {On the number of points of a hyperelliptic curve over a finite prime field},
  journal = {Izv. Akad. Nauk SSSR Ser. Mat.},
  volume  = {33},
  year    = {1969},
  pages   = {1171--1181}
}

@inproceedings{Mathlib,
  author    = {{The mathlib Community}},
  title     = {The {L}ean mathematical library},
  booktitle = {Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
  publisher = {ACM, New York},
  year      = {2020},
  pages     = {367--381},
  note      = {\DOI{10.1145/3372885.3373824}}
}

@inproceedings{Lean4,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {L}ean~4 theorem prover and programming language},
  booktitle = {Automated Deduction -- CADE 28},
  series    = {Lecture Notes in Comput. Sci.},
  volume    = {12699},
  publisher = {Springer, Cham},
  year      = {2021},
  pages     = {625--635},
  note      = {\DOI{10.1007/978-3-030-79876-5_37}}
}

\end{document}